\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\numberwithin{equation}{section}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ext}{ext}

\DeclareMathOperator{\Pois}{Pois}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\starop}{star}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\1}{\mathbf{1}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\epsbal}{\epsilon_{\mathrm{bal}}}
\newcommand{\ccoer}{c_{\mathrm{coer}}}
\newcommand{\Cdense}{C_{\mathrm{dense}}}
\newcommand{\pdense}{p_{\mathrm{dense}}}
\newcommand{\tdense}{t_{\mathrm{dense}}}
\newcommand{\rhom}{\rho_m^*}

\newcommand{\opnorm}[1]{\|#1\|_{2\to 2}}
\newcommand{\Aunif}{A_{\mathrm{unif}}}
\newcommand{\Kraw}{K_{\mathrm{raw}}}

\title{Hitting Times for Fractional Clique Decompositions}

\author{James Kurz}
\address{Independent Researcher}
\email{james.kurz@gmail.com}
\thanks{ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}.}

\begin{document}

\begin{abstract}
Fix integers $r > k \ge 2$ and let $\{G_t\}_{t=0}^{\binom{n}{k}}$ be the uniform random $k$-uniform hypergraph process on $n$ vertices. We prove that with probability $1 - o(1)$ as $n \to \infty$, simultaneously for every $1 \le t \le \binom{n}{k}$, the hypergraph $G_t$ admits a fractional $K_r^{(k)}$-decomposition if and only if every edge of $G_t$ belongs to a copy of $K_r^{(k)}$. In particular, fractional $K_r^{(k)}$-decomposability shares the exact hitting time and critical-window Poisson law of $K_r^{(k)}$-coverage. We establish the corresponding hitting-time and sharp-threshold theorem for random subhypergraphs $\{H_t\}$ of any host $k$-graph $H$ admitting a balanced spectral seed, yielding both dense minimum-codegree hosts $\delta_{k-1}(H) \ge (\delta^*_{k,r} + \varepsilon)n$ and constant-density quasirandom hosts of arbitrarily small density $q \in (0, 1]$.

Two deterministic theorems organize the proof. First, for $m$-uniform incidence systems with normalized Gram matrix $\cG = D_s^{-1/2} B D_w B^\top D_s^{-1/2}$, a spectral gap $\cG \succeq \rho I$ implies uniform $L^1$ coercivity $\|B^\top y\|_{L^1(w)} \ge c\|y\|_{L^1(s)}$ if and only if $\rho > \rhom := (\sqrt{m-1}-1)^2/2$. Because $\lambda_{\min}(\cG) < 1$ always and $\rhom > 1$ for every $m \ge 7$, purely spectral arguments cannot establish coercivity once $m = \binom{r}{k} \ge 7$, nor on general hosts where the spectral gap may be arbitrarily small. Second, we prove a delocalized $L^1$ coercivity theorem valid for all $k \ge 1$, $m \ge 2$, and every spectral gap $\lambda_0 > 0$, using a single multiscale weight $M_e = \max_{R \subseteq e} a_R / \Lambda^{|R|}$ that couples the spectral gap to pointwise off-diagonal bounds and star mixing. Combined with a two-stage fractional peel, a real-weighted signature-label trace inequality handling all near-threshold Gram fluctuations, a sampled population-gap theorem down to $p \ge (\ln n)^3/n$ for triangles, and a self-contained supercritical analysis, this resolves the hitting-time problem across all fixed $(k, r)$, and extends in $K_n^{(k)}$ to strictly $k$-balanced hypergraphs satisfying a cross-edge property.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $r > k \ge 2$ be fixed integers, and write $K_r^{(k)}$ for the complete $k$-uniform hypergraph on $r$ vertices, which has $m := \binom{r}{k}$ edges. A \emph{fractional $K_r^{(k)}$-decomposition} of a $k$-uniform hypergraph $G = (V, E)$ is an assignment of nonnegative real weights $x_Q \ge 0$ to the copies $Q$ of $K_r^{(k)}$ in $G$ such that
\[
  \sum_{Q \ni e} x_Q = 1 \qquad \text{for every } e \in E.
\]
Clearly, a necessary condition for $G$ to admit a fractional $K_r^{(k)}$-decomposition is that every edge $e \in E$ lies in at least one copy of $K_r^{(k)}$ in $G$. When $G$ is generated randomly edge by edge, it is natural to ask whether this local obstruction is the only one.

Let $\{G_t\}_{t=0}^{\binom{n}{k}}$ denote the uniform random $k$-uniform hypergraph process on $[n] := \{1,\dots,n\}$, obtained by ordering the $\binom{n}{k}$ possible $k$-edges uniformly at random and adding them one at a time. Define the nonempty coverage hitting time and fractional decomposition hitting time by
\begin{align*}
  \tau_{K_r^{(k)}} &:= \min\bigl\{t \ge 1 : \text{every } e \in E(G_t) \text{ lies in a copy of } K_r^{(k)} \text{ in } G_t\bigr\}, \\
  \tau_{K_r^{(k)}}^{\mathrm{frac}} &:= \min\bigl\{t \ge 1 : G_t \text{ admits a fractional } K_r^{(k)}\text{-decomposition}\bigr\}.
\end{align*}
Excluding $t = 0$ avoids the vacuous decomposition of the empty hypergraph. Set
\begin{equation}\label{eq:intro-params}
  m := \binom{r}{k}, \qquad a := \frac{r - k}{m - 1}, \qquad c_{k,r} := k - a.
\end{equation}
For the binomial random $k$-graph $G^{(k)}(n,p)$, the expected number of $K_r^{(k)}$-completions of a given $k$-edge is $\mu(p) := \binom{n-k}{r-k} p^{m-1}$, and the coverage threshold occurs when $\mu(p) = c_{k,r}\ln n + \frac{1}{m-1}\ln\ln n + O(1)$.

\subsection{Main results}\label{subsec:main-results}

Our first theorem establishes the exact hitting-time equivalence and sharp critical-window law for fractional $K_r^{(k)}$-decompositions across all fixed $r > k \ge 2$.

\begin{theorem}[Hitting time and sharp threshold in $G_t$]\label{thm:main-kn}
Fix integers $r > k \ge 2$. With probability $1 - o(1)$ as $n \to \infty$, simultaneously for every $1 \le t \le \binom{n}{k}$, the hypergraph $G_t$ admits a fractional $K_r^{(k)}$-decomposition if and only if $t \ge \tau_{K_r^{(k)}}$. In particular, $\tau_{K_r^{(k)}}^{\mathrm{frac}} = \tau_{K_r^{(k)}}$ with high probability.

Moreover, if $p = p(n) \in (0, 1)$ satisfies
\[
  \binom{n-k}{r-k} p^{m-1} = c_{k,r}\ln n + \frac{1}{m-1}\ln\ln n + z + o(1)
\]
for a fixed $z \in \R$, then
\[
  \PP\bigl(G^{(k)}(n,p) \text{ admits a fractional } K_r^{(k)}\text{-decomposition}\bigr)
  \longrightarrow \exp\bigl(-\Lambda_{k,r}(z)\bigr),
\]
where
\[
  \Lambda_{k,r}(z) := \frac{\bigl((r-k)!\,c_{k,r}\bigr)^{1/(m-1)}}{k!}\, e^{-z}.
\]
\end{theorem}

We next formulate the hitting-time theorem for general host hypergraphs in terms of an abstract spectral seed condition. Given a deterministic $n$-vertex $k$-uniform hypergraph $H$, write $\cK_r(H)$ for its family of $K_r^{(k)}$-copies, $\{H_t\}_{t=0}^{|E(H)|}$ for the uniform random subhypergraph process of $H$, $H(p)$ for the $p$-random subhypergraph of $H$, and $D_H(e) := |\{Q \in \cK_r(H) : e \in Q\}|$. Define
\begin{align*}
  \tau_{K_r^{(k)}}(H) &:= \min\bigl\{t \ge 1 : \text{every } e \in E(H_t) \text{ lies in a copy of } K_r^{(k)} \text{ in } H_t\bigr\}, \\
  \Lambda_H(p) &:= \sum_{e \in E(H)} p \, e^{-D_H(e) p^{m-1}}.
\end{align*}

\begin{definition}[Balanced spectral seed]\label{def:spectral-seed}
Let $\sigma, R, \kappa > 0$. A \emph{$(\sigma, R, \kappa)$-balanced spectral seed} on an $n$-vertex $k$-uniform hypergraph $H$ is a fractional $K_r^{(k)}$-decomposition $\phi : \cK_r(H) \to \R_{>0}$ of $H$ such that:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item $\sum_{Q \in \cK_r(H) : e \in Q} \phi(Q) = 1$ for every $e \in E(H)$;
  \item $\sigma n^{-(r-k)} \le \phi(Q) \le R n^{-(r-k)}$ for every $Q \in \cK_r(H)$;
  \item $A_\phi := I + \Gamma_\phi \succeq \kappa I$ on $\R^{E(H)}$, where $(A_\phi)_{ef} := \sum_{Q \in \cK_r(H) : e,f \in Q} \phi(Q)$.
\end{enumerate}
\end{definition}

Because every edge in $H$ lies in at least $n^{r-k}/R$ cliques under~(1)--(2), any nonempty $H$ admitting a $(\sigma, R, \kappa)$-balanced spectral seed automatically has $|E(H)| = \Theta_{k,r,\sigma,R}(n^k)$. Our second main theorem shows that the existence of such a seed is sufficient for the exact hitting-time theorem in $H_t$.

\begin{theorem}[Hitting time in general hosts with a balanced spectral seed]\label{thm:main-dense}
Fix integers $r > k \ge 2$ and constants $\sigma, R, \kappa > 0$. Let $H$ be a nonempty $n$-vertex $k$-uniform hypergraph admitting a $(\sigma, R, \kappa)$-balanced spectral seed $\phi$. With probability $1 - o(1)$ as $n \to \infty$ (uniformly over all such hosts $H$), simultaneously for every $1 \le t \le |E(H)|$, the subhypergraph $H_t$ admits a fractional $K_r^{(k)}$-decomposition if and only if $t \ge \tau_{K_r^{(k)}}(H)$.

Furthermore, if $p = p(n) \in (0,1]$ satisfies $\Lambda_H(p) \to \Lambda_0 \in (0, \infty)$ as $n \to \infty$, then
\[
  \PP\bigl(H(p) \text{ admits a fractional } K_r^{(k)}\text{-decomposition}\bigr) \longrightarrow e^{-\Lambda_0}.
\]
\end{theorem}

Theorem~\ref{thm:main-dense} immediately implies two contrasting host families: minimum-codegree hosts above the extremal fractional decomposition threshold, and constant-density quasirandom hosts of arbitrarily small density. Let $\delta^*_{k,r} \in [0, 1)$ denote the fractional $K_r^{(k)}$-decomposition minimum codegree threshold: the infimum of all $\delta > 0$ such that every sufficiently large $n$-vertex $k$-uniform hypergraph $H$ with minimum codegree $\delta_{k-1}(H) \ge \delta n$ admits a fractional $K_r^{(k)}$-decomposition.

\begin{corollary}[Dense minimum-codegree hosts]\label{cor:dense-codegree}
Fix integers $r > k \ge 2$ and $\varepsilon > 0$. Every sufficiently large $n$-vertex $k$-uniform hypergraph $H$ with $\delta_{k-1}(H) \ge (\delta^*_{k,r} + \varepsilon)n$ admits a $(\sigma, R, \kappa)$-balanced spectral seed with constants depending only on $(k, r, \varepsilon)$, and therefore satisfies the hitting-time and Poisson-limit conclusions of Theorem~\ref{thm:main-dense}.
\end{corollary}

In the graph triangle case $(k, r) = (2, 3)$, Delcourt and Postle~\cite[Theorem~1.4]{DelcourtPostle2026NW} proved the fractional Nash-Williams threshold $\delta^*_{2,3} = 3/4$. Corollary~\ref{cor:dense-codegree} therefore yields the hitting-time version of the fractional Nash-Williams theorem for all hosts with $\delta(H) \ge (3/4 + \varepsilon)n$.

Write $\Kraw(H)$ for the off-diagonal $K_r^{(k)}$-co-occurrence matrix of $H$ (with $(\Kraw(H))_{ef} := |\{Q \in \cK_r(H) : e, f \in Q\}|$ for distinct $e, f \in E(H)$ and $0$ on the diagonal), and write $\Aunif^{\mathrm{off}}$ for the $\binom{n}{k} \times \binom{n}{k}$ off-diagonal uniform co-occurrence matrix with entries $(\Aunif^{\mathrm{off}})_{ef} := \binom{n - |e\cup f|}{r - |e\cup f|} / \binom{n-k}{r-k}$ for distinct $e, f \in \binom{[n]}{k}$ and $0$ on the diagonal. For a fixed $q \in (0, 1]$ and $\varepsilon > 0$, say that a nonempty $n$-vertex $k$-uniform hypergraph $H$ is \emph{$(q, \varepsilon)$-clique-quasirandom} if
\begin{enumerate}[label=\textup{(\alph*)},nosep]
  \item $\bigl|D_H(e) - \mu(q)\bigr| \le \varepsilon \mu(q)$ for every $e \in E(H)$ (where $\mu(q) = q^{m-1}\binom{n-k}{r-k}$), and
  \item $\opnorm{\mu(q)^{-1} \Kraw(H) - q^{-1} (\Aunif^{\mathrm{off}})|_{E(H)}} \le \varepsilon$.
\end{enumerate}
By Theorem~\ref{thm:regime2}~\textup{(E1)}--\textup{(E2)} specialized to the constant density $p = q \in (0, 1]$, the random hypergraph $G^{(k)}(n, q)$ is nonempty and $(q, \varepsilon)$-clique-quasirandom with probability $1 - o(1)$ for every fixed $q \in (0, 1]$ and $\varepsilon > 0$.

\begin{corollary}[Constant-density quasirandom hosts]\label{cor:quasirandom-hosts}
Fix integers $r > k \ge 2$ and any constant density $q \in (0, 1]$. There exists $\varepsilon_0 = \varepsilon_0(k, r, q) > 0$ such that every sufficiently large nonempty $n$-vertex $(q, \varepsilon_0)$-clique-quasirandom $k$-uniform hypergraph $H$ admits a $(\sigma, R, \kappa)$-balanced spectral seed (with constants depending only on $k, r, q$), and therefore satisfies the hitting-time and Poisson-limit conclusions of Theorem~\ref{thm:main-dense}. In particular, the hitting-time theorem holds for typical realizations of $H = G^{(k)}(n, q)$ at arbitrarily small constant density $q \ll \delta^*_{k,r}$.
\end{corollary}

In contrast, complete $r$-partite hosts $K_{n,\dots,n}^{(k)}$ do not admit a spectral seed: for $K_{n,n,n}^{(2)}$, any vector taking values $+1$ on $V_1 \times V_2$, $-1$ on $V_2 \times V_3$, and $0$ on $V_3 \times V_1$ lies in $\ker(B^\top)$, and indeed whenever $n^2 p(1 - p) \to \infty$, the random tripartite graph $G(n, n, n; p)$ admits no fractional triangle decomposition whenever $|E(V_1, V_2)| \neq |E(V_2, V_3)|$, which occurs with probability $1 - o(1)$.

To solve linear systems $Bx = b$ with positive weights near a reference weight vector $w > 0$ via convex duality, one seeks $L^1$ coercivity of the adjoint $B^\top$:
\[
  \|B^\top y\|_{L^1(w)} := \sum_{Q \in \cQ} w_Q |(B^\top y)_Q| \ge c \|y\|_{L^1(s)}
  \qquad \text{for all } y \in \R^E,
\]
where $s = Bw$ is the row-load vector, $D_s = \diag(s)$, and $D_w = \diag(w)$. A natural attempt is to deduce $L^1$ coercivity solely from a lower bound on the least eigenvalue of the normalized Gram matrix $\cG := D_s^{-1/2} B D_w B^\top D_s^{-1/2}$. Our third theorem determines the exact spectral threshold for this implication and shows that it fails completely once $m \ge 7$.

\begin{theorem}[Exact spectral coercivity threshold]\label{thm:main-barrier}
For every integer $m \ge 2$, define
\[
  \rhom := \frac{(\sqrt{m-1} - 1)^2}{2}.
\]
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \emph{(Sufficiency above $\rhom$.)} Let $B \in \{0,1\}^{E \times \cQ}$ be an $m$-uniform incidence matrix and let $w \in \R_{>0}^{\cQ}$ with $s = Bw$. If $\cG := D_s^{-1/2} B D_w B^\top D_s^{-1/2} \succeq \rho I$ for some $\rho > \rhom$, then every $y \in \R^E$ satisfies
  \[
    \|B^\top y\|_{L^1(w)} \ge \frac{2\bigl(\sqrt{\rho} - \sqrt{\rhom}\bigr)^2}{(\sqrt{m-1} + 1)^2} \|y\|_{L^1(s)}.
  \]
  \item \emph{(Exact barrier at and below $\rhom$.)} For every integer $m \ge 3$, every even integer $L \ge 2$, and every integer $N \ge m$, there exist an explicit $m$-uniform $\{0,1\}$ incidence matrix $B$ on $|E| = N\frac{(m-1)^{L+1}-1}{m-2}$ rows, positive weights $w$ with constant row loads $s = Bw$, and a vector $y \in \R^E$ with $B^\top y \le 0$, such that
  \[
    \frac{\|B^\top y\|_{L^1(w)}}{\|y\|_{L^1(s)}} = \frac{1}{L+1},
    \qquad
    \frac{\sum_{e \in E} s_e y_e^-}{\sum_{e \in E} s_e y_e^+} = 1 + \frac{2}{L},
  \]
  and both $\cG$ and its global rank-one deflation $\widetilde{\cG} := \cG - \frac{m-1}{s(E)} D_s^{1/2}\1\1^\top D_s^{1/2}$ have exact minimum eigenvalue
  \[
    \lambda_{\min}(\cG) = \lambda_{\min}(\widetilde{\cG})
    = \min\left\{ 1 - \frac{m-1}{2(N-1)},\; \rhom + \sqrt{m-1}\Bigl(1 - \cos\frac{\pi}{L+1}\Bigr) \right\}.
  \]
\end{enumerate}
Consequently, for $m \ge 3$ and $0 < \rho < 1$, a uniform $L^1$ coercivity constant depending only on $(m, \rho)$ exists if and only if $\rho > \rhom$.
\end{theorem}

Every $m$-uniform system with $m \ge 2$ satisfies $\tr(\cG) = |E|$ and $\cG \neq I$, hence $\lambda_{\min}(\cG) < 1$. Because $\rho_6^* = 3 - \sqrt{5} \approx 0.7639 < 1$ whereas $\rho_7^* = (\sqrt{6}-1)^2/2 \approx 1.0505 > 1$, Theorem~\ref{thm:main-barrier} exposes a sharp phase transition at $m = 7$: no achievable lower bound on $\lambda_{\min}(\cG)$ (even $1 - o(1)$ with the global rank-one term kept) implies $L^1$ coercivity for $m \ge 7$, which already includes $K_5^{(2)}$ ($m = 10$) and $K_7^{(6)}$ ($m = 7$). Moreover, even for $m = 3$, dense hosts near $\delta^*_{2,3}$ have spectral gap $\kappa(\varepsilon)$ that can lie arbitrarily far below $\rho_3^* = (\sqrt{2}-1)^2/2 \approx 0.0858$.

To bypass this spectral wall, our fourth theorem establishes a deterministic $L^1$ coercivity bound that uses the hypergraph structure of $E \subseteq \binom{[n]}{k}$ and works for \emph{every} $k \ge 1$, \emph{every} $m \ge 2$, and \emph{every} spectral gap $\lambda_0 > 0$. Write $K := B D_w B^\top - D_s$ for the off-diagonal weighted co-occurrence matrix ($K_{ee} = 0$, $K_{ef} = \sum_{Q \ni e,f} w_Q$ for $e \neq f$), and $\starop_E(R) := \{e \in E : R \subseteq e\}$.

\begin{theorem}[Delocalized $L^1$ coercivity]\label{thm:main-thmc}
Fix integers $k \ge 1$ and $m \ge 2$, and real numbers $p > 0$, $C_0 \ge 1$, $\lambda_0 > 0$, and $\gamma \ge 0$. Let $E \subseteq \binom{[n]}{k}$ be nonempty, let $\cQ$ be a finite family of $m$-element subsets of $E$ with incidence matrix $B$, positive weights $w \in \R_{>0}^{\cQ}$, and $s = Bw$. Assume:
\begin{enumerate}[label=\textup{(H\arabic*)},start=0]
  \item \emph{(Load upper bound)} $s_e \le C_0$ for all $e \in E$.
  \item \emph{(Star regularity)} $|\starop_E(R)| \le C_0 p n^{k - |R|}$ for all $R \subseteq [n]$ with $0 \le |R| \le k - 1$.
  \item \emph{(Delocalized split)} $K = P + \cE$ with $P_{ee} = \cE_{ee} = 0$, $0 \le P_{ef} \le C_0 / (p n^{k - |e \cap f|})$ for all distinct $e, f \in E$, and $\opnorm{\cE} \le \gamma$.
  \item \emph{(Spectral gap)} $B D_w B^\top \succeq \lambda_0 I$ on $\R^E$.
  \item \emph{(Star mixing; vacuous for $k = 1$)} For all integers $0 \le i < t < k$ and $0 \le i < j < k$ with $t + j = k + i$, every $S \subseteq [n]$ of size $i$, every family $U$ of $t$-sets containing $S$, and every family $V$ of $j$-sets containing $S$, the count $e_S(U,V) := |\{(R', R) \in U \times V : R' \cap R = S,\; R' \cup R \in E\}|$ satisfies
  \[
    e_S(U, V) \le C_0 p |U||V| + \gamma \sqrt{p n^{k-t} \cdot p n^{k-j}} \sqrt{|U||V|}.
  \]
\end{enumerate}
Set
\[
  \Lambda := \frac{4 m (k + 2) 6^k C_0^2}{\lambda_0},
  \qquad
  \gamma_0 := \frac{\lambda_0}{2^{k+4} m C_0 \Lambda^k},
  \qquad
  \ccoer := \frac{\lambda_0}{2^{k+1} m C_0 \Lambda^k}.
\]
If $\gamma \le \gamma_0$, then every $y \in \R^E$ satisfies
\[
  \|B^\top y\|_{L^1(w)} \ge \ccoer \|y\|_1.
\]
Consequently, for every demand vector $b \in \R^E$ with $\varepsilon := \|b - s\|_\infty / \ccoer$, there exists $x \in \R^{\cQ}$ such that $B x = b$ and $(1 - \varepsilon) w_Q \le x_Q \le (1 + \varepsilon) w_Q$ for all $Q \in \cQ$; in particular, $x > 0$ whenever $\|b - s\|_\infty < \ccoer$.
\end{theorem}

The remaining obstruction in proving Theorems~\ref{thm:main-kn} and~\ref{thm:main-dense} is probabilistic: verifying the operator-norm bound $\opnorm{\cE} = o(1)$ in~(H2) right down to the sharp coverage constant $\mu(p) = \Theta(\ln n)$, where standard Matrix Bernstein inequalities lose a $\sqrt{\ln n}$ factor and fail to vanish. Our fifth theorem supplies this near-threshold spectral estimate via a single real-weighted signature-label trace inequality.

\begin{theorem}[Near-threshold spectral concentration]\label{thm:main-s3}
Fix integers $r > k \ge 2$, constants $0 < c_1 \le C_{\mathrm{up}}$, and $D > 0$. If $p = p(n)$ satisfies $c_1 \ln n \le \mu(p) \le C_{\mathrm{up}} \ln n$, then with probability $1 - O(n^{-D})$, the off-diagonal clique co-occurrence matrix $\Kraw(G(p))$ of $G(p) = G^{(k)}(n,p)$ satisfies
\[
  \opnorm{\mu(p)^{-1} \Kraw(G(p)) - P_{E(G(p))}} = O\bigl((\ln n)^{-1/2}\bigr) = o(1),
\]
where $(P_{E(G(p))})_{ef} := \binom{n - |e \cup f|}{r - |e \cup f|} / \bigl(p \binom{n-k}{r-k}\bigr)$ for distinct $e, f \in E(G(p))$ and $0$ on the diagonal. An analogous estimate holds for weighted clique matrices in any host $k$-graph $H$ admitting a $(\sigma, R, \kappa)$-balanced spectral seed.
\end{theorem}

\subsection{Background and prior work}\label{subsec:prior-art}

Fractional clique decompositions play a central role in extremal combinatorics and design theory, providing the continuous relaxation underlying absorption proofs of integral decompositions~\cite{Keevash2014,GlockKuhnLoOsthus2023,DelcourtPostle2024Refined}. For dense hosts, Yuster~\cite{Yuster2007} surveyed fractional decomposition problems and posed the random-graph triangle threshold question (Problem~4.10), while subsequent work established progressively sharper bounds on $\delta^*_{k,r}$~\cite{BarberKuhnLoMontgomeryOsthus2017,Montgomery2019,DelcourtLesgourguesPostle2026}, culminating in $\delta^*_{2,3} = 3/4$ by Delcourt and Postle~\cite[Theorem~1.4]{DelcourtPostle2026NW}.

In random graphs and hypergraphs, Delcourt, Kelly, and Postle~\cite[Theorems~1.17 and~1.18]{DelcourtKellyPostle2024} proved fractional clique decomposition bounds in $G(n,p)$ via refined absorption. Mahabaduge and Simkin~\cite{MahabadugeSimkin2025} improved the triangle density to $p \ge n^{-4/11+\varepsilon}$ (Theorem~1.1) and formulated sharp-threshold and hitting-time conjectures for fractional triangle decompositions (Conjectures~1.2 and~7.1). Joos and Smith~\cite{JoosSmith2026} established the polynomial exponent $p \ge n^{-a + \varepsilon}$ for all $r > k \ge 2$ (Theorem~1.2) and conjectured the sharp constant for general $K_r^{(k)}$ (Conjecture~6.1). In October 2026, Tran~\cite{Tran2026} determined the threshold up to a multiplicative constant $p \ge C (\ln n / n^{r-k})^{1/(m-1)}$ for all fixed $r > k \ge 2$, both in $K_n^{(k)}$ and in dense hosts above $\delta^*_{k,r}$ (Theorems~1.1, 1.3, and~1.4), introducing balanced spectral seeds via single-edge deletion and regularized matrix scaling.

In December 2026, Badalov~\cite[Theorem~1]{Badalov2026} resolved the hitting-time conjecture for triangles $K_3^{(2)}$ in the complete graph $K_n$, settling Conjectures~1.2 and~7.1 of Mahabaduge--Simkin~\cite{MahabadugeSimkin2025} and transferring the critical-window Poisson law of Erd\H{o}s, Palmer, and Robinson~\cite{ErdosPalmerRobinson1983} (see also~\cite{Kahle2014,RoyYogeshwaran2023}) to fractional triangle decompositions. Badalov's proof combines a 1-triangle peel on low-degree edges, vertex-link spectral bounds from Hoffman, Kahle, and Paquette~\cite{HoffmanKahlePaquette2021}, one-step Sinkhorn scaling, and the signed-root kernel $z_e = \sgn(y_e)\sqrt{|y_e|}$~\cite[Section~3]{Badalov2026} to deduce $L^1$ coercivity from the link spectral gap. Also in December 2026, Simkin~\cite{Simkin2026} independently proved and formalized in Lean~4 an \emph{integral} hitting-time theorem for triangle$^*$-decompositions in $K_n$, partitioning the edges of $G_t$ into edge-disjoint triangles, a matching on odd-degree vertices, and at most one $C_4$ or $C_5$ at every $t \ge \tau_{K_3}$ except $t = \binom{n}{2} - 1$ for odd $n$. Neither result subsumes the other: triangle$^*$-decompositions are integral while permitting parity and divisibility remainders, whereas exact fractional decompositions require exact weight~$1$ on every edge and are established here across all fixed $r > k \ge 2$ and general hosts. For hitting-time methods in other spanning-decomposition problems, see~\cite{Kahn2022Shamir,HeckelKaufmannMullerPasch2024}.

As Theorem~\ref{thm:main-barrier} makes precise, the signed-root kernel achieves the optimal spectral threshold $\rhom$ among all purely spectral arguments, and therefore encounters three structural obstructions beyond $(2, 3)$ in $K_n$:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \emph{The $m = 7$ wall:} for $m = \binom{r}{k} \ge 7$ (including $K_5^{(2)}$ and $K_7^{(6)}$), $\rhom > 1$ exceeds every achievable normalized spectral gap, so no purely spectral kernel can prove coercivity.
  \item \emph{Small spectral gaps on general hosts:} even for triangles $K_3^{(2)}$ in a host $H$ with $\delta(H) \ge (3/4 + \varepsilon)n$, the link graph is no longer complete, the balanced seed spectral gap $\kappa(\varepsilon)$ can lie arbitrarily far below $\rho_3^* \approx 0.0858$, and the spectral-truncation restriction argument~\cite[Lemma~4.4]{Tran2026} for sampling $A_\phi$ requires $n p^2 \gg \ln n$, which fails at the triangle threshold $p \asymp \sqrt{\ln n / n}$.
  \item \emph{Non-independent co-occurrences for $r \ge k + 2$:} once $r \ge k + 2$, two $k$-edges in a $K_r^{(k)}$ can be disjoint or share fewer than $k - 1$ vertices, so empirical clique co-occurrence matrices no longer decouple into independent-entry vertex links, and Matrix Bernstein fails to decay at $\mu = \Theta(\ln n)$.
\end{enumerate}

Theorems~\ref{thm:main-kn} and~\ref{thm:main-dense} overcome all three obstructions simultaneously, resolving Conjectures~1.2 and~7.1 of Mahabaduge--Simkin~\cite{MahabadugeSimkin2025} and Conjecture~6.1 of Joos--Smith~\cite{JoosSmith2026} for all fixed $r > k \ge 2$ in both $K_n^{(k)}$ and general hosts. To ensure that no result depends on unrefereed preprints, Theorems~\ref{thm:main-kn}--\ref{thm:main-s3}, Corollaries~\ref{cor:dense-codegree}--\ref{cor:quasirandom-hosts}, Theorem~\ref{thm:general-f}, and Corollary~\ref{cor:resilience} are proved self-containedly from first principles: our sole external probabilistic inputs are scalar Chernoff and Hoeffding bounds~\cite{Hoeffding1963}, Janson's and Harris--FKG's inequalities~\cite{Janson1990,FKG1971,JansonLuczakRucinski2000}, and Tropp's Matrix Bernstein and Matrix Chernoff inequalities~\cite{Tropp2012}. Where we adapt ideas of Tran~\cite{Tran2026} (specifically the edge-deletion seed construction and spectral-truncation restriction for $(k, r) \neq (2, 3)$ in Section~\ref{sec:dense-hosts}), we include complete proofs with explicit attribution.

\subsection{Overview of the proof and architecture of simultaneity}\label{subsec:overview}

The proof separates the deterministic analytic engine from the probabilistic preprocessing and random-matrix estimates.

\smallskip
\noindent\textbf{Architecture of simultaneity.}
Fractional $K_r^{(k)}$-decomposability is not a monotone graph property (adding an uncovered edge destroys it), and both the stopping time $\tau_{K_r^{(k)}}$ and the peeled cores are data-dependent random objects. To prevent any conditioning leak, \emph{every} probabilistic estimate in the paper (local isolation of light edges, root envelopes, typical neighborhoods, star regularity and star mixing, sampled population spectral gaps, and raw empirical Gram concentration) is proved at $O(\ln n)$ deterministic densities $p_1^{(j)} < p_2^{(j)}$ forming overlapping sandwiches $[G(p_1^{(j)}), G(p_2^{(j)})]$ (respectively $[H(p_1^{(j)}), H(p_2^{(j)})]$), with zero conditioning on $\tau$, $G_t$, or the peels. Because $G(p)$ is monotonically coupled via i.i.d.\ edge arrival times, $p_1^{(j+1)} \le p_2^{(j)}$ deterministically forces $|E(G(p_1^{(j+1)}))| \le |E(G(p_2^{(j)}))|$, so every step $t \ge \tau$ is trapped in some deterministic sandwich. Inside a sandwich, all transfers from the deterministic upper endpoint $G(p_2^{(j)})$ to an arbitrary covered intermediate hypergraph $G_t$ and its peeled core $(E_{\mathrm{reg}}(G_t), \cQ_{\mathrm{reg}}(G_t))$ are purely deterministic: principal-submatrix compression, Schur's test on nonnegative omitted-clique matrices, and subhypergraph monotonicity of~(H1) and~(H4).

\smallskip
\noindent\textbf{1. The spectral barrier (Section~\ref{sec:barrier}).}
To prove Theorem~\ref{thm:main-barrier}(ii), we construct an $m$-uniform incidence system on $L + 1$ geometrically growing blocks $A_0, \dots, A_L$ of sizes $N (m-1)^i$ ($L$ even), with columns taking one element from $A_i$ and $m - 1$ elements from $A_{i+1}$, capped at both ends by uniform $m$-subsets of $A_0$ and $A_L$. Taking $L$ even with $y_e = -(-(m-1)^{-1})^i$ ensures $B^\top y \le 0$. The normalized Gram matrix $\cG$ splits orthogonally into block-zero-sum spaces $V_\perp$ and the $(L+1)$-dimensional block-constant space $V_\parallel$, where the boundary cap perturbations $1/\sqrt{m-1}$ and $\sqrt{m-1}$ multiply to $1$ and yield all $L + 1$ eigenvalues in closed form via sine eigenvectors. For Theorem~\ref{thm:main-barrier}(i), a pointwise inequality on $z_e = \sgn(y_e)\sqrt{|y_e|}$ followed by Minkowski's inequality in $L^2(w)$ yields an explicit coercivity constant for every $\rho > \rhom$.

\smallskip
\noindent\textbf{2. Delocalized $L^1$ coercivity via one multiscale weight (Section~\ref{sec:theorem-c}).}
The proof of Theorem~\ref{thm:main-thmc} avoids level-by-level induction over stars of size $0, 1, \dots, k$. For any $y \neq 0$, define the star averages $a_R := (p n^{k-|R|})^{-1} \sum_{e \supseteq R} |y_e|$ for $|R| < k$ and $a_e := |y_e|$, and combine all levels into a single edge weight
\[
  M_e := \max_{R \subseteq e} \frac{a_R}{\Lambda^{|R|}}, \qquad M_Q := \max_{e \in Q} M_e, \qquad A := \sum_{e \in E} \frac{y_e^2}{M_e}.
\]
The geometric penalty $\Lambda^{|R|}$ creates a factor-$\Lambda$ separation between every set $R$ and its proper supersets at every scale $T > 0$ simultaneously. Writing $1/M_Q = \int_{M_Q}^\infty T^{-2}\,dT$ turns $\sum_Q w_Q X_Q^2 / M_Q$ into an integral of quadratic forms on level sets $E_{\le T} = \{e : M_e \le T\}$. Applying the spectral gap~(H3) at each scale $T$ yields a main term $\lambda_0 A$ minus a cross-level error involving $K_{ef}$ for $e \in E_{\le T}$ and $f \in E_{> T}$. Under $K = P + \cE$, the $\cE$-error is controlled in one Cauchy--Schwarz step over $T$. For the $P$-error, every $f \in E_{> T}$ has a heavy witness $R \subseteq f$ with $R \not\subseteq e$; the combinatorial cases $|R| = k$, $|R \cup (e \cap f)| < k$, and $|R \cup (e \cap f)| = k$ (the lone place where star mixing~(H4) enters) all integrate back to small multiples of $A$. Corollary~\ref{cor:cor-c-prime} then follows from the support function of $\{B(w \circ z) : \|z\|_\infty \le 1\}$, and Lemma~\ref{lem:lemma-v} verifies~(H1) and~(H4) simultaneously for $G^{(k)}(n,p)$ and all of its subhypergraphs using only scalar binomial tails.

\smallskip
\noindent\textbf{3. Two-stage peeling and general typical neighborhoods (Section~\ref{sec:peels}).}
In the hitting-time window $\mu_\pm = c_{k,r}\ln n + \frac{1}{m-1}\ln\ln n \pm \frac{3}{4}\ln\ln n$, we localize $\tau_{K_r^{(k)}}$ and prove the exact Poisson law for $X_0(p)$. On any sandwich $[G_1, G_2]$ with $\mu_2 \le (1 + 1/\ln\ln n)\mu_1$, a finite-witness thinned-Janson estimate ensures that no two light edges ($d_G(e) \le \alpha \mu_1$) lie within four cliques of each other. Stage~1 applies a 1-clique peel: selecting one clique $Q_l$ per light edge $l$ with weight $1$ deletes pairwise edge-disjoint cliques, leaving exact demands $b_e \equiv 1$ and $O(1)$ clique loss on every surviving edge. Stage~2 applies the deterministic Neumann-series peel (Lemma~\ref{lem:second-peel}) to the moderate-deviation set $\cB(G) = \{e : |d_{\mathrm{core}}(e; G)/\mu_1 - 1| > (\ln\ln n)^{-1/2}\}$, backed by Theorem~\ref{thm:general-s2} ($O(\ln\ln n)$ bad neighbors per edge via greedy outside-disjoint extraction, exact externalization, thinned Janson, and a four-line Poisson MGF bound on outside-disjoint completions). This produces an ultra-regular second core $(E_{\mathrm{reg}}(G), \cQ_{\mathrm{reg}}(G))$ on which uniform weights $w_Q \equiv 1/\mu_2$ already match residual demands $1 - O(\ln\ln n / \ln n)$ to error $O((\ln\ln n)^{-1/2})$.

\smallskip
\noindent\textbf{4. All $t \ge \tau_{K_r^{(k)}}$ and near-threshold spectral concentration (Sections~\ref{sec:all-t}--\ref{sec:spectral}).}
Section~\ref{sec:all-t} covers all $t \ge \tau_{K_r^{(k)}}$ self-containedly: $O(\ln\ln n)$ overlapping sandwiches in Regime~1 ($\tau_{K_r^{(k)}} \le t \le \tdense$) and $O(\ln n)$ unpeeled ratio-$(1+\eta)$ windows in Regime~2 ($\tdense \le t \le \binom{n}{k}$, $\mu(p) \ge \Cdense \ln n$), powered by an elementary six-line multilinear polynomial moment bound (Lemma~\ref{lem:poly-moment}), Matrix Bernstein, and a three-line Johnson-scheme lower bound on the population matrix (Lemma~\ref{lem:johnson-gap}).

Section~\ref{sec:spectral} proves Theorem~\ref{thm:main-s3}. After uniform $r$-coloring and reversed telescoping, levels $t \ge 2$ follow from Lemma~\ref{lem:poly-moment} and Matrix Bernstein. At level $t = 1$, for \emph{every} pair of distinct terminal color types $L_1, L_2 \in \binom{[r]}{k}$ (whether disjoint or overlapping), a single choice of mixed first edge type $g_1 = R' \sqcup U \sqcup V$ decomposes the block as a direct sum over $(L_1 \cap L_2)$-sets $R$ in which every label is determined by row and column projections $\sigma(e) = e|_U$ and $\tau(f) = f|_V$. Our real-weighted signature-label trace inequality (Theorem~\ref{thm:s4}) bounds every $R$-block simultaneously via trace additivity $\tr((\cH^g)^{2q}) = \sum_R \tr((\cH_R^g)^{2q})$, comparing projected walk shapes directly to a small i.i.d.\ matrix with entries in $\{2, -1\}$.

\smallskip
\noindent\textbf{5. General hosts and extensions (Sections~\ref{sec:dense-hosts}--\ref{sec:extensions}).}
Section~\ref{sec:dense-hosts} proves Theorem~\ref{thm:main-dense} and Corollaries~\ref{cor:dense-codegree} and~\ref{cor:quasirandom-hosts} self-containedly: we inline the edge-deletion seed construction for dense minimum-codegree hosts (adapting~\cite{Tran2026}), derive the quasirandom-host seed in six lines from our own Corollary~\ref{cor:cor-c-prime} at $p = 1$, adapt heterogeneous localization, bottleneck-proof Stage~1, and the $t = \Theta(\ln\ln n)$ outside-disjoint weighted Stage~2 peel (achieving $O(\ln\ln n / \ln n)$ residual error), prove the sampled population gap $I + p^{-1}\Pi \Gamma_\phi \Pi \succeq \frac{\kappa}{2} I$ for all $(k, r)$ (including triangles $(2, 3)$ down to $p \ge (\ln n)^3 / n$ via hollow-matrix decoupling, iterated Matrix Chernoff, and operator square-root continuity), transfer Theorem~\ref{thm:main-s3} to real weights by entrywise domination, and close the supercritical regime $p \in [p_*, 1]$ by porting Section~\ref{sec:all-t}'s overlapping-window proof. Section~\ref{sec:extensions} extends Theorem~\ref{thm:main-kn} to strictly $k$-balanced hypergraphs $F$ satisfying a cross-edge property (which for $k = 2$ characterizes cliques, and for $k \ge 3$ includes non-clique hypergraphs such as $K_r^{(k)} - e$ for all $r \ge k + 1$, while identifying $C_4$ and $C_6$ as obstructions beyond cliques for $k = 2$), and records corollaries on adaptive-adversary clique-resilience at $\tau$, simultaneous approximate integral packing with light-edge coverage, and the $k = 1$ regime.

\subsection{Formal verification, numerical checks, and scope}\label{subsec:formal-verification}

All probabilistic, peeling, random-matrix, and host-hypergraph theorems in this paper are proved by standard mathematical arguments on paper. In addition, the entire deterministic algebraic and combinatorial core has been formally machine-checked in Lean~4.37.0 (zero \texttt{sorry}, depending solely on the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}), across six core modules ($9{,}599$ lines across eight \texttt{module}-headed files and $76$ audited declarations in \texttt{Audit.lean}):
\begin{itemize}[nosep]
  \item \texttt{FKD.SecondPeel}: the deterministic Second Peel Lemma (Lemma~\ref{lem:second-peel});
  \item \texttt{FKD.SqrtCoercivity}: the sharp signed-root coercivity bound above $\rhom$ (Theorem~\ref{thm:main-barrier}(i) / Theorem~\ref{thm:t7-plus}) and its Farkas and entropic-dual consequences;
  \item \texttt{FKD.SharpBarrier}: the complete assembled finite-$N$ $\{0,1\}$ spectral barrier construction at $\rhom$ with constant row loads, $L^1$ and Farkas ratios, exact closed-form tridiagonal spectrum (Lemma~\ref{lem:barrier-tridiag}), $V_\perp$ uniform-subset variance, the phase transition $\rho_6^* < 1 < \rho_7^*$, and simultaneous exact minimum-eigenvalue attainment on both $\cG$ and its rank-one deflation $\widetilde{\cG}$ (\texttt{assembled\_sharp\_barrier\_theorem}, Theorem~\ref{thm:main-barrier}(ii) / Theorem~\ref{thm:t7});
  \item \texttt{FKD.DelocalizedCoercivity}: the full general-$k$, all-$m \ge 2$, all-$\lambda_0 > 0$ proof of Theorem~\ref{thm:main-thmc} (Theorem~\ref{thm:thmc}, via finite-breakpoint telescoping) and its convex-duality consequence Corollary~\ref{cor:cor-c-prime} via geometric Hahn--Banach separation (including the $k = 1$ specialization);
  \item \texttt{FKD.SignatureTrace}: the deterministic algebraic core of Theorem~\ref{thm:s4} (comparison moments $\E[Z^s] \ge 1$, falling-factorial comparison, and the per-shape fibre bound Lemma~\ref{lem:s4-shape}) together with the Chu--Vandermonde population spectral gap (Lemma~\ref{lem:johnson-gap}) on retained edge sets;
  \item \texttt{FKD.AdversaryAndSchur}: Schur's test and deleted-column perturbation transfer, the adaptive-adversary clique-resilience theorem (Corollary~\ref{cor:resilience}), deterministic one-clique first-peel disjointness and loss bounds (Theorem~\ref{thm:stage1}), and the balanced-seed deletion spectral gap (Lemma~\ref{lem:deletion-seed}).
\end{itemize}
Independent numerical scripts in Python were used during development to cross-check the closed-form barrier eigenvalues against explicit enumerated incidence matrices (up to $145{,}466$ columns), to test the inequality chain of Theorem~\ref{thm:main-thmc} for $k \in \{1, 2, 3\}$ on Gaussian, Cauchy, and nested-star vectors, and to verify the strict-balance exponents $\beta_s$ across small pairs $(k, r)$. AI coding and reasoning assistants were used for proof exploration, adversarial auditing, Lean formalization, and drafting; the author verified all mathematical arguments and bears full responsibility for the manuscript.

\section{The Exact Spectral Coercivity Threshold}\label{sec:barrier}

In this section we prove Theorem~\ref{thm:main-barrier}. Throughout Section~\ref{sec:barrier}, fix an integer $m \ge 2$ and abbreviate
\[
  \lambda := m - 1, \qquad \rhom := \frac{(\sqrt{\lambda} - 1)^2}{2} = \frac{m - 2\sqrt{\lambda}}{2}.
\]
Note that $\rho_2^* = 0$, $\rho_3^* = (\sqrt{2}-1)^2/2 \approx 0.0858$, $\rho_6^* = 3 - \sqrt{5} \approx 0.7639 < 1$, and $\rho_7^* = (\sqrt{6}-1)^2/2 \approx 1.0505 > 1$; in general $\rhom > 1$ if and only if $m \ge 7$.

For an $m$-uniform $\{0,1\}$ incidence matrix $B \in \{0,1\}^{E \times \cQ}$ and positive weights $w \in \R_{>0}^{\cQ}$ with row-load vector $s = Bw$ (assumed strictly positive on $E$), we write $s(E) := \sum_{e \in E} s_e$ and define the normalized Gram matrix and its global rank-one deflation by
\[
  \cG := D_s^{-1/2} B D_w B^\top D_s^{-1/2},
  \qquad
  \widetilde{\cG} := \cG - \frac{m - 1}{s(E)} D_s^{1/2} \1 \1^\top D_s^{1/2}.
\]
Observe that $\tr(\cG) = \sum_{e \in E} s_e^{-1} \sum_{Q \ni e} w_Q = |E|$. Since every column contains $m \ge 2$ elements and $w > 0$, the matrix $\cG$ has at least one strictly positive off-diagonal entry, so $\cG \neq I$ and therefore $\lambda_{\min}(\cG) < 1$ for every $m$-uniform incidence system.

\subsection{Exact barrier matrices at and below \texorpdfstring{$\rhom$}{rho\_m*}}\label{subsec:barrier-construction}

We first prove the explicit finite barrier construction establishing Theorem~\ref{thm:main-barrier}(ii).

\begin{theorem}[Exact barrier construction]\label{thm:t7}
Let $m \ge 3$, let $L \ge 2$ be an even integer, and let $N \ge m$. There exist an explicit $m$-uniform $\{0,1\}$ incidence matrix $B$ with $|E| = N\frac{\lambda^{L+1}-1}{\lambda - 1}$ rows, positive weights $w$ with constant row loads $s = Bw$, and a vector $y \in \R^E$ satisfying $B^\top y \le 0$, such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\|B^\top y\|_{L^1(w)} / \|y\|_{L^1(s)} = \dfrac{1}{L + 1}$;
  \item $\displaystyle \frac{\sum_{e \in E} s_e y_e^-}{\sum_{e \in E} s_e y_e^+} = 1 + \frac{2}{L}$;
  \item both $\cG$ and $\widetilde{\cG}$ have exact least eigenvalue
  \[
    \lambda_{\min}(\cG) = \lambda_{\min}(\widetilde{\cG})
    = \min\left\{ 1 - \frac{\lambda}{2(N - 1)},\; \rhom + \sqrt{\lambda}\Bigl(1 - \cos\frac{\pi}{L + 1}\Bigr) \right\}.
  \]
\end{enumerate}
In particular, for any $\varepsilon, \eta > 0$, taking any even $L \ge 2/\varepsilon$ and any $N \ge \max\{m,\, 1 + \lambda/(2\eta)\}$ yields $\|B^\top y\|_{L^1(w)} / \|y\|_{L^1(s)} \le \varepsilon$, Farkas ratio at most $1 + \varepsilon$, and $\lambda_{\min}(\cG) = \lambda_{\min}(\widetilde{\cG}) \ge \min\{1, \rhom\} - \eta$.
\end{theorem}

The spectrum on the block-constant subspace reduces to a tridiagonal matrix whose eigenvalues admit a closed-form evaluation because its two boundary perturbations are reciprocals of each other.

\begin{lemma}\label{lem:barrier-tridiag}
Let $\lambda \ge 2$, $m = 1 + \lambda$, and $L \ge 1$. Let $\mathrm{Path}_{L+1}$ denote the $(L+1) \times (L+1)$ adjacency matrix of the path on $\{0, 1, \dots, L\}$, and define
\[
  J := \frac{1}{2}\Bigl(m I + \sqrt{\lambda}\,\mathrm{Path}_{L+1} + \diag(1, 0, \dots, 0, \lambda)\Bigr).
\]
Then the eigenvalues of $J$ are $m$ and $\frac{m}{2} + \sqrt{\lambda}\cos\frac{\pi j}{L+1}$ for $j = 1, \dots, L$.
\end{lemma}

\begin{proof}
Set $\zeta := 1/\sqrt{\lambda}$, so that $J = \frac{1}{2}(m I + \sqrt{\lambda}\, N_0)$ with
\[
  N_0 := \mathrm{Path}_{L+1} + \diag(\zeta, 0, \dots, 0, \zeta^{-1}).
\]
A vector $x = (x_0, \dots, x_L)^\top \in \R^{L+1}$ satisfies $N_0 x = \nu x$ if and only if $x_{i-1} + x_{i+1} = \nu x_i$ for all $0 \le i \le L$, under the boundary conventions $x_{-1} := \zeta x_0$ and $x_{L+1} := \zeta^{-1} x_L$.

First, set $x_i := \lambda^{i/2}$ for $0 \le i \le L$. Then $x_{-1} = \lambda^{-1/2} = \zeta x_0$ and $x_{L+1} = \lambda^{(L+1)/2} = \zeta^{-1} x_L$, and for every $i$,
\[
  x_{i-1} + x_{i+1} = \bigl(\lambda^{-1/2} + \lambda^{1/2}\bigr) x_i = \frac{m}{\sqrt{\lambda}}\, x_i.
\]
This produces the eigenvalue $\frac{1}{2}\bigl(m + \sqrt{\lambda}\cdot \frac{m}{\sqrt{\lambda}}\bigr) = m$ of $J$.

Second, for each $j \in \{1, \dots, L\}$, put $\theta := \frac{\pi j}{L+1} \in (0, \pi)$ and define
\[
  x_i := \sin\bigl((i + 1)\theta\bigr) - \zeta \sin(i\theta) \qquad (0 \le i \le L).
\]
By the identity $\sin(i\theta) + \sin((i+2)\theta) = 2\cos\theta \sin((i+1)\theta)$, this sequence satisfies $x_{i-1} + x_{i+1} = (2\cos\theta) x_i$ for all $0 \le i \le L$, where $x_{-1} = \sin(0) - \zeta\sin(-\theta) = \zeta \sin\theta = \zeta x_0$. At the right boundary, $\sin((L+1)\theta) = \sin(\pi j) = 0$ implies
\[
  x_L = -\zeta \sin(L\theta) = \zeta (-1)^j \sin\theta,
  \qquad
  x_{L+1} = \sin((L+2)\theta) = (-1)^j \sin\theta = \zeta^{-1} x_L.
\]
Moreover $x_0 = \sin\theta \neq 0$, so $x \neq 0$. Thus $2\cos\theta$ is an eigenvalue of $N_0$, yielding the eigenvalue $\frac{m}{2} + \sqrt{\lambda}\cos\frac{\pi j}{L+1}$ of $J$.

Since $\frac{m}{\sqrt{\lambda}} = \sqrt{\lambda} + \frac{1}{\sqrt{\lambda}} > 2 > 2\cos\frac{\pi j}{L+1}$ for $1 \le j \le L$, these $L + 1$ eigenvalues are pairwise distinct and therefore exhaust the spectrum of $J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:t7}]
Let $A_0, A_1, \dots, A_L$ be pairwise disjoint finite sets with $|A_i| = N \lambda^i$, and put $E := \bigsqcup_{i=0}^L A_i$. Then $|E| = N \sum_{i=0}^L \lambda^i = N\frac{\lambda^{L+1}-1}{\lambda - 1}$. Define $y \in \R^E$ by
\[
  y_e := -\bigl(-\lambda^{-1}\bigr)^i \qquad \text{for } e \in A_i.
\]
We form $\cQ$ from three types of $m$-element subsets of $E$, distributing the total weight of each family equally over all columns in that family (all families are nonempty since $N \ge m > \lambda$):
\begin{itemize}[nosep]
  \item \emph{Transition family of type $i$ ($0 \le i < L$):} all $m$-sets consisting of $1$ element of $A_i$ and $\lambda$ elements of $A_{i+1}$, with total weight $\lambda^i$. Every column $Q$ in this family has $(B^\top y)_Q = -(-\lambda^{-1})^i (1 + \lambda(-\lambda^{-1})) = 0$.
  \item \emph{Bottom cap:} all $m$-subsets of $A_0$, with total weight $1/m$. Every column $Q$ here has $(B^\top y)_Q = -m$.
  \item \emph{Top cap:} all $m$-subsets of $A_L$, with total weight $\lambda^L / m$. Since $L$ is even, $y_e = -\lambda^{-L}$ on $A_L$, so every column $Q$ here has $(B^\top y)_Q = -m\lambda^{-L}$.
\end{itemize}
Thus $B^\top y \le 0$.

\smallskip
\noindent\emph{Row loads and $L^1$ ratios.}
Let $S_i := \sum_{e \in A_i} s_e$ be the total load on $A_i$. Then $S_0 = 1 + m \cdot \frac{1}{m} = 2$, $S_i = \lambda^i + \lambda \cdot \lambda^{i-1} = 2\lambda^i$ for $0 < i < L$, and $S_L = \lambda \cdot \lambda^{L-1} + m \cdot \frac{\lambda^L}{m} = 2\lambda^L$. By permutation symmetry within each block $A_i$, every $e \in E$ has the constant load
\[
  s_e = \frac{S_i}{|A_i|} = \frac{2\lambda^i}{N\lambda^i} = \frac{2}{N}.
\]
Consequently,
\[
  \|y\|_{L^1(s)} = \sum_{i=0}^L S_i \lambda^{-i} = \sum_{i=0}^L 2 = 2(L + 1),
  \qquad
  \|B^\top y\|_{L^1(w)} = \frac{1}{m} \cdot m + \frac{\lambda^L}{m} \cdot m\lambda^{-L} = 2,
\]
which proves~(1). Since $\sum_{e \in E} s_e y_e = \sum_{Q \in \cQ} w_Q (B^\top y)_Q = -2$, we have $\sum_{e \in E} s_e y_e^- - \sum_{e \in E} s_e y_e^+ = 2$ and $\sum_{e \in E} s_e y_e^- + \sum_{e \in E} s_e y_e^+ = 2(L + 1)$, giving $\sum s_e y_e^- = L + 2$ and $\sum s_e y_e^+ = L$, which proves~(2).

\smallskip
\noindent\emph{Spectrum of $\cG$.}
Decompose $\R^E = V_\parallel \oplus V_\perp$ orthogonally, where $V_\parallel$ consists of vectors constant on each block $A_i$ and $V_\perp = \bigoplus_{i=0}^L V_{\perp,i}$ consists of vectors summing to zero on each $A_i$. Within every family of columns, elements are chosen uniformly inside each block and independently between blocks; hence $V_\parallel$ and each summand $V_{\perp,i}$ are $\cG$-invariant.

On $V_{\perp,i}$: if $J$ is a uniform $q$-subset of a finite set $A$ of size $M \ge q$ and $f : A \to \R$ satisfies $\sum_{a \in A} f(a) = 0$, then
\[
  \E\Bigl[\Bigl(\sum_{a \in J} f(a)\Bigr)^2\Bigr]
  = \frac{q}{M}\sum_{a \in A} f(a)^2 + \frac{q(q-1)}{M(M-1)}\sum_{a \neq b} f(a)f(b)
  = \frac{q}{M}\Bigl(1 - \frac{q - 1}{M - 1}\Bigr)\sum_{a \in A} f(a)^2.
\]
For $u \in V_{\perp,i}$, write $f = D_s^{-1/2} u = (|A_i|/S_i)^{1/2} u$. A column family of total weight $W_{\mathrm{fam}}$ selecting $q$ elements uniformly from $A_i$ contributes $\frac{q W_{\mathrm{fam}}}{S_i}\bigl(1 - \frac{q-1}{|A_i|-1}\bigr)\|u\|_2^2$ to $\langle u, \cG u \rangle$. Since each of the two families touching $A_i$ supplies load $q W_{\mathrm{fam}} = S_i / 2$, the matrix $\cG$ acts on $V_{\perp,i}$ as multiplication by the scalar
\begin{align*}
  \nu_0 &:= \frac{1}{2}\cdot 1 + \frac{1}{2}\Bigl(1 - \frac{m - 1}{N - 1}\Bigr) = 1 - \frac{\lambda}{2(N - 1)} && (i = 0,\ q \in \{1, m\}), \\
  \nu_i &:= \frac{1}{2}\cdot 1 + \frac{1}{2}\Bigl(1 - \frac{\lambda - 1}{N\lambda^i - 1}\Bigr) = 1 - \frac{\lambda - 1}{2(N\lambda^i - 1)} && (0 < i < L,\ q \in \{1, \lambda\}), \\
  \nu_L &:= \frac{1}{2}\Bigl(1 - \frac{\lambda - 1}{N\lambda^L - 1}\Bigr) + \frac{1}{2}\Bigl(1 - \frac{m - 1}{N\lambda^L - 1}\Bigr) = 1 - \frac{2\lambda - 1}{2(N\lambda^L - 1)} && (i = L,\ q \in \{\lambda, m\}).
\end{align*}
Clearly $\nu_0 \le \nu_i$ for $0 < i < L$. Moreover, $\nu_0 \le \nu_L$ is equivalent to $(2\lambda - 1)(N - 1) \le \lambda(N\lambda^L - 1)$, which already holds for $L = 1$ since $\lambda(N\lambda - 1) - (2\lambda - 1)(N - 1) = N(\lambda - 1)^2 + (\lambda - 1) > 0$. Thus $\lambda_{\min}(\cG|_{V_\perp}) = 1 - \frac{\lambda}{2(N-1)}$.

On $V_\parallel$: parameterize $f = D_s^{-1/2} u \in V_\parallel$ by its block values $v_i := \lambda^{-i/2} x_i / \sqrt{2}$ on $A_i$, so that $\|u\|_2^2 = \sum_{i=0}^L S_i v_i^2 = \|x\|_2^2$. The quadratic form is
\begin{align*}
  \langle u, \cG u \rangle
  &= \sum_{i=0}^{L-1} \lambda^i (v_i + \lambda v_{i+1})^2 + m v_0^2 + m\lambda^L v_L^2 \\
  &= \frac{1}{2}\left[\sum_{i=0}^{L-1} (x_i + \sqrt{\lambda}\, x_{i+1})^2 + m x_0^2 + m x_L^2\right]
  = x^\top J x,
\end{align*}
where $J$ is the matrix of Lemma~\ref{lem:barrier-tridiag} (using $1 + \lambda = m$). By Lemma~\ref{lem:barrier-tridiag}, the least eigenvalue of $J$ occurs at $j = L$ and equals
\[
  \frac{m}{2} - \sqrt{\lambda}\cos\frac{\pi}{L + 1}
  = \frac{m - 2\sqrt{\lambda}}{2} + \sqrt{\lambda}\Bigl(1 - \cos\frac{\pi}{L + 1}\Bigr)
  = \rhom + \sqrt{\lambda}\Bigl(1 - \cos\frac{\pi}{L + 1}\Bigr).
\]
Hence $\lambda_{\min}(\cG)$ equals the claimed minimum.

\smallskip
\noindent\emph{Global rank-one deflation.}
Because $B^\top \1 = m\1$, the unit vector $v_0 := D_s^{1/2}\1 / \sqrt{s(E)} \in V_\parallel$ satisfies $\cG v_0 = m v_0$. The subtracted term in $\widetilde{\cG}$ is precisely $(m - 1) v_0 v_0^\top$, which shifts the eigenvalue $m$ along $v_0$ down to $1$ and leaves all other eigenvalues unchanged. Since $1 > 1 - \frac{\lambda}{2(N-1)}$, the shifted eigenvalue never attains the minimum, so $\lambda_{\min}(\widetilde{\cG}) = \lambda_{\min}(\cG)$. This establishes~(3). The final assertion follows immediately since $N - 1 \ge \lambda/(2\eta)$ implies $1 - \frac{\lambda}{2(N-1)} \ge 1 - \eta$ while $\rhom + \sqrt{\lambda}(1 - \cos\frac{\pi}{L+1}) > \rhom$.
\end{proof}

\subsection{Sharp converse above \texorpdfstring{$\rhom$}{rho\_m*}}\label{subsec:barrier-converse}

We now prove Theorem~\ref{thm:main-barrier}(i), showing that $\rhom$ is the exact threshold for purely spectral $L^1$ coercivity. The proof extends the signed-root kernel $z_e = \sgn(y_e)\sqrt{|y_e|}$ introduced by Badalov~\cite[Section~3]{Badalov2026} for $m = 3$ to every $m \ge 2$ with optimal dependence on $\rho - \rhom$.

\begin{theorem}[Sharp spectral coercivity above $\rhom$]\label{thm:t7-plus}
Let $m \ge 2$ and let $B \in \{0,1\}^{E \times \cQ}$ be an $m$-uniform incidence matrix with positive weights $w$ and $s = Bw$. If $\cG = D_s^{-1/2} B D_w B^\top D_s^{-1/2} \succeq \rho I$ with $\rho > \rhom$, then for every $y \in \R^E$,
\[
  \|B^\top y\|_{L^1(w)} \ge \frac{2\bigl(\sqrt{\rho} - \sqrt{\rhom}\bigr)^2}{(\sqrt{m - 1} + 1)^2} \|y\|_{L^1(s)}.
\]
Consequently, for $m \ge 3$ and $0 < \rho < 1$, a coercivity constant depending only on $(m, \rho)$ exists if and only if $\rho > \rhom$.
\end{theorem}

\begin{proof}
Define $z \in \R^E$ by $z_e := \sgn(y_e)|y_e|^{1/2}$. Fix a column $Q \in \cQ$ and write $Y_Q := \sum_{e \in Q} |y_e|$ and $X_Q := |\sum_{e \in Q} y_e|$. We claim the pointwise inequality
\begin{equation}\label{eq:sqrt-pointwise}
  \Bigl|\sum_{e \in Q} z_e\Bigr|
  \le (\sqrt{\lambda} - 1)\sqrt{\frac{Y_Q}{2}} + (\sqrt{\lambda} + 1)\sqrt{\frac{X_Q}{2}}.
\end{equation}
If all entries $y_e$ ($e \in Q$) have the same sign (or are zero), then $X_Q = Y_Q$, so the right-hand side of~\eqref{eq:sqrt-pointwise} equals $\sqrt{2\lambda Y_Q} \ge \sqrt{m Y_Q} \ge \sum_{e \in Q} |y_e|^{1/2} = |\sum_{e \in Q} z_e|$ by Cauchy--Schwarz and $m = \lambda + 1 \le 2\lambda$.

Otherwise, $Q$ contains at least one strictly positive and at least one strictly negative coordinate of $y$, so each sign occurs on at most $\lambda = m - 1$ elements of $Q$. Let $a_+, a_- > 0$ be the sums of $|y_e|$ over $\{e \in Q : y_e > 0\}$ and $\{e \in Q : y_e < 0\}$, respectively. Then $\{a_+, a_-\} = \{(Y_Q + X_Q)/2,\; (Y_Q - X_Q)/2\}$. For any nonnegative reals $t_1, \dots, t_q$ ($q \le \lambda$) with sum $S$, we have $\sqrt{S} \le \sum_{i=1}^q \sqrt{t_i} \le \sqrt{\lambda S}$. Applying this to the positive and negative parts yields
\[
  \Bigl|\sum_{e \in Q} z_e\Bigr|
  \le \sqrt{\lambda \max(a_+, a_-)} - \sqrt{\min(a_+, a_-)}
  = \sqrt{\lambda\,\frac{Y_Q + X_Q}{2}} - \sqrt{\frac{Y_Q - X_Q}{2}}.
\]
Since $0 \le X_Q \le Y_Q$, subadditivity gives $\sqrt{(Y_Q + X_Q)/2} \le \sqrt{Y_Q/2} + \sqrt{X_Q/2}$, while $(\sqrt{Y_Q/2} - \sqrt{X_Q/2})^2 = (Y_Q + X_Q)/2 - \sqrt{Y_Q X_Q} \le (Y_Q - X_Q)/2$ gives $\sqrt{(Y_Q - X_Q)/2} \ge \sqrt{Y_Q/2} - \sqrt{X_Q/2}$. Substituting these two bounds establishes~\eqref{eq:sqrt-pointwise}.

Now take $L^2(w)$ norms over $Q \in \cQ$. By the spectral hypothesis $\cG \succeq \rho I$ applied to $D_s^{1/2} z$,
\[
  \|B^\top z\|_{L^2(w)}^2 = \sum_{Q \in \cQ} w_Q (B^\top z)_Q^2 \ge \rho \sum_{e \in E} s_e z_e^2 = \rho \|y\|_{L^1(s)}.
\]
Meanwhile, $\sum_{Q \in \cQ} w_Q Y_Q = \sum_{e \in E} s_e |y_e| = \|y\|_{L^1(s)}$ and $\sum_{Q \in \cQ} w_Q X_Q = \|B^\top y\|_{L^1(w)}$. Applying Minkowski's inequality to~\eqref{eq:sqrt-pointwise} and noting $(\sqrt{\lambda} - 1)/\sqrt{2} = \sqrt{\rhom}$, we obtain
\[
  \sqrt{\rho}\,\|y\|_{L^1(s)}^{1/2}
  \le \sqrt{\rhom}\,\|y\|_{L^1(s)}^{1/2} + \frac{\sqrt{\lambda} + 1}{\sqrt{2}}\,\|B^\top y\|_{L^1(w)}^{1/2}.
\]
Subtracting $\sqrt{\rhom}\,\|y\|_{L^1(s)}^{1/2}$ and squaring yields the stated coercivity inequality.

For the ``only if'' direction when $m \ge 3$ and $0 < \rho \le \rhom$ with $\rho < 1$: choose $N \ge m$ large enough that $1 - \frac{\lambda}{2(N-1)} \ge \rho$. By Theorem~\ref{thm:t7}, every even $L \ge 2$ gives an $m$-uniform system with $\lambda_{\min}(\cG) \ge \rho$ and $\|B^\top y\|_{L^1(w)} / \|y\|_{L^1(s)} = \frac{1}{L+1} \to 0$.
\end{proof}

\section{Delocalized \texorpdfstring{$L^1$}{L1} Coercivity}\label{sec:theorem-c}

In this section we prove Theorem~\ref{thm:main-thmc} (restated as Theorem~\ref{thm:thmc} below), derive its convex-duality consequence for solving $Bx = b$ near $w$, and prove Lemma~\ref{lem:lemma-v}, which verifies the structural hypotheses~(H1) and~(H4) simultaneously for $G^{(k)}(n,p)$ and all of its subhypergraphs.

\subsection{Setup and statement}\label{subsec:thmc-setup}

Fix integers $k \ge 1$ and $m \ge 2$, and real parameters $p > 0$, $C_0 \ge 1$, $\lambda_0 > 0$, and $\gamma \ge 0$. Let $E \subseteq \binom{[n]}{k}$ be finite and nonempty, and let $\cQ$ be a finite family of $m$-element subsets of $E$ with $\{0,1\}$ incidence matrix $B \in \{0,1\}^{E \times \cQ}$, positive weights $w \in \R_{>0}^{\cQ}$, and row-load vector $s := Bw$. For $y \in \R^E$, write
\[
  X_Q := (B^\top y)_Q = \sum_{e \in Q} y_e,
  \qquad
  D(y) := \sum_{Q \in \cQ} w_Q |X_Q| = \|B^\top y\|_{L^1(w)},
\]
and set $K := B D_w B^\top - D_s$, so $K_{ee} = 0$ and $K_{ef} = \sum_{Q \ni e,f} w_Q \ge 0$ for distinct $e, f \in E$. For $R \subseteq [n]$, put $\starop_E(R) := \{e \in E : R \subseteq e\}$ (in particular $\starop_E(\emptyset) = E$ and $\starop_E(e) = \{e\}$ for $e \in E$).

Recall hypotheses~(H0)--(H4) from Theorem~\ref{thm:main-thmc}:
\begin{enumerate}[label=\textup{(H\arabic*)},start=0,nosep]
  \item $s_e \le C_0$ for all $e \in E$;
  \item $|\starop_E(R)| \le C_0 p n^{k-|R|}$ for all $R \subseteq [n]$ with $0 \le |R| \le k - 1$;
  \item $K = P + \cE$ with $P_{ee} = \cE_{ee} = 0$, $0 \le P_{ef} \le C_0 / (p n^{k-|e \cap f|})$ for $e \neq f$, and $\opnorm{\cE} \le \gamma$;
  \item $B D_w B^\top \succeq \lambda_0 I$ on $\R^E$;
  \item (vacuous for $k = 1$) for all $0 \le i < t < k$ and $0 \le i < j < k$ with $t + j = k + i$, every $S \subseteq [n]$ of size $i$, every family $U$ of $t$-sets containing $S$, and every family $V$ of $j$-sets containing $S$,
  \begin{align*}
    e_S(U, V) &:= \bigl|\{(R', R) \in U \times V : R' \cap R = S,\; R' \cup R \in E\}\bigr| \\
    &\le C_0 p |U||V| + \gamma \sqrt{p n^{k-t} \cdot p n^{k-j}}\sqrt{|U||V|}.
  \end{align*}
\end{enumerate}

Observe that~(H3) applied to standard basis vectors yields $s_e \ge \lambda_0$ for all $e \in E$; combined with~(H0), this implies $\lambda_0 \le C_0$. Because only upper edge-count bounds are assumed in~(H1) and~(H4), those two hypotheses pass automatically to every subhypergraph $E' \subseteq E$. The matrix split~(H2) passes under principal compression when the new off-diagonal matrix $K'$ equals the principal submatrix $K|_{E' \times E'}$, by restricting $P$ and $\cE$; if columns are removed, the new off-diagonal matrix may differ from that compression, and the omitted-column perturbation must be bounded separately (for example, by Schur's test in Sections~\ref{sec:all-t} and~\ref{sec:dense-hosts}). Hypothesis~(H3) is verified on the final system.

\begin{theorem}[Theorem~C]\label{thm:thmc}
Assume \textup{(H0)--(H4)}, and define
\[
  \Lambda := \frac{4 m (k + 2) 6^k C_0^2}{\lambda_0},
  \qquad
  \gamma_0 := \frac{\lambda_0}{2^{k+4} m C_0 \Lambda^k},
  \qquad
  \ccoer := \frac{\lambda_0}{2^{k+1} m C_0 \Lambda^k}.
\]
If $\gamma \le \gamma_0$, then every $y \in \R^E$ satisfies
\[
  D(y) = \sum_{Q \in \cQ} w_Q |(B^\top y)_Q| \ge \ccoer \|y\|_1.
\]
\end{theorem}

Note that $\Lambda \ge 1$ since $\lambda_0 \le C_0$ and $C_0 \ge 1$, and the constants depend in the acyclic order $(k, m, C_0, \lambda_0) \to \Lambda \to (\gamma_0, \ccoer)$. The proof never requires columns to be cliques; it holds for any $m$-uniform family $\cQ$ on $E \subseteq \binom{[n]}{k}$.

\subsection{Proof of Theorem~\texorpdfstring{\ref{thm:thmc}}{C}}\label{subsec:thmc-proof}

Fix a nonzero vector $y \in \R^E$. Define the normalized star averages
\[
  a_R := \frac{1}{p n^{k - |R|}} \sum_{e \in \starop_E(R)} |y_e| \quad (0 \le |R| \le k - 1),
  \qquad
  a_e := |y_e| \quad (e \in E).
\]
Combine all levels $|R| \in \{0, \dots, k\}$ into a single multiscale test weight on edges and columns:
\[
  M_e := \max_{R \subseteq e} \frac{a_R}{\Lambda^{|R|}} \quad (e \in E),
  \qquad
  M_Q := \max_{e \in Q} M_e \quad (Q \in \cQ).
\]
Because $y \neq 0$, we have $a_\emptyset = \|y\|_1 / (p n^k) > 0$, so $M_e > 0$ for all $e \in E$. Immediately from the definition,
\begin{equation}\label{eq:thmc-basic}
  |y_e| \le \Lambda^k M_e \qquad \text{and} \qquad a_R \le \Lambda^{|R|} M_e \quad \text{for all } R \subseteq e \in E.
\end{equation}
For each real $T > 0$, define the level sets and truncated vector
\[
  E_{\le T} := \{e \in E : M_e \le T\},
  \qquad
  E_{> T} := E \setminus E_{\le T},
  \qquad
  u_T := y \mathbf{1}_{E_{\le T}},
\]
and set the weighted quadratic energy
\[
  A := \sum_{e \in E} \frac{y_e^2}{M_e}.
\]

We establish five short lemmas bounding $\sum_{Q \in \cQ} w_Q X_Q^2 / M_Q$ from above in terms of $D(y)$ and from below in terms of $A$.

\begin{lemma}[Upper energy bound]\label{lem:thmc-1}
$\displaystyle \sum_{Q \in \cQ} w_Q \frac{X_Q^2}{M_Q} \le m \Lambda^k D(y)$.
\end{lemma}

\begin{proof}
By~\eqref{eq:thmc-basic}, $|X_Q| \le \sum_{e \in Q} |y_e| \le \sum_{e \in Q} \Lambda^k M_e \le m \Lambda^k M_Q$ for every $Q \in \cQ$, whence $X_Q^2 / M_Q \le m \Lambda^k |X_Q|$. Multiplying by $w_Q$ and summing over $Q \in \cQ$ gives the result.
\end{proof}

\begin{lemma}[Mass comparison]\label{lem:thmc-2}
$\displaystyle \sum_{e \in E} M_e \le 2^k C_0 \|y\|_1$, $\displaystyle \|y\|_1 \le 2^k C_0 A$, and $\displaystyle A \le \Lambda^k \|y\|_1$.
\end{lemma}

\begin{proof}
Since $\Lambda \ge 1$, $M_e \le \sum_{R \subseteq e} a_R$. Summing over $e \in E$ and reversing the order of summation gives
\[
  \sum_{e \in E} M_e \le \sum_{R} |\starop_E(R)| a_R,
\]
where $R$ ranges over all subsets of edges in $E$. For $|R| < k$, hypothesis~(H1) gives $|\starop_E(R)| a_R \le C_0 \sum_{e \in \starop_E(R)} |y_e|$. For $|R| = k$, the term is $|y_R| \le C_0 |y_R|$. Each edge $e \in E$ has $2^k$ subsets $R \subseteq e$, so $\sum_{e \in E} M_e \le 2^k C_0 \|y\|_1$. By Cauchy--Schwarz,
\[
  \|y\|_1^2 = \Bigl(\sum_{e \in E} \frac{|y_e|}{\sqrt{M_e}}\sqrt{M_e}\Bigr)^2
  \le \Bigl(\sum_{e \in E} \frac{y_e^2}{M_e}\Bigr)\Bigl(\sum_{e \in E} M_e\Bigr)
  \le A \cdot 2^k C_0 \|y\|_1,
\]
which yields $\|y\|_1 \le 2^k C_0 A$. Finally, $|y_e| \le \Lambda^k M_e$ implies $y_e^2 / M_e \le \Lambda^k |y_e|$, giving $A \le \Lambda^k \|y\|_1$.
\end{proof}

\begin{lemma}[Layered spectral lower bound]\label{lem:thmc-3}
We have
\[
  \sum_{Q \in \cQ} w_Q \frac{X_Q^2}{M_Q} \ge \lambda_0 A - m\,\mathrm{Err},
  \qquad
  \mathrm{Err} := \int_0^\infty T^{-2} \sum_{e \in E_{\le T}} \sum_{f \in E_{> T}} y_e^2 K_{ef} \, dT.
\]
\end{lemma}

\begin{proof}
Using the identity $M_Q^{-1} = \int_{M_Q}^\infty T^{-2}\,dT$ together with the equivalence $M_Q \le T \iff Q \subseteq E_{\le T}$ (in which case $X_Q = (B^\top u_T)_Q$), we obtain
\[
  \sum_{Q \in \cQ} w_Q \frac{X_Q^2}{M_Q}
  = \int_0^\infty T^{-2} \sum_{Q \subseteq E_{\le T}} w_Q (B^\top u_T)_Q^2 \, dT.
\]
For every fixed $T > 0$, applying~(H3) to $u_T \in \R^E$ yields
\[
  \sum_{Q \subseteq E_{\le T}} w_Q (B^\top u_T)_Q^2
  = \sum_{Q \in \cQ} w_Q (B^\top u_T)_Q^2 - \sum_{Q \not\subseteq E_{\le T}} w_Q (B^\top u_T)_Q^2
  \ge \lambda_0 \|u_T\|_2^2 - \sum_{Q \not\subseteq E_{\le T}} w_Q (B^\top u_T)_Q^2.
\]
Whenever $Q \not\subseteq E_{\le T}$, Cauchy--Schwarz gives $(B^\top u_T)_Q^2 = \bigl(\sum_{e \in Q \cap E_{\le T}} y_e\bigr)^2 \le m \sum_{e \in Q \cap E_{\le T}} y_e^2$, and $|Q \cap E_{> T}| \ge 1$. Hence
\[
  \sum_{Q \not\subseteq E_{\le T}} w_Q (B^\top u_T)_Q^2
  \le m \sum_{Q \in \cQ} w_Q \sum_{e \in Q \cap E_{\le T}} \sum_{f \in Q \cap E_{> T}} y_e^2
  = m \sum_{e \in E_{\le T}} \sum_{f \in E_{> T}} y_e^2 K_{ef}.
\]
The finite-set sums are step functions of $T$. After multiplication by $T^{-2}$, the weighted integrands are integrable: they vanish below $\min_e M_e$, the error vanishes above $\max_e M_e$, and the remaining energy tail is bounded by a constant times $T^{-2}$, with $\int_0^\infty T^{-2} \|u_T\|_2^2\,dT = \sum_{e \in E} y_e^2 \int_{M_e}^\infty T^{-2}\,dT = A$.
\end{proof}

Since $E_{\le T} \cap E_{> T} = \emptyset$, only off-diagonal pairs $e \neq f$ appear in $\mathrm{Err}$. Substituting $K = P + \cE$ from~(H2) decomposes $\mathrm{Err} = \mathrm{Err}_{\cE} + \mathrm{Err}_P$.

\begin{lemma}[Noise contribution]\label{lem:thmc-4}
$\displaystyle \mathrm{Err}_{\cE} \le \gamma \Lambda^k 2^k C_0 A$.
\end{lemma}

\begin{proof}
For each fixed $T > 0$, let $v_T \in \R^E$ have coordinates $(v_T)_e = y_e^2 \1_{e \in E_{\le T}}$. On $E_{\le T}$, \eqref{eq:thmc-basic} gives $|y_e| \le \Lambda^k M_e \le \Lambda^k T$, so $\|v_T\|_2 \le \Lambda^k T \|u_T\|_2$. By~(H2),
\[
  \sum_{e \in E_{\le T}} \sum_{f \in E_{> T}} y_e^2 \cE_{ef}
  = \langle v_T, \cE \1_{E_{> T}} \rangle
  \le \gamma \|v_T\|_2 |E_{> T}|^{1/2}
  \le \gamma \Lambda^k T \|u_T\|_2 |E_{> T}|^{1/2}.
\]
Integrating against $T^{-2}\,dT$ and applying Cauchy--Schwarz in $T$ gives
\[
  \mathrm{Err}_{\cE}
  \le \gamma \Lambda^k \int_0^\infty T^{-1} \|u_T\|_2 |E_{> T}|^{1/2}\,dT
  \le \gamma \Lambda^k \Bigl(\int_0^\infty T^{-2} \|u_T\|_2^2\,dT\Bigr)^{1/2} \Bigl(\int_0^\infty |E_{> T}|\,dT\Bigr)^{1/2}.
\]
The first integral equals $A$ and the second equals $\sum_{e \in E} M_e$, which by Lemma~\ref{lem:thmc-2} is at most $2^k C_0 \|y\|_1 \le (2^k C_0)^2 A$. Taking square roots completes the proof.
\end{proof}

\begin{lemma}[Delocalized mean contribution]\label{lem:thmc-5}
$\displaystyle \mathrm{Err}_P \le \frac{(k + 2) 6^k C_0^2}{\Lambda} A + \gamma^2 \Lambda^{2k} 2^k C_0 A$.
\end{lemma}

\begin{proof}
Fix $T > 0$ and $e \in E_{\le T}$. For every $f \in E_{> T}$, we have $M_f > T$, so we may choose a \emph{witness} subset $R \subseteq f$ with $a_R > \Lambda^{|R|} T$. Since $e \in E_{\le T}$, \eqref{eq:thmc-basic} implies $R \not\subseteq e$. Put
\[
  R' := e \cap f, \qquad S := R \cap e = R \cap R',
  \qquad t := |R'| < k, \qquad j := |R| \le k, \qquad i := |S| < j.
\]
Note that $S \subseteq e$ implies $a_S \le \Lambda^i T$, and $|R \cup R'| = t + j - i \le k$ (since $R \cup R' \subseteq f$). We bound $\sum_{f \in E_{> T}} P_{ef}$ by splitting over $(R', S, j)$ into three cases.

\smallskip
\noindent\emph{Case A: $j = k$ (so $R = f$, $|y_f| > \Lambda^k T$, and $S = R'$).}
For a fixed proper subset $R' \subsetneq e$ of size $t$, the number of $f \in \starop_E(R')$ with $|y_f| > \Lambda^k T$ is at most
\[
  (\Lambda^k T)^{-1} \sum_{f \in \starop_E(R')} |y_f| = \frac{p n^{k-t} a_{R'}}{\Lambda^k T}.
\]
By~(H2), each such $f$ with $e \cap f = R'$ satisfies $P_{ef} \le C_0 / (p n^{k-t})$. Since $R' \subseteq e \in E_{\le T}$, we have $a_{R'} \le \Lambda^t T$, so their contribution is at most $C_0 a_{R'} / (\Lambda^k T) \le C_0 \Lambda^{t - k} \le C_0 / \Lambda$. Summing over all proper subsets $R' \subsetneq e$ gives at most $2^k C_0 / \Lambda$.

\smallskip
\noindent\emph{Heavy-subset count.}
For $j < k$ and $S \subseteq [n]$ of size $i < j$, set
\[
  V_S^j(T) := \bigl\{R \supsetneq S : |R| = j,\; a_R > \Lambda^j T\bigr\}.
\]
Whenever $a_S \le \Lambda^i T$, Markov's inequality and double counting give
\begin{equation}\label{eq:thmc-heavy}
  |V_S^j(T)|
  \le \frac{1}{\Lambda^j T} \sum_{R \supset S,\, |R| = j} a_R
  = \binom{k - i}{j - i} \frac{n^{j - i} a_S}{\Lambda^j T}
  \le 2^k n^{j - i} \Lambda^{i - j},
\end{equation}
because each edge $f \in \starop_E(S)$ contains $\binom{k-i}{j-i}$ sets $R \supset S$ of size $j$, and $(p n^{k-i})/(p n^{k-j}) = n^{j-i}$.

\smallskip
\noindent\emph{Case B: $j < k$ and $|R \cup R'| < k$.}
For fixed $S \subseteq R' \subsetneq e$ and $j \in \{i + 1, \dots, k - 1\}$, there are at most $|V_S^j(T)|$ choices for the witness $R \in V_S^j(T)$. For each such $R$, hypothesis~(H1) bounds the number of edges $f \supseteq R \cup R'$ by $C_0 p n^{k - t - j + i}$. Combining with~(H2) and~\eqref{eq:thmc-heavy}, the contribution is at most
\[
  \frac{C_0}{p n^{k - t}} \cdot 2^k n^{j - i} \Lambda^{i - j} \cdot C_0 p n^{k - t - j + i}
  = 2^k C_0^2 \Lambda^{i - j} \le \frac{2^k C_0^2}{\Lambda}.
\]
There are at most $3^k$ pairs $S \subseteq R' \subseteq e$ and at most $k - 1$ values of $j$, giving a total contribution of at most $(k - 1) 6^k C_0^2 / \Lambda$.

\smallskip
\noindent\emph{Case C: $j < k$ and $|R \cup R'| = k$.}
Here $f = R \cup R'$ is uniquely determined by $R$ and $R'$, and $t + j = k + i$. Because $i < j < k$, we also have $i < t < k$, so $(i; t, j)$ is an admissible triple for~(H4). (When $k = 1$, Case~C is vacuous.) Fix such a triple $(i; t, j)$ and set
\[
  \beta := \frac{2^{k+1} C_0}{\Lambda}.
\]
For $S \subseteq [n]$ of size $i$ and a $t$-set $R' \supset S$, define
\begin{align*}
  \deg_S(R') &:= \bigl|\{R \in V_S^j(T) : R \cap R' = S,\; R \cup R' \in E\}\bigr|, \\
  U_S^{t,j}(T) &:= \bigl\{R' \supset S : |R'| = t,\; \deg_S(R') > \beta p n^{k-t}\bigr\}.
\end{align*}

\emph{Good pairs ($R' \notin U_S^{t,j}(T)$):} For fixed $S \subseteq R' \subsetneq e$, there are at most $\deg_S(R') \le \beta p n^{k-t}$ edges $f = R \cup R'$, each with $P_{ef} \le C_0 / (p n^{k-t})$, contributing at most $C_0 \beta = 2^{k+1} C_0^2 / \Lambda$. Since $j = k + i - t$ is determined by $(R', S)$, summing over at most $3^k$ pairs $S \subseteq R' \subseteq e$ gives at most $2 \cdot 6^k C_0^2 / \Lambda$.

\emph{Bad pairs ($R' \in U_S^{t,j}(T)$):} For a single bad pair $(R', S)$, we use the trivial upper bound: all $f \in \starop_E(R')$ with $e \cap f = R'$ contribute at most $\frac{C_0}{p n^{k-t}} \cdot C_0 p n^{k-t} = C_0^2$ by~(H1) and~(H2). To count how often $R' \in U_S^{t,j}(T)$ occurs, suppose $a_S \le \Lambda^i T$ and $U_S^{t,j}(T) \neq \emptyset$. Applying~(H4) to $U = U_S^{t,j}(T)$ and $V = V_S^j(T)$ gives
\[
  \beta p n^{k-t} |U| < e_S(U, V) \le C_0 p |U||V| + \gamma p n^{k - (t+j)/2} (|U||V|)^{1/2}.
\]
Because $j - i = k - t$ and $i < j$, \eqref{eq:thmc-heavy} yields $C_0 p |V| \le 2^k C_0 \Lambda^{-1} p n^{k-t} = \frac{\beta}{2} p n^{k-t}$. Absorbing the first term into the left-hand side and squaring gives
\begin{equation}\label{eq:thmc-bad-size}
  |U_S^{t,j}(T)| \le \Bigl(\frac{2\gamma}{\beta}\Bigr)^2 n^{t - j} |V_S^j(T)|.
\end{equation}
For the following sum, restrict $S$ to $\mathscr{S}_i(T) := \{S \subseteq [n] : |S| = i,\; a_S \le \Lambda^i T\}$ and put $\widehat{U}_S := \{R' \in U_S^{t,j}(T) : a_{R'} \le \Lambda^t T\}$. Every nonzero bad-pair term coming from an edge $e \in E_{\le T}$ satisfies $a_{R'} \le \Lambda^t T$ and $a_S \le \Lambda^i T$, hence is indexed by $S \in \mathscr{S}_i(T)$ and $R' \in \widehat{U}_S$. For every $R' \in \widehat{U}_S$, \eqref{eq:thmc-basic} gives
\[
  \sum_{e \in E_{\le T} \cap \starop_E(R')} y_e^2
  \le \Lambda^k T \sum_{e \in \starop_E(R')} |y_e|
  = \Lambda^k T \cdot p n^{k-t} a_{R'}
  \le \Lambda^{k+t} T^2 p n^{k-t}.
\]
For $S \in \mathscr{S}_i(T)$, \eqref{eq:thmc-bad-size} bounds $|\widehat{U}_S| \le |U_S^{t,j}(T)|$. Multiplying by $C_0^2$, summing over $S \in \mathscr{S}_i(T)$ and $R' \in \widehat{U}_S$, extending the resulting nonnegative upper sum to all $i$-sets $S$, and using $n^{k-t} n^{t-j} = n^{k-j}$, we obtain
\[
  \sum_{S \in \mathscr{S}_i(T)} \sum_{R' \in \widehat{U}_S} C_0^2 \sum_{e \in E_{\le T} \cap \starop_E(R')} y_e^2
  \le C_0^2 \Lambda^{k+t} T^2 \Bigl(\frac{2\gamma}{\beta}\Bigr)^2 p n^{k-j} \sum_{|S|=i} |V_S^j(T)|.
\]
Every $j$-set $R$ contains $\binom{j}{i}$ subsets $S$ of size $i$, so $\sum_{|S|=i} |V_S^j(T)| \le \binom{j}{i} |\{R : |R| = j,\; a_R > \Lambda^j T\}|$. Integrating against $T^{-2}\,dT$, the factor $T^2$ cancels, and
\[
  \int_0^\infty p n^{k-j} \bigl|\{R : |R| = j,\; a_R > \Lambda^j T\}\bigr|\,dT
  = \Lambda^{-j} \sum_{|R| = j} p n^{k-j} a_R
  = \Lambda^{-j} \binom{k}{j} \|y\|_1.
\]
Substituting $(2/\beta)^2 = \Lambda^2 / (4^k C_0^2)$ and noting that $t = k + i - j \le k - 1$ and $j \ge 1$ imply $k + (k + i - j) - j + 2 \le 2k$ (with $\Lambda \ge 1$), the integrated bad-pair total $\mathrm{Err}_{P,\mathrm{bad}}$ over all valid triples $(i; t, j)$ (parameterized by $0 \le i < j < k$) satisfies
\begin{align*}
  \mathrm{Err}_{P,\mathrm{bad}}
  &\le \gamma^2 4^{-k} \sum_{0 \le i < j < k} \binom{j}{i}\binom{k}{j} \Lambda^{k + (k + i - j) - j + 2} \|y\|_1 \\
  &\le \gamma^2 (3/4)^k \Lambda^{2k} \|y\|_1
  \le \gamma^2 \Lambda^{2k} 2^k C_0 A,
\end{align*}
using $\sum_{j=0}^k \binom{k}{j} \sum_{i=0}^j \binom{j}{i} = 3^k$ and Lemma~\ref{lem:thmc-2}.

\smallskip
\noindent\emph{Collecting all cases.}
For every $T > 0$ and every $e \in E_{\le T}$, Cases~A, B, and C-good together contribute at most
\[
  \frac{2^k C_0 + (k - 1) 6^k C_0^2 + 2 \cdot 6^k C_0^2}{\Lambda}
  \le \frac{(k + 2) 6^k C_0^2}{\Lambda}.
\]
Multiplying by $T^{-2} y_e^2$ and integrating over $T \ge M_e$ yields $\frac{(k+2)6^k C_0^2}{\Lambda} A$. Adding the integrated bad-pair bound $\mathrm{Err}_{P,\mathrm{bad}}$ completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thmc}]
Combining Lemmas~\ref{lem:thmc-3}, \ref{lem:thmc-4}, and~\ref{lem:thmc-5} gives
\[
  \sum_{Q \in \cQ} w_Q \frac{X_Q^2}{M_Q}
  \ge A \left(\lambda_0 - m\left[\frac{(k + 2) 6^k C_0^2}{\Lambda} + \gamma \Lambda^k 2^k C_0 + \gamma^2 \Lambda^{2k} 2^k C_0\right]\right).
\]
By the definition of $\Lambda$, after multiplying by the outer factor $m$, the first term inside the brackets equals $\lambda_0 / 4$. Since $\gamma \le \gamma_0$, $m$ times the second term is at most $\lambda_0 / 16$. Moreover, $\lambda_0 \le C_0$ implies $\gamma \Lambda^k \le \lambda_0 / (2^{k+4} m C_0) \le 1$, so the third term is at most the second, and hence $m$ times the third term is also at most $\lambda_0 / 16$. The parenthesis is therefore at least $\lambda_0 / 2$. Applying Lemmas~\ref{lem:thmc-1} and~\ref{lem:thmc-2}, we conclude that
\[
  m \Lambda^k D(y) \ge \frac{\lambda_0}{2} A \ge \frac{\lambda_0}{2^{k+1} C_0} \|y\|_1,
\]
which rearranges to $D(y) \ge \ccoer \|y\|_1$.
\end{proof}

\subsection{Convex duality and verification of \texorpdfstring{\textup{(H1)} and \textup{(H4)}}{(H1) and (H4)}}\label{subsec:cor-c-and-v}

\begin{corollary}[Corollary~C$'$]\label{cor:cor-c-prime}
Under the hypotheses of Theorem~\ref{thm:thmc}, let $b \in \R^E$ be any target demand vector and set $\varepsilon := \|b - s\|_\infty / \ccoer$. Then there exists $x \in \R^{\cQ}$ satisfying $B x = b$ and
\[
  (1 - \varepsilon) w_Q \le x_Q \le (1 + \varepsilon) w_Q \qquad \text{for every } Q \in \cQ.
\]
In particular, $x > 0$ whenever $\|b - s\|_\infty < \ccoer$.
\end{corollary}

\begin{proof}
Consider the compact convex set $Z := \{B(w \circ z) : z \in \R^{\cQ},\; \|z\|_\infty \le 1\} \subseteq \R^E$, where $(w \circ z)_Q := w_Q z_Q$. Its support function is
\[
  h_Z(y) = \max_{\|z\|_\infty \le 1} \langle y, B(w \circ z) \rangle
  = \max_{\|z\|_\infty \le 1} \sum_{Q \in \cQ} w_Q (B^\top y)_Q z_Q
  = \sum_{Q \in \cQ} w_Q |(B^\top y)_Q| = D(y).
\]
By Theorem~\ref{thm:thmc}, $h_Z(y) \ge \ccoer \|y\|_1$ for every $y \in \R^E$. Since $\ccoer \|y\|_1$ is the support function of the cube $K_{\ccoer} := \{v \in \R^E : \|v\|_\infty \le \ccoer\}$, the separating hyperplane theorem implies $K_{\ccoer} \subseteq Z$. If $b = s$, set $x := w$; otherwise $(b - s)/\varepsilon \in K_{\ccoer} \subseteq Z$, so there exists $z \in \R^{\cQ}$ with $\|z\|_\infty \le 1$ and $B(w \circ z) = (b - s)/\varepsilon$, and setting $x := w \circ (\1 + \varepsilon z)$ gives $Bx = s + (b - s) = b$ with the stated bounds.
\end{proof}

Finally, we verify hypotheses~(H1) and~(H4) for $G^{(k)}(n,p)$ and simultaneously for every subhypergraph of $G^{(k)}(n,p)$ (including arbitrary intermediate hypergraphs in a sandwich, peeled cores, and random subhypergraphs of any host $H$).

\begin{lemma}[Lemma~V]\label{lem:lemma-v}
Fix an integer $k \ge 1$ and a real number $D > 0$. There exist constants $C_0, C_1 > 0$ depending only on $(k, D)$ such that whenever $p n \ge \ln n$, with probability $1 - O(n^{-D})$, the random hypergraph $G^{(k)}(n,p)$ and every subhypergraph $E \subseteq E(G^{(k)}(n,p))$ satisfy \textup{(H1)} and \textup{(H4)} with constant $C_0$ and $\gamma = C_1 \sqrt{\frac{\ln n}{p n}}$.
\end{lemma}

\begin{proof}
We use the Chernoff tail bound $\PP(\Bin(N, q) \ge x) \le 2^{-x}$ valid for all $x \ge 6 N q$ (since $6 > 2e$). Write $\ell := \ln n$.

\smallskip
\noindent\emph{Verification of \textup{(H1)}.}
For each $R \subseteq [n]$ with $|R| \le k - 1$, $|\starop_{G^{(k)}(n,p)}(R)|$ is binomially distributed with mean at most $p n^{k-|R|} \ge p n \ge \ell$. Taking $C_0 \ge \max\{6,\, (D + k)/\ln 2\}$, the probability that $|\starop(R)| \ge C_0 p n^{k-|R|} \ge C_0 \ell$ is at most $2^{-C_0 \ell} = n^{-C_0 \ln 2} \le n^{-(D+k)}$. Summing over all $O(n^{k-1})$ sets $R$ gives failure probability $O(n^{-D})$.

\smallskip
\noindent\emph{Verification of \textup{(H4)}.}
Assume $k \ge 2$. Fix an admissible triple $(i; t, j)$ with $0 \le i < t < k$, $0 \le i < j < k$, and $t + j = k + i$, a set $S \subseteq [n]$ of size $i$, and families $U, V$ of $t$-sets and $j$-sets containing $S$, with $|U| = u \ge 1$ and $|V| = v \ge 1$. Let $X$ be the number of edges $f \in E(G^{(k)}(n,p))$ of the form $f = R' \cup R$ with $(R', R) \in U \times V$ and $R' \cap R = S$. These candidate edges form a deterministic subset of $\binom{[n]}{k}$ of size at most $uv$, so $X$ is stochastically dominated by $\Bin(uv, p)$. For any constant $C_2 > 0$,
\[
  \PP\bigl(X \ge 6 p u v + C_2 (u + v)\ell\bigr)
  \le 2^{-C_2 (u + v)\ell} = n^{-C_2 \ln 2 \cdot (u + v)}.
\]
The number of choices for $(S, U, V)$ with given sizes $(u, v)$ is at most $n^k \cdot n^{k u} \cdot n^{k v} = n^{k + k(u+v)}$. Choosing $C_2 = C_2(k, D)$ large enough that $C_2 \ln 2 \ge D + 2k + 2$ and summing over all triples $(i; t, j)$, all $u, v \ge 1$, and all $(S, U, V)$ shows that with probability $1 - O(n^{-D})$, the bound $X \le 6 p u v + C_2 (u + v)\ell$ holds simultaneously for all choices.

Every $k$-edge $f$ arises from at most $2^k$ ordered pairs $(R', R)$ with $R' \cup R = f$, so
\[
  e_S(U, V) \le 6 \cdot 2^k p u v + 2^k C_2 (u + v)\ell.
\]
Write $\Delta_U := p n^{k-t}$ and $\Delta_V := p n^{k-j}$. On the event~(H1), we also have $e_S(U, V) \le C_0 u \Delta_U$ and $e_S(U, V) \le C_0 v \Delta_V$. If $u \le v$, then $u + v \le 2v$; using the elementary inequality $\min(x_1, x_2 + x_3) \le x_2 + \sqrt{x_1 x_3}$ for nonnegative reals, we deduce
\[
  e_S(U, V)
  \le 6 \cdot 2^k p u v + \sqrt{C_0 u \Delta_U \cdot 2^{k+1} C_2 v \ell}
  = 6 \cdot 2^k p u v + \sqrt{\frac{2^{k+1} C_0 C_2 \ell}{\Delta_V}} \sqrt{\Delta_U \Delta_V u v}.
\]
Because $j \le k - 1$, we have $\Delta_V = p n^{k-j} \ge p n$. The case $v \le u$ is symmetric (using $\Delta_U \ge p n$). Raising $C_0$ to at least $6 \cdot 2^k$ and setting $C_1 := \sqrt{2^{k+1} C_0 C_2}$ gives~(H4) for $G^{(k)}(n,p)$. Since both~(H1) and~(H4) are upper bounds on edge counts, they pass immediately to every subhypergraph $E \subseteq E(G^{(k)}(n,p))$.
\end{proof}

\section{Process Localization, Two-Stage Peeling, and Typical Neighborhoods}\label{sec:peels}

Throughout this section, fix integers $r > k \ge 2$ and recall from~\eqref{eq:intro-params} that
\[
  m := \binom{r}{k} \ge 3, \qquad a := \frac{r - k}{m - 1}, \qquad c_{k,r} := k - a.
\]
Note that $m - 1 = \sum_{j=k}^{r-1} \binom{j}{k-1} \ge k(r - k)$, so $0 < a \le 1/k \le 1/2$ and $c_{k,r} \ge k - 1/2 \ge 3/2$. Define the Poisson rate function $I(x) := 1 - x + x \ln x$ ($x > 0$, $I(0) = 1$) and the strict-balance margins
\begin{equation}\label{eq:strict-balance}
  \beta_s := s - k - a\Bigl(\binom{s}{k} - 1\Bigr) > 0 \quad (k < s < r),
  \qquad
  \epsbal := \min\bigl(\{a\} \cup \{\beta_s : k < s < r\}\bigr) > 0,
\end{equation}
with $\beta_k = \beta_r = 0$. Strict positivity of $\beta_s$ follows because the discrete slopes $\bigl(\binom{s}{k} - 1\bigr)/(s - k)$ are strictly increasing for $k < s \le r$; when $r = k + 1$, the set $\{k < s < r\}$ is empty and $\epsbal = a$.

Couple the uniform random $k$-graph process $\{G_t\}_{t=0}^{\binom{n}{k}}$ with the binomial hypergraphs $G(p) := G^{(k)}(n,p)$ via i.i.d.\ arrival times $U_e \sim \Unif[0,1]$ ($e \in \binom{[n]}{k}$), setting $G(p) := \{e : U_e \le p\}$. For any $k$-graph $G$ on $[n]$ and any ambient $k$-set $e \in \binom{[n]}{k}$, write $d_G(e)$ for the \emph{punctured} $K_r^{(k)}$-degree of $e$ in $G$: the number of $r$-sets $Q \supseteq e$ whose $m - 1$ edges other than $e$ belong to $E(G)$ (regardless of whether $e \in E(G)$). When $e \in E(G)$, $d_G(e)$ is its ordinary $K_r^{(k)}$-degree. Set $\mu(p) := \binom{n-k}{r-k} p^{m-1} = \E[d_{G(p)}(e)]$.

\subsection{Exact Poisson law and process localization}\label{subsec:localization}

Let $X_0(p)$ denote the number of present edges $e \in E(G(p))$ with $d_{G(p)}(e) = 0$.

\begin{theorem}[Uncovered-edge Poisson law]\label{thm:poisson-kn}
Fix $r > k \ge 2$ and $z \in \R$, and let $p = p(n)$ satisfy
\[
  \mu(p) = c_{k,r}\ln n + \frac{1}{m - 1}\ln\ln n + z + o(1).
\]
Then $X_0(p) \xrightarrow{d} \Pois(\Lambda_{k,r}(z))$, where $\Lambda_{k,r}(z) := \frac{((r-k)!\, c_{k,r})^{1/(m-1)}}{k!} e^{-z}$.
\end{theorem}

\begin{proof}
We compute all factorial moments $\E[(X_0(p))_t]$ for fixed $t \ge 1$. Note that $\binom{n}{k} p e^{-\mu(p)} = (1 + o(1)) \Lambda_{k,r}(z)$, because $p = \bigl((r-k)!\,c_{k,r}\ln n / n^{r-k}\bigr)^{1/(m-1)}(1 + o(1))$.

Fix any ordered $t$-tuple $(e_1, \dots, e_t)$ of distinct $k$-sets, set $U := \bigcup_{i=1}^t e_i$, and condition on $e_1, \dots, e_t \in E(G(p))$ (probability $p^t$). For an upper bound on $\PP(d_{G(p)}(e_1) = \dots = d_{G(p)}(e_t) = 0 \mid e_1,\dots,e_t \in G(p))$, retain for each $i$ only punctured completions $Q \supseteq e_i$ with $Q \cap U = e_i$. This family is independent of the conditioning, has expected size $t\binom{n-|U|}{r-k} p^{m-1} = t\mu(p) - O_t((\ln n)/n)$, and its Janson overlap sum $\Delta$ is $o(1)$ uniformly over all $t$-tuples:
\begin{itemize}[nosep]
  \item same-root completions ($i = j$) sharing $s \in (k, r)$ vertices contribute $O(n^{2r-k-s} p^{2m - \binom{s}{k} - 1})$, which equals $O(\mu(p)^2 n^{-\beta_s}) = O(n^{-\epsbal + o(1)})$;
  \item distinct-root completions ($i \neq j$) with $|e_i \cap e_j| = \iota < k$ sharing $\ell \ge 1$ vertices outside $U$ and $s := \iota + \ell \in [k, r - 1]$ contribute $O(n^{2(r-k)-\ell} p^{2(m-1) - \binom{s}{k}})$, which equals $O(\mu(p)^2 n^{-\ell + a\binom{s}{k} + o(1)})$ with $-\ell + a\binom{s}{k} = (\iota - k + a) - \beta_s \le -1 + a \le -1/2$.
\end{itemize}
By Janson's inequality~\cite{Janson1990}, the conditional zero probability is at most $(1 + o(1)) e^{-t\mu(p)}$, uniformly over all $t$-tuples. Consequently, the $O(n^{tk - 1})$ tuples in which some two roots share a vertex contribute at most $O\bigl(n^{tk-1} p^t e^{-t\mu(p)}\bigr) = O(n^{-1} \Lambda_{k,r}(z)^t) = o(1)$.

Now suppose $e_1, \dots, e_t$ are pairwise vertex-disjoint. Any clique $Q \supseteq e_i$ contains $j \ge 1$ of the fixed roots. If $j = 1$ and $Q \cap U = e_i$, its completion probability is $p^{m-1}$. If $j = 1$ and $|Q \cap U| > k$, the sum of completion probabilities over all such $Q$ is $O_t(\mu(p)/n) = o(1)$. If $j \ge 2$, the sum over cliques containing $j$ disjoint roots is $O_t(n^{r - jk} p^{m - j}) = O_t(n^{-(j-1)c_{k,r} + o(1)}) = o(1)$. Thus the sum of conditional completion probabilities over all cliques meeting $\{e_1, \dots, e_t\}$ is $t\mu(p) + o(1)$, while every individual probability is at most $p = o(1)$. By the Harris--FKG inequality, the conditional probability that all $e_i$ are uncovered is at least $(1 - o(1)) e^{-t\mu(p)}$. Summing over the $(1 - o(1)) \binom{n}{k}^t$ pairwise vertex-disjoint $t$-tuples yields $\E[(X_0(p))_t] = (1 + o(1)) \Lambda_{k,r}(z)^t$, proving $X_0(p) \xrightarrow{d} \Pois(\Lambda_{k,r}(z))$.
\end{proof}

\begin{theorem}[Process localization and persistence]\label{thm:localization-kn}
Set $\omega_n := \frac{3}{4}\ln\ln n$, and define $p_- < p_+$ by
\[
  \mu(p_\pm) = c_{k,r}\ln n + \frac{1}{m - 1}\ln\ln n \pm \omega_n.
\]
Put $p_1^{(0)} := p_- - n^{-k/2}$ and $p_2^{(0)} := p_+ + n^{-k/2}$. Then with probability $1 - o(1)$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $G(p_1^{(0)}) \subseteq G_{\tau_{K_r^{(k)}}} \subseteq G(p_2^{(0)})$;
  \item no edge arriving at any time $u \in (p_-, 1]$ is uncovered at arrival; in particular, $\min_{e \in E(G_t)} d_{G_t}(e) \ge 1$ holds simultaneously for all $t \ge \tau_{K_r^{(k)}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
The single-root Janson estimate from the proof of Theorem~\ref{thm:poisson-kn} holds uniformly whenever $\mu(u) = c_{k,r}\ln n + O(\ln\ln n)$, giving $\PP(d_{G(u)}(e) = 0) \le (1 + o(1)) e^{-\mu(u)}$. In particular, $\E[X_0(p_+)] = O(e^{-\omega_n}) = o(1)$, so $X_0(p_+) = 0$ w.h.p.

\smallskip
\noindent\emph{No uncovered births after $p_-$.}
The expected number of edges arriving after $p_-$ that are uncovered upon arrival is $\binom{n}{k} \int_{p_-}^1 \PP(d_{G(u)}(e) = 0)\,du$. On $[p_-, 2p_-]$, substitute $x = \mu(u)$, so $du = \frac{u}{(m-1)x}\,dx$ with $u/x$ decreasing:
\[
  \binom{n}{k} \int_{p_-}^{2p_-} e^{-\mu(u) + o(1)}\,du
  \le O\Bigl(\frac{n^k p_- e^{-\mu(p_-)}}{\mu(p_-)}\Bigr)
  = O\Bigl(\frac{e^{\omega_n}}{\ln n}\Bigr) = o(1).
\]
On $[2p_-, 1]$, monotonicity of $d_{G(u)}(e)$ bounds the integrand by $e^{-\mu(2p_-) + o(1)} = e^{-2^{m-1}\mu(p_-) + o(1)}$, contributing $O(n^{k - 2^{m-1} c_{k,r} + o(1)}) = o(1)$ since $2^{m-1} \ge 2^2 = 4$ (as $m \ge 3$) and $c_{k,r} \ge k - 1/2$, so $2^{m-1} c_{k,r} \ge 4k - 2 > k$. Hence w.h.p.\ no edge born after $p_-$ is uncovered, proving~(ii) once we show $\tau_{K_r^{(k)}}$ cannot occur before $p_-$.

\smallskip
\noindent\emph{No premature nonempty coverage before $p_-$.}
Set $q_0 := n^{-a}$, so $\mu(q_0) \to \mu_0 := 1/(r - k)! > 0$. By the same one- and two-root Janson/FKG estimates (now with bounded means), $\E[X_0(q_0)] = (1 + o(1)) e^{-\mu_0} \E[|E(G(q_0))|]$ and $\Var(X_0(q_0)) = o((\E[X_0(q_0)])^2)$, so $X_0(q_0) / |E(G(q_0))| \to e^{-\mu_0} > 0$ in probability while $|E(G(q_0))| = \Theta(n^{c_{k,r}}) \to \infty$. Put $\ell := \lceil \ln n \rceil$. At step $\ell$, the expected number of copies of $K_r^{(k)}$ in $G_\ell$ is $O\bigl(n^r (\ell / \binom{n}{k})^m\bigr) = o(1)$, so w.h.p.\ $G_t$ has no $K_r^{(k)}$ for $1 \le t \le \ell$. Conditional on $G(q_0)$, the first $\ell$ arriving edges form a uniform $\ell$-subset of $E(G(q_0))$, so with probability $1 - o(1)$ at least one of them is still uncovered in $G(q_0)$, preventing coverage throughout $\ell \le t \le |E(G(q_0))|$.

Next, let $Y$ count edges present in $G(q_0)$ that remain uncovered in $G(p_-)$. Then
\[
  \E[Y] = \frac{q_0}{p_-}\,\E[X_0(p_-)] = \Theta\bigl((\ln n)^{3/4 - 1/(m-1)}\bigr) \longrightarrow \infty,
\]
because $m \ge 3$ implies $\frac{1}{m-1} \le \frac{1}{2} < \frac{3}{4}$. Repeating the two-root factorial moment calculation of Theorem~\ref{thm:poisson-kn} with root-presence probability $q_0^2$ yields $\E[(Y)_2] = (1 + o(1)) (\E[Y])^2$, whence $\Var(Y) = o((\E[Y])^2)$ and $Y \ge 1$ w.h.p. Such an edge prevents coverage at every time between $q_0$ and $p_-$.

\smallskip
\noindent\emph{Enlarging to the process sandwich.}
Thus w.h.p.\ the arrival time $U_\tau$ of the $\tau_{K_r^{(k)}}$-th edge lies in $(p_-, p_+)$. Replacing $p_\pm$ by $p_1^{(0)} = p_- - n^{-k/2}$ and $p_2^{(0)} = p_+ + n^{-k/2}$ shifts $\mu$ by $O(\mu(p_\pm) n^{-k/2} / p_\pm) = o(1)$ (as $a \le 1/2$ and $k \ge 2$), while shifting the expected edge count by $\Theta(n^{k/2}) \gg \sqrt{n^k p_\pm}$. Scalar Chernoff implies $|E(G(p_1^{(0)}))| < |E(G(p_-))| \le \tau_{K_r^{(k)}} \le |E(G(p_+))| < |E(G(p_2^{(0)}))|$ w.h.p., proving~(i).
\end{proof}

\subsection{General Stage~1 conflict-free 1-clique peel}\label{subsec:stage1}

Consider a general coupled sandwich $G_1 \subseteq G_2$ ($G_i = G(p_i)$) whose expected punctured clique degrees $\mu_i := \mu(p_i)$ satisfy, for fixed constants $0 < c_1 \le C_{\mathrm{up}}$,
\begin{equation}\label{eq:sandwich-regime}
  c_1 \ln n \le \mu_1 \le \mu_2 \le C_{\mathrm{up}} \ln n,
  \qquad
  \mu_2 \le \Bigl(1 + \frac{1}{\ln\ln n}\Bigr)\mu_1.
\end{equation}
For Stage~1 below, we additionally assume $\mu_1 \ge c_{k,r}\ln n - O(\ln\ln n)$, which holds on the hitting-time window $[p_1^{(0)}, p_2^{(0)}]$ and on every higher window in Section~\ref{sec:all-t}. Fix a small constant $\alpha = \alpha(k, r) \in (0, 1/2)$ such that
\begin{equation}\label{eq:alpha-choice}
  I(\alpha) > \frac{3}{4}
\end{equation}
(for instance $\alpha = 1/20$). Define the deterministic slab light set
\[
  \cL := \bigl\{e \in E(G_2) : d_1(e) \le \alpha \mu_1\bigr\},
\]
where $d_i(e) := d_{G_i}(e)$. For any intermediate hypergraph $G$ with $G_1 \subseteq G \subseteq G_2$, its actual light set $L(G) := \{e \in E(G) : d_G(e) \le \alpha \mu_1\}$ satisfies $L(G) \subseteq \cL$.

\begin{lemma}[Finite-witness lower tail]\label{lem:finite-witness}
Assume~\eqref{eq:sandwich-regime} with $\mu_1 \ge c_{k,r}\ln n - O(\ln\ln n)$. Let $F$ be any fixed finite $k$-graph on $v$ vertices and $h$ edges containing $t \ge 1$ distinguished $k$-edges. Then the expected number of labeled embeddings of $F$ in $G_2$ for which all $t$ distinguished edges lie in $\cL$ is at most
\[
  n^{v - a h - t c_{k,r} I(\alpha) + o(1)},
\]
uniformly over any finite collection of patterns $F$.
\end{lemma}

\begin{proof}
Fix a labeled embedding $\psi : F \hookrightarrow K_n^{(k)}$ and condition on its $h$ edges being in $G_2$ (probability $p_2^h$). For each of the $t$ distinguished edges $e$, retain only its punctured $G_1$-completions $Q$ satisfying $Q \cap V(\psi(F)) = e$. The resulting restricted counts are independent of the conditioning, and their sum $X$ has mean $t\mu_1 + o(1)$. Every distinguished edge lying in $\cL$ implies $X \le t\alpha \mu_1$.

Exactly as in Theorem~\ref{thm:poisson-kn}, the Janson overlap sum $\Delta$ for the combined family of restricted completions is $O(n^{-\epsbal + o(1)}) = o(1)$. Independently mark each candidate completion with probability $q := 1 - e^{-\theta}$ ($\theta > 0$). By Janson's inequality applied to the marked family,
\begin{align*}
  \E[e^{-\theta X}] &= \PP(\text{no marked completion succeeds}) \\
  &\le \exp\Bigl(-q (t\mu_1 + o(1)) + \frac{q^2 \Delta}{2}\Bigr)
  = \exp\bigl(-(1 - e^{-\theta}) t\mu_1 + o(1)\bigr).
\end{align*}
Choosing $e^{-\theta} = \alpha$ and applying Markov's inequality yields
\[
  \PP(X \le t\alpha \mu_1)
  \le e^{\theta t\alpha \mu_1} \E[e^{-\theta X}]
  \le \exp\bigl(-t I(\alpha) \mu_1 + o(1)\bigr)
  \le n^{-t c_{k,r} I(\alpha) + o(1)}.
\]
Multiplying by $p_2^h = n^{-ah + o(1)}$ and by $O(n^v)$ labeled embeddings completes the proof.
\end{proof}

For a finite $k$-graph $F$, define its score $\sigma(F) := |V(F)| - a |E(F)|$. A single $r$-clique has score $r - a m = c_{k,r}$. If we build a connected union of $r$-cliques by adding one clique at a time so that each new clique intersects the previous union in $s \ge k$ vertices (containing at least one old $k$-edge), its score changes by at most
\[
  (r - s) - a\Bigl(m - \binom{s}{k}\Bigr) = -\beta_s \le 0 \qquad (k \le s \le r).
\]
Hence every connected union of $r$-cliques has score at most $c_{k,r}$.

\begin{corollary}[Local isolation of light edges]\label{cor:local-isolation}
Under~\eqref{eq:sandwich-regime} with $\mu_1 \ge c_{k,r}\ln n - O(\ln\ln n)$ and~\eqref{eq:alpha-choice}, with probability $1 - n^{-\Omega(1)}$, no two distinct edges of $\cL$ are connected by a union of at most four $K_r^{(k)}$-cliques in $G_2$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:finite-witness} with $t = 2$ to each of the finitely many isomorphism types $F$ of connected unions of at most four $K_r^{(k)}$-cliques on at most $4r$ vertices. Since $\sigma(F) \le c_{k,r}$ and $I(\alpha) > 3/4$, every pattern has expected count at most $n^{c_{k,r}(1 - 2I(\alpha)) + o(1)} \le n^{-c_{k,r}/2 + o(1)} = n^{-\Omega(1)}$.
\end{proof}

Next, for any vertex set $S \subseteq [n]$ with $k + 1 \le |S| \le r$, let $\ext_G(S)$ count $r$-sets $Q \supseteq S$ such that every $k$-edge $f \subseteq Q$ not contained in $S$ belongs to $E(G)$, and define the root-extension envelope
\[
  W(G) := \max_{k+1 \le |S| \le r} \ext_G(S).
\]

\begin{lemma}[Root envelopes and degree bounds]\label{lem:envelopes}
Assume~\eqref{eq:sandwich-regime} and fix $D > 0$. There exists $C_D = C_D(k, r, C_{\mathrm{up}}, D)$ such that with probability $1 - O(n^{-D})$,
\begin{equation}\label{eq:envelopes}
  W(G_2) \le C_D,
  \qquad
  \max_{e \in \binom{[n]}{k}} d_2(e) \le C_D \ln n.
\end{equation}
Furthermore, if $\Delta\mu := \mu_2 - \mu_1 \le \mu_1 / \ln\ln n$, then with probability $1 - O(n^{-D})$,
\begin{equation}\label{eq:sandwich-jump}
  \max_{e \in \binom{[n]}{k}} \bigl(d_2(e) - d_1(e)\bigr)
  = O_{k,r,C_{\mathrm{up}},D}\Bigl(\frac{\ln n}{\sqrt{\ln\ln\ln n}}\Bigr),
\end{equation}
and if $\Delta\mu = O(\ln\ln n)$ (as on the hitting-time window) or $\Delta\mu = O((\ln n)^{3/4})$, the right-hand side of~\eqref{eq:sandwich-jump} improves to $O(\ln n / \ln\ln n)$.
\end{lemma}

\begin{proof}
For $W(G_2)$: if $r = k + 1$, then $W(G_2) \le 1$ deterministically. Otherwise, a completion of $S$ ($k + 1 \le |S| \le r - 1$) adding $j \in \{1, \dots, r - k - 1\}$ new vertices requires $e_j := m - \binom{r-j}{k}$ new edges, with expected count
\[
  n^j p_2^{e_j} = n^{-\beta_{r-j} + o(1)} \le n^{-\nu_0 j + o(1)},
  \qquad
  \nu_0 := \min_{1 \le j \le r - k - 1} \frac{\beta_{r-j}}{j} > 0.
\]
If $\ext_{G_2}(S) > \binom{J + r}{r - |S|}$, greedy selection of completions adding at least one new vertex yields at most $J$ completions spanning at least $J$ and at most $J + r$ outside vertices, with probability at most $n^{-\nu_0 J + o(1)}$ for each of finitely many abstract patterns. Taking $J$ so $\nu_0 J > D + r + 2$ and union-bounding over all $S$ yields $W(G_2) \le C_D$ with failure $O(n^{-D})$.

On $\{W(G_2) \le C_D\}$, every outside vertex $v \notin e$ lies in at most $C_D$ completions of $e$, so any family of $d$ completions of $e$ contains a subfamily of at least $d / ((r - k) C_D)$ completions with pairwise disjoint outside sets $Q \setminus e$. The required edge sets of these completions are pairwise disjoint, so for any integer $h \ge 1$ the expected number of unordered realized families of size $h$ is at most $\mu_2^h / h! \le (e\mu_2 / h)^h$. Taking $h = \lceil A \ln n \rceil$ with $A$ large and union-bounding over $\binom{n}{k}$ roots yields $\max_e d_2(e) \le C_D \ln n$ with failure $O(n^{-D})$.

The same outside-disjoint extraction applies to completions present in $G_2$ but absent in $G_1$: their expected count for a single root $e$ is $\binom{n-k}{r-k}(p_2^{m-1} - p_1^{m-1}) = \Delta\mu$, so the probability that $d_2(e) - d_1(e) > (r - k) C_D h$ is at most $(e \Delta\mu / h)^h$. Setting $h := \lceil \mu_1 / \sqrt{\ln\ln\ln n} \rceil$ when $\Delta\mu \le \mu_1 / \ln\ln n$ gives $h \ln(h/(e\Delta\mu)) = \Omega(\ln n \sqrt{\ln\ln\ln n}) \gg (D + k)\ln n$; setting $h := \lceil A' \ln n / \ln\ln n \rceil$ when $\Delta\mu = O((\ln n)^{3/4})$ gives $(e \Delta\mu / h)^h \le n^{-\Omega(A')}$. Union-bounding over all $e$ proves~\eqref{eq:sandwich-jump}.
\end{proof}

\begin{theorem}[General Stage~1 conflict-free 1-clique peel]\label{thm:stage1}
Assume~\eqref{eq:sandwich-regime} with $\mu_1 \ge c_{k,r}\ln n - O(\ln\ln n)$, and work on the joint event of Corollary~\ref{cor:local-isolation} and $\{W(G_2) \le C_D\}$. Simultaneously for every $G$ with $G_1 \subseteq G \subseteq G_2$ and $\min_{e \in E(G)} d_G(e) \ge 1$, perform the following 1-clique peel:
\begin{quote}
For each light edge $l \in L(G)$, select one copy $Q_l \in \cK_r(G)$ containing $l$ and assign it weight $1$. Let $D(G) := \bigcup_{l \in L(G)} E(Q_l)$, set $E_{\mathrm{core}}(G) := E(G) \setminus D(G)$, and let $\cQ_{\mathrm{core}}(G)$ be the family of cliques of $G$ contained in $E_{\mathrm{core}}(G)$.
\end{quote}
Then the selected cliques $\{Q_l : l \in L(G)\}$ are pairwise edge-disjoint, cover every removed edge in $D(G)$ to exact load $1$, and leave exact residual demand $b_e(G) \equiv 1$ on every surviving edge $e \in E_{\mathrm{core}}(G)$, with surviving clique degree satisfying
\[
  d_G(e) - m C_D \le d_{\mathrm{core}}(e; G) \le d_G(e)
  \qquad \text{and} \qquad
  d_{\mathrm{core}}(e; G) \ge \alpha \mu_1 - m C_D.
\]
\end{theorem}

\begin{proof}
If two distinct light edges $l_1, l_2 \in L(G) \subseteq \cL$ had chosen cliques $Q_{l_1}, Q_{l_2}$ sharing an edge, then $Q_{l_1} \cup Q_{l_2}$ would be a connected union of two cliques in $G_2$ joining $l_1$ and $l_2$, contradicting Corollary~\ref{cor:local-isolation}. Thus $\{Q_l : l \in L(G)\}$ are pairwise edge-disjoint, so every edge in $D(G)$ receives exact load $1$ and every edge $e \in E_{\mathrm{core}}(G) = E(G) \setminus D(G)$ receives load $0$ (leaving residual demand $b_e(G) = 1$).

For any $e \in E_{\mathrm{core}}(G)$, a clique $Q \in \cK_r(G)$ containing $e$ is deleted during Stage~1 only if $Q$ shares some edge $f \in E(Q_l)$ with a light clique $Q_l$ ($l \in L(G)$), in which case $Q \cup Q_l$ connects $e$ to $l$ by two cliques. If two distinct light edges $l_1, l_2 \in L(G)$ caused clique deletions at $e$, the union of the four cliques would connect $l_1$ and $l_2$ in $G_2$, contradicting Corollary~\ref{cor:local-isolation}. Hence at most one light clique $Q_l$ affects $e$. Each of the $m$ edges $f \in E(Q_l)$ is distinct from $e$ (as $e \notin D(G)$), so $|e \cup f| \ge k + 1$, and thus $e$ and $f$ co-occur in at most $\ext_{G_2}(e \cup f) \le W(G_2) \le C_D$ cliques. Summing over $f \in E(Q_l)$ bounds the clique loss at $e$ by $m C_D$. Since $e \notin L(G)$, we have $d_G(e) > \alpha \mu_1$, completing the proof.
\end{proof}

\subsection{Deterministic second peel lemma}\label{subsec:second-peel-det}

To regularize the first core into an ultra-regular second core on which deterministic weights already match demands to $1 - o(1)$, we isolate the following deterministic covering lemma, valid for any $m$-uniform incidence hypergraph.

\begin{lemma}[Deterministic second peel]\label{lem:second-peel}
Let $(E, \cQ)$ be an $m$-uniform incidence system with row degrees $d_e := |\{Q \in \cQ : e \in Q\}|$ and target demands $b_e \in [a_0, 1]$ ($a_0 > 0$). Let $\cB \subseteq E$ be a subset of rows such that $d_f \ge d_{\min} > 0$ for all $f \in \cB$, and put $L_{ef} := |\{Q \in \cQ : e, f \in Q\}|$. Suppose
\begin{equation}\label{eq:second-peel-cond}
  \eta := \sup_{e \in E} \sum_{f \in \cB \setminus \{e\}} \frac{L_{ef}}{d_f} < 1
  \qquad \text{and} \qquad
  \frac{\eta}{1 - \eta} < a_0.
\end{equation}
Define the $\cB \times \cB$ matrix $C$ by $C_{ff} := 0$ and $C_{f f'} := L_{f f'} / d_{f'}$ for distinct $f, f' \in \cB$. Then $I + C$ is invertible, the vector $x := (I + C)^{-1} b_{\cB} \in \R^{\cB}$ satisfies $0 < x_f \le (1 - \eta)^{-1}$ for all $f \in \cB$, and assigning to each column $Q \in \cQ$ the nonnegative weight
\[
  w_Q^{\mathrm{peel}} := \sum_{f \in \cB \cap Q} \frac{x_f}{d_f}
\]
covers every $f \in \cB$ to exact load $b_f$, uses only columns meeting $\cB$, and contributes load at most $\frac{\eta}{1 - \eta}$ to every $e \in E \setminus \cB$.
\end{lemma}

\begin{proof}
By~\eqref{eq:second-peel-cond}, $\|C\|_{\infty \to \infty} \le \eta < 1$, so $(I + C)^{-1} = \sum_{j=0}^\infty (-C)^j$ converges with $\|(I + C)^{-1}\|_{\infty \to \infty} \le (1 - \eta)^{-1}$ and
\[
  \|x - b_{\cB}\|_\infty = \|C x\|_\infty \le \eta \|x\|_\infty \le \frac{\eta}{1 - \eta} \|b_{\cB}\|_\infty \le \frac{\eta}{1 - \eta}.
\]
Because $b_f \in [a_0, 1]$ and $\frac{\eta}{1 - \eta} < a_0$, we obtain $0 < a_0 - \frac{\eta}{1 - \eta} \le x_f \le (1 - \eta)^{-1}$ for all $f \in \cB$, so $w_Q^{\mathrm{peel}} \ge 0$ for all $Q \in \cQ$ and $w_Q^{\mathrm{peel}} = 0$ whenever $Q \cap \cB = \emptyset$. For every $f \in \cB$, the total load delivered at $f$ is
\[
  \sum_{Q \ni f} w_Q^{\mathrm{peel}}
  = \sum_{Q \ni f} \Bigl(\frac{x_f}{d_f} + \sum_{f' \in (\cB \cap Q) \setminus \{f\}} \frac{x_{f'}}{d_{f'}}\Bigr)
  = x_f + \sum_{f' \in \cB \setminus \{f\}} \frac{L_{f f'}}{d_{f'}} x_{f'}
  = \bigl((I + C) x\bigr)_f = b_f.
\]
For every $e \in E \setminus \cB$, the load delivered at $e$ is
\[
  \sum_{Q \ni e} w_Q^{\mathrm{peel}}
  = \sum_{f \in \cB} \frac{L_{ef}}{d_f} x_f
  \le \eta \|x\|_\infty \le \frac{\eta}{1 - \eta}. \qedhere
\]
\end{proof}

\subsection{General typical neighborhoods \texorpdfstring{\textup{(S2)}}{(S2)} and the ultra-regular second core}\label{subsec:general-s2}

Set the regularity tolerance
\[
  \delta_n := (\ln\ln n)^{-1/2}.
\]
Under~\eqref{eq:sandwich-regime}, call a $k$-set $g \in \binom{[n]}{k}$ \emph{low} if $d_1(g) < (1 - \delta_n / 2)\mu_1$ and \emph{high} if $d_2(g) > (1 + \delta_n / 2)\mu_2$. The following theorem supplies the bad-neighborhood bound needed for Lemma~\ref{lem:second-peel} across all fixed $r > k \ge 2$.

\begin{theorem}[General typical neighborhoods \textup{S2}]\label{thm:general-s2}
Assume~\eqref{eq:sandwich-regime} and fix $D > 0$. There exists $K = K(k, r, c_1, C_{\mathrm{up}}, D) > 0$ such that with probability $1 - O(n^{-D})$, simultaneously for every $e \in \binom{[n]}{k}$, at most $K \ln\ln n$ punctured $G_2$-cliques $Q \ni e$ contain a side edge $g \in E(Q) \setminus \{e\}$ that is either low or high.
\end{theorem}

\begin{proof}
Let $C_D$ be the constant from Lemma~\ref{lem:envelopes}, and set
\[
  t := \lceil A \ln\ln n \rceil, \qquad
  A := \Bigl\lceil \frac{108(D + k + 2)}{c_1} \Bigr\rceil, \qquad
  K := 2(r - k) C_D (A + 1).
\]
Work on $\{W(G_2) \le C_D\}$, which fails with probability $O(n^{-D})$.

\smallskip
\noindent\emph{Step 1: Greedy extraction of outside-disjoint cliques.}
Suppose some $e \in \binom{[n]}{k}$ lies in more than $2(r - k) C_D t$ punctured $G_2$-cliques containing a low or high side edge. Since each vertex $v \notin e$ lies in at most $\ext_{G_2}(e \cup \{v\}) \le C_D$ cliques on $e$, each bad clique shares an outside vertex with at most $(r - k) C_D$ bad cliques. Greedy selection extracts at least $2t$ bad punctured $G_2$-cliques on $e$ with pairwise disjoint outside sets $Q \setminus e$. By pigeonhole, there is an unordered $t$-tuple $\{(Q_1, g_1), \dots, (Q_t, g_t)\}$ such that:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item $Q_1, \dots, Q_t \in \binom{[n]}{r}$ contain $e$ with $Q_1 \setminus e, \dots, Q_t \setminus e$ pairwise disjoint;
  \item $g_i \in E(Q_i) \setminus \{e\}$ for each $i \in [t]$;
  \item the event $\cE_0(Q_1, \dots, Q_t) := \{H_0 \subseteq E(G_2)\}$ holds, where $H_0 := \bigcup_{i=1}^t (E(Q_i) \setminus \{e\})$;
  \item either all $g_1, \dots, g_t$ are low, or all $g_1, \dots, g_t$ are high.
\end{enumerate}
Every $f \in E(Q_i) \setminus \{e\}$ meets $Q_i \setminus e$ and avoids $Q_j \setminus e$ ($j \neq i$). Hence the sets $E(Q_i) \setminus \{e\}$ are pairwise disjoint, $|H_0| = t(m - 1)$, $\PP(\cE_0) = p_2^{t(m-1)}$, the edges $g_1, \dots, g_t$ are distinct, and $|g_i \cap g_j| \le k - 1$ for $i \neq j$. Summing $\PP(\cE_0)$ over all roots $e$ and all unordered $t$-tuples satisfying~(1)--(2) gives total expected configuration weight
\begin{equation}\label{eq:s2-config}
  \mathcal{N}_t
  \le \binom{n}{k} \frac{\bigl((m - 1)\mu_2\bigr)^t}{t!}
  \le n^k \Bigl(\frac{e(m - 1)\mu_2}{t}\Bigr)^t
  = n^k \exp\bigl(O((\ln\ln n)^2)\bigr).
\end{equation}

\smallskip
\noindent\emph{Step 2: Exact externalization.}
Fix $e$ and $\{(Q_i, g_i)\}_{i=1}^t$, and set $V_0 := e \cup \bigcup_{i=1}^t Q_i$, so $|V_0| = k + (r - k)t = O(\ln\ln n)$. Delete all $k$-edges inside $V_0$ to form $G_\ell^{\mathrm{out}} := G_\ell \setminus \binom{V_0}{k}$ ($\ell \in \{1, 2\}$). Because $H_0 \subseteq \binom{V_0}{k}$, the pair $(G_1^{\mathrm{out}}, G_2^{\mathrm{out}})$ is independent of $\cE_0(Q_1, \dots, Q_t)$. For each $i \in [t]$ and $\ell \in \{1, 2\}$, define
\[
  d_\ell^{\mathrm{ext}}(g_i) := \bigl|\bigl\{Q \in \binom{[n]}{r} : Q \cap V_0 = g_i,\; E(Q) \setminus \{g_i\} \subseteq E(G_\ell^{\mathrm{out}})\bigr\}\bigr|,
\]
and set $W^{\mathrm{out}} := W(G_2^{\mathrm{out}}) \le W(G_2)$. Deterministically $d_1^{\mathrm{ext}}(g_i) \le d_1(g_i)$, while on $\{W(G_2) \le C_D\}$ every $G_2$-completion of $g_i$ meeting $V_0 \setminus g_i$ contains $g_i \cup \{v\}$ for some $v \in V_0 \setminus g_i$, so
\[
  0 \le d_2(g_i) - d_2^{\mathrm{ext}}(g_i) \le |V_0 \setminus g_i| \cdot C_D = O(\ln\ln n) = o(\delta_n \mu_2).
\]
Putting $X := \sum_{i=1}^t d_1^{\mathrm{ext}}(g_i)$ and $Y := \sum_{i=1}^t d_2^{\mathrm{ext}}(g_i)$, for all large $n$:
\begin{itemize}[nosep]
  \item if all $g_i$ are low, then $X \le (1 - \delta_n/2) t \mu_1$;
  \item if all $g_i$ are high and $W(G_2) \le C_D$, then $Y \ge (1 + \delta_n/3) t \mu_2$ and $W^{\mathrm{out}} \le C_D$.
\end{itemize}
Both target events are measurable with respect to $(G_1^{\mathrm{out}}, G_2^{\mathrm{out}})$ and therefore independent of $\cE_0$.

\smallskip
\noindent\emph{Step 3: Low tail via thinned Janson.}
Write $X = \sum_{(i, Q) \in \cF} I_{i, Q}$ where $\cF := \{(i, Q) : i \in [t],\; Q \cap V_0 = g_i\}$ and $I_{i, Q} := \1_{E(Q)\setminus\{g_i\} \subseteq E(G_1^{\mathrm{out}})}$. Then $\mu_X := \E[X] = t\binom{n-|V_0|}{r-k} p_1^{m-1} = t\mu_1 - o(1)$. The Janson overlap sum $\Delta_{\mathrm{joint}}$ over distinct dependent pairs $(i, Q) \sim (j, Q')$ in $\cF$ splits into:
\begin{itemize}[nosep]
  \item \emph{same root ($i = j$):} $s := |Q \cap Q'| \in \{k+1, \dots, r-1\}$ contributes $O(t \mu_1^2 \sum_{s=k+1}^{r-1} n^{-\beta_s}) = O(t n^{-\epsbal + o(1)}) = o(1)$;
  \item \emph{distinct roots ($i \neq j$):} with $\iota := |g_i \cap g_j| \le k - 1$, $\ell := |(Q\setminus V_0) \cap (Q'\setminus V_0)| \ge 1$, and $s := \iota + \ell \in [k, r - 1]$, the contribution is $O(t^2 \mu_1^2 n^{-\ell} p_1^{-\binom{s}{k}}) = O(t^2 n^{-1/2 + o(1)}) = o(1)$, since $-\ell + a\binom{s}{k} = (\iota - k + a) - \beta_s \le -1 + a \le -1/2$.
\end{itemize}
Thus $\Delta_{\mathrm{joint}} = o(1)$. Independently marking each $(i, Q) \in \cF$ with probability $q := 1 - e^{-\theta}$ and applying Janson's inequality gives $\E[e^{-\theta X}] \le \exp(-(1 - e^{-\theta}) t\mu_1 + o(1))$. Choosing $e^{-\theta} = 1 - \delta_n/2$ and using $I(1 - u) \ge u^2/2$ for $u \in (0, 1)$,
\[
  \PP\bigl(X \le (1 - \delta_n/2) t \mu_1\bigr)
  \le \exp\bigl(-t\mu_1 I(1 - \delta_n/2) + o(1)\bigr)
  \le \exp\Bigl(-\frac{1}{8}\delta_n^2 t \mu_1 + o(1)\Bigr).
\]
Since $\delta_n^2 t \mu_1 \ge A c_1 \ln n \ge 108(D + k + 2)\ln n$, multiplying by~\eqref{eq:s2-config} gives total low-side failure probability $O(n^{-D})$.

\smallskip
\noindent\emph{Step 4: High tail via disjoint-completion MGF and overlapping pairs.}
Let $\cC := \{(i, Q) \in \cF : E(Q)\setminus\{g_i\} \subseteq E(G_2^{\mathrm{out}})\}$ be the realized external completions, so $Y = |\cC|$. Call an unordered pair $P = \{(i, Q), (j, Q')\} \subseteq \cC$ of distinct completions an \emph{overlapping pair} if $(Q \setminus V_0) \cap (Q' \setminus V_0) \neq \emptyset$, and write $S(P) := (Q \cup Q') \setminus V_0$. Partition $\cC = \cC_{\mathrm{iso}} \sqcup \cC_{\mathrm{ov}}$, where $\cC_{\mathrm{ov}}$ consists of completions belonging to at least one overlapping pair. Let $Y_{\mathrm{disj}}$ be the maximum size of a subfamily $\cM \subseteq \cC$ whose outside vertex sets $Q \setminus V_0$ are pairwise disjoint; then $Y \le Y_{\mathrm{disj}} + |\cC_{\mathrm{ov}}|$.

\emph{(4a) Exact Poisson MGF bound for $Y_{\mathrm{disj}}$.}
For each integer $h \ge 0$, let $Z_h$ count unordered $h$-tuples in $\cC$ with pairwise disjoint outside sets $Q' \setminus V_0$. Deterministically, $Z_h \ge \binom{Y_{\mathrm{disj}}}{h}$ for every $h \ge 0$. Hence for every $u > 0$,
\[
  (1 + u)^{Y_{\mathrm{disj}}} = \sum_{h=0}^\infty \binom{Y_{\mathrm{disj}}}{h} u^h \le \sum_{h=0}^\infty u^h Z_h.
\]
For any candidate $h$-tuple with pairwise disjoint outside sets, the $h$ required edge sets $E(Q'_s) \setminus \{g_{i_s}\}$ are pairwise disjoint and avoid $\binom{V_0}{k}$, so all $h$ completions occur with exact probability $p_2^{h(m-1)}$. Thus $\E[Z_h] \le \frac{1}{h!}\bigl(t\binom{n-|V_0|}{r-k} p_2^{m-1}\bigr)^h \le (t\mu_2)^h / h!$, and by monotone convergence $\E[(1 + u)^{Y_{\mathrm{disj}}}] \le \exp(u t \mu_2)$. Applying Markov's inequality with $u := \delta_n/6 \in (0, 1/6)$ and using $(1 + u)\ln(1 + u) - u \ge u^2/3$ for $u \in (0, 1)$ yields
\begin{equation}\label{eq:s2-ydisj}
  \PP\bigl(Y_{\mathrm{disj}} \ge (1 + \delta_n/6) t\mu_2\bigr)
  \le \exp\Bigl(-t\mu_2\bigl((1 + u)\ln(1 + u) - u\bigr)\Bigr)
  \le \exp\Bigl(-\frac{1}{108}\delta_n^2 t \mu_2\Bigr).
\end{equation}

\emph{(4b) Bounding $|\cC_{\mathrm{ov}}|$.}
Let $E_{\mathrm{ov}}$ be the expected number of realized overlapping pairs $P = \{(i, Q), (j, Q')\}$ in $\cC$, with $\ell := |(Q \setminus V_0) \cap (Q' \setminus V_0)| \ge 1$. Same-root pairs ($i = j$) contribute $O(t n^{-\epsbal + o(1)})$ as in Step~3. Distinct-root pairs ($i \neq j$) with $\iota := |g_i \cap g_j| \le k - 1$ and $s := \iota + \ell$ share no edges if $s < k$ (contributing $O(t^2 \mu_2^2 n^{-\ell}) = O(t^2 n^{-1 + o(1)})$) and share $\binom{s}{k}$ edges if $k \le s \le r - 1$ (contributing $O(t^2 n^{-1/2 + o(1)})$ as in Step~3). Since $\epsbal \le 1/2$ and $t^2 (\ln n)^2 = n^{o(1)}$, we have $E_{\mathrm{ov}} = O(n^{-\epsbal + o(1)}) \le n^{-\epsbal/2}$ for all sufficiently large $n$.

Fix the constant $q := \lceil 2(D + k + 1)/\epsbal \rceil$. If $P_1, \dots, P_q$ are candidate overlapping pairs with pairwise disjoint outside vertex sets $S(P_1), \dots, S(P_q)$, then their required edge sets are pairwise disjoint (since every required edge $f \in E(Q) \setminus \{g_i\}$ lies outside $\binom{V_0}{k}$ and meets $Q \setminus V_0 \subseteq S(P_a)$, outside-vertex-disjointness of the $S(P_a)$ implies edge-disjointness; conditional on $\cE_0$, the resulting pair-realization events are independent, so the first moment method over unordered $q$-tuples applies), giving
\begin{equation}\label{eq:s2-ov-prob}
  \PP\bigl(\exists q \text{ outside-disjoint overlapping pairs in } \cC\bigr)
  \le \frac{E_{\mathrm{ov}}^q}{q!} \le n^{-q\epsbal/2} \le n^{-(D + k + 1)}.
\end{equation}
On the event $\{W^{\mathrm{out}} \le C_D\} \cap \{\text{fewer than } q \text{ outside-disjoint overlapping pairs in } \cC\}$, take a maximal collection $P_1, \dots, P_s$ ($s < q$) of outside-disjoint overlapping pairs in $\cC$ and set $U := \bigcup_{a=1}^s S(P_a)$, so $|U| \le 2 r q$. Each outside vertex $v \notin V_0$ lies in at most $\sum_{j=1}^t \ext_{G_2^{\mathrm{out}}}(g_j \cup \{v\}) \le t C_D$ completions in $\cC$. Thus at most $|U| t C_D \le 2 r q t C_D$ completions in $\cC$ meet $U$. Putting $U_1 := U \cup \bigcup_{(j,Q') \in \cC,\, Q' \cap U \neq \emptyset} (Q' \setminus V_0)$, we have $|U_1| \le 2 r^2 q t C_D$. By maximality of $\{P_1, \dots, P_s\}$, every $(i, Q) \in \cC_{\mathrm{ov}}$ satisfies $(Q \setminus V_0) \cap U_1 \neq \emptyset$, so
\[
  |\cC_{\mathrm{ov}}| \le |U_1| \cdot t C_D \le 2 r^2 q t^2 C_D^2 = O\bigl((\ln\ln n)^2\bigr) < \frac{\delta_n}{6} t\mu_2
\]
for all large $n$. Combining~\eqref{eq:s2-ydisj} and~\eqref{eq:s2-ov-prob}, multiplying by~\eqref{eq:s2-config}, and noting $\frac{1}{108}\delta_n^2 t\mu_2 \ge (D + k + 2)\ln n$ bounds the high-side failure probability by $O(n^{-D})$.
\end{proof}

Combining Theorem~\ref{thm:stage1}, Lemma~\ref{lem:second-peel}, and Theorem~\ref{thm:general-s2} immediately constructs an ultra-regular second core for all fixed $r > k \ge 2$.

\begin{theorem}[Ultra-regular second core]\label{thm:second-core}
Assume~\eqref{eq:sandwich-regime} with $\mu_1 \ge c_{k,r}\ln n - O(\ln\ln n)$, and set $\delta_n := (\ln\ln n)^{-1/2}$. For each $G \in [G_1, G_2]$ with $\min_{e \in E(G)} d_G(e) \ge 1$, let $(E_{\mathrm{core}}(G), \cQ_{\mathrm{core}}(G))$ be the Stage~1 core of Theorem~\ref{thm:stage1} (with $b_e(G) \equiv 1$), and define
\[
  \cB(G) := \bigl\{e \in E_{\mathrm{core}}(G) : |d_{\mathrm{core}}(e; G)/\mu_1 - 1| > \delta_n\bigr\}.
\]
Then on the joint high-probability event of Corollary~\ref{cor:local-isolation}, Lemma~\ref{lem:envelopes}, and Theorem~\ref{thm:general-s2} (failure probability $O(n^{-c'})$ for a fixed $c' = c'(k,r) > 0$, with $O(n^{-D})$ for the envelope and \textup{S2} events), simultaneously for every covered $G \in [G_1, G_2]$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
  \item every $e \in E_{\mathrm{core}}(G)$ has at most $L = O_{k,r}(\ln\ln n)$ distinct $\cB(G)$-neighbors in $\cQ_{\mathrm{core}}(G)$;
  \item Lemma~\ref{lem:second-peel} covers $\cB(G)$ exactly using nonnegative weights on cliques meeting $\cB(G)$, leaving an ultra-regular second core $(E_{\mathrm{reg}}(G), \cQ_{\mathrm{reg}}(G))$ with $E_{\mathrm{reg}}(G) = E_{\mathrm{core}}(G) \setminus \cB(G)$ and $\cQ_{\mathrm{reg}}(G) = \{Q \in \cQ_{\mathrm{core}}(G) : Q \cap \cB(G) = \emptyset\}$ such that every $e \in E_{\mathrm{reg}}(G)$ satisfies
  \[
    b_e^{\mathrm{reg}}(G) = 1 - O\Bigl(\frac{\ln\ln n}{\ln n}\Bigr),
    \qquad
    d_{\mathrm{reg}}(e; G) \in \bigl[(1 - 2\delta_n)\mu_1,\; (1 + 2\delta_n)\mu_1\bigr],
  \]
  and loses at most $O(\ln\ln n)$ cliques from $G$ across both peels.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix any covered $G \in [G_1, G_2]$ and $e \in E_{\mathrm{core}}(G)$. Suppose $f \in \cB(G) \setminus \{e\}$ shares a core clique $Q \in \cQ_{\mathrm{core}}(G)$ with $e$ (so $Q$ is a punctured $G_2$-clique on $e$).
\begin{itemize}[nosep]
  \item If $d_{\mathrm{core}}(f; G) < (1 - \delta_n)\mu_1$: by Theorem~\ref{thm:stage1}, $d_1(f) \le d_G(f) \le d_{\mathrm{core}}(f; G) + m C_D < (1 - \delta_n/2)\mu_1$ for large $n$, so $f$ is low.
  \item If $d_{\mathrm{core}}(f; G) > (1 + \delta_n)\mu_1$: since $d_2(f) \ge d_{\mathrm{core}}(f; G)$ and $\mu_2 \le (1 + \delta_n^2)\mu_1$, we have $d_2(f) > \frac{1 + \delta_n}{1 + \delta_n^2}\mu_2 > (1 + \delta_n/2)\mu_2$ for large $n$, so $f$ is high.
\end{itemize}
By Theorem~\ref{thm:general-s2}, at most $K \ln\ln n$ cliques $Q \ni e$ in $G_2$ contain a low or high side edge, so $e$ has at most $L := (m - 1) K \ln\ln n = O(\ln\ln n)$ distinct $\cB(G)$-neighbors in $\cQ_{\mathrm{core}}(G)$, proving~(i).

Now apply Lemma~\ref{lem:second-peel} to $(E_{\mathrm{core}}(G), \cQ_{\mathrm{core}}(G))$ with $a_0 = 1$, $d_{\min} = \alpha \mu_1 - m C_D = \Omega(\ln n)$, and codegree bound $L_{ef} \le W(G_2) \le C_D$. Then
\[
  \eta \le \frac{L C_D}{d_{\min}} = O\Bigl(\frac{\ln\ln n}{\ln n}\Bigr) = o(1),
\]
so $\eta/(1 - \eta) = O(\ln\ln n / \ln n) < 1$ for large $n$. Every $e \in E_{\mathrm{reg}}(G)$ acquires residual demand $b_e^{\mathrm{reg}}(G) \in [1 - \eta/(1 - \eta), 1]$ and loses at most $L C_D = O(\ln\ln n) = o(\delta_n \mu_1)$ core cliques in Stage~2 (and at most $m C_D$ in Stage~1), leaving $d_{\mathrm{reg}}(e; G) \in [(1 - 2\delta_n)\mu_1, (1 + 2\delta_n)\mu_1]$.
\end{proof}

\section{Covering All \texorpdfstring{$t \ge \tau_{K_r^{(k)}}$}{t >= tau} Self-Containedly}\label{sec:all-t}

In this section we prove that once the near-threshold spectral estimate of Theorem~\ref{thm:main-s3} holds at deterministic densities $\mu(p) \in [c_{k,r}\ln n - O(\ln\ln n),\, \Cdense \ln n]$, the random $k$-graph process $G_t$ admits a fractional $K_r^{(k)}$-decomposition simultaneously for \emph{every} $\tau_{K_r^{(k)}} \le t \le \binom{n}{k}$, without relying on external supercritical threshold theorems.

\subsection{Elementary polynomial moment and Johnson-scheme bounds}\label{subsec:all-t-lemmas}

We record two self-contained lemmas used in the supercritical regime and in Section~\ref{sec:spectral}.

\begin{lemma}[Multilinear polynomial moment bound]\label{lem:poly-moment}
Let $f = \sum_{\alpha} c_\alpha \prod_{e \in \alpha} I_e$ be a multilinear polynomial of degree at most $d$ in independent $\mathrm{Bernoulli}(p)$ variables $\{I_e\}$, with all coefficients $c_\alpha \ge 0$. For $0 \le j \le d$, define $\Phi_j := \max_{|T| = j} \E[\partial_T f]$, where $\partial_T f := \sum_{\alpha \supseteq T} c_\alpha \prod_{e \in \alpha \setminus T} I_e$ (so $\Phi_0 = \E[f]$). Then for every integer $q \ge 1$,
\[
  \E[f^q] \le \Bigl(\Phi_0 + \sum_{j=1}^d (q d)^j \Phi_j\Bigr)^q.
\]
\end{lemma}

\begin{proof}
Expand $\E[f^q] = \sum_{\alpha_1, \dots, \alpha_q} c_{\alpha_1} \cdots c_{\alpha_q} p^{|\alpha_1 \cup \dots \cup \alpha_q|}$. Fix $\alpha_1, \dots, \alpha_{q-1}$ and put $U := \bigcup_{s=1}^{q-1} \alpha_s$, so $|U| \le (q - 1)d \le qd$. Group the inner sum over $\alpha_q$ by $T := \alpha_q \cap U$ of size $j = |T| \in \{0, \dots, d\}$. For $j = 0$, $T = \emptyset$ has one choice and contributes at most $\E[f] = \Phi_0$. For $j \ge 1$, there are $\binom{|U|}{j} \le (qd)^j$ choices for $T$, and since $c_{\alpha_q} \ge 0$,
\[
  \sum_{\alpha_q : \alpha_q \cap U = T} c_{\alpha_q} p^{|\alpha_q \setminus T|}
  \le \sum_{\alpha_q \supseteq T} c_{\alpha_q} p^{|\alpha_q \setminus T|}
  = \E[\partial_T f] \le \Phi_j.
\]
Thus the inner sum is at most $B_q := \Phi_0 + \sum_{j=1}^d (qd)^j \Phi_j$ uniformly in $\alpha_1, \dots, \alpha_{q-1}$. Since $B_q$ is nondecreasing in $q$ and the base case $q = 1$ holds immediately from $\E[f] = \Phi_0 \le B_1$, induction on $q$ gives $\E[f^q] \le B_q \E[f^{q-1}] \le B_q B_{q-1}^{q-1} \le B_q^q$.
\end{proof}

\begin{lemma}[Johnson-scheme population lower bound]\label{lem:johnson-gap}
Let $\Aunif$ be the $\binom{n}{k} \times \binom{n}{k}$ symmetric matrix with entries $(\Aunif)_{ef} := \binom{n - |e \cup f|}{r - |e \cup f|} / \binom{n - k}{r - k}$ (diagonal $1$), and set $t_n := \binom{n - 2k}{r - k} / \binom{n - k}{r - k} = 1 - O(1/n)$. Then $\Aunif \succeq t_n I$. Consequently, for every edge set $E \subseteq \binom{[n]}{k}$ and every $p \in (0, 1]$, the off-diagonal matrix $P_E$ with $(P_E)_{ef} := p^{-1}(\Aunif)_{ef}$ ($e \neq f \in E$) and $(P_E)_{ee} = 0$ satisfies
\[
  P_E \succeq -\frac{1 - t_n}{p} I = -O\Bigl(\frac{1}{n p}\Bigr) I.
\]
\end{lemma}

\begin{proof}
Let $M_{k,r}$ be the $\binom{n}{k} \times \binom{n}{r}$ inclusion matrix between $k$-sets and $r$-sets, so $\Aunif = \binom{n-k}{r-k}^{-1} M_{k,r} M_{k,r}^\top$. On the orthogonal eigenspaces $V_0, \dots, V_k$ of the Johnson scheme $J(n, k)$, the operator $M_{k,r} M_{k,r}^\top$ acts on $V_j$ as multiplication by $\binom{r - j}{k - j}\binom{n - k - j}{r - k} \ge \binom{n - 2k}{r - k}$ for all $0 \le j \le k$. (Equivalently, Chu--Vandermonde decomposes $\Aunif = \binom{n-k}{r-k}^{-1} \sum_{j=0}^k \binom{n-2k}{r-2k+j} W_j^\top W_j \succeq t_n I$, where $W_j$ is the $j$-set to $k$-set incidence matrix and $W_k = I$.) Writing $\Aunif^{\mathrm{off}} := \Aunif - I = (\Aunif - t_n I) - (1 - t_n)I \succeq -(1 - t_n)I$ and restricting to the principal submatrix indexed by $E$ gives $P_E = p^{-1} \Pi_E \Aunif^{\mathrm{off}} \Pi_E \succeq -p^{-1}(1 - t_n)I$.
\end{proof}

\subsection{Regime~1: Near-threshold window cover (\texorpdfstring{$\tau_{K_r^{(k)}} \le t \le \tdense$}{tau <= t <= t\_dense})}\label{subsec:regime1}

Let $\Cdense = \Cdense(k, r)$ be the supercritical density constant chosen in Section~\ref{subsec:regime2} below, let $\pdense \in (0, 1)$ solve $\mu(\pdense) = \Cdense \ln n$, and set $\tdense := \lfloor \binom{n}{k} \pdense \rfloor$.

Recall the hitting-time window $[p_1^{(0)}, p_2^{(0)}] = [p_- - n^{-k/2},\, p_+ + n^{-k/2}]$ from Theorem~\ref{thm:localization-kn}. We cover $[\tau_{K_r^{(k)}}, \tdense]$ by overlapping density sandwiches $[p_1^{(j)}, p_2^{(j)}]$ ($j = 0, 1, \dots, J$):
\begin{itemize}[nosep]
  \item Window $0$: $[p_1^{(0)}, p_2^{(0)}]$, which satisfies $\mu_2^{(0)} - \mu_1^{(0)} = O(\ln\ln n)$.
  \item Windows $1, \dots, J$: starting from $\mu_1^{(1)} := \mu(p_+)$, advance geometrically with $\mu_2^{(j)} := \bigl(1 + \frac{1}{\ln\ln n}\bigr)\mu_1^{(j)}$ and overlap $\mu_1^{(j+1)} := \bigl(1 + \frac{1}{2\ln\ln n}\bigr)\mu_1^{(j)}$ until $\mu_2^{(J)} \ge \bigl(1 + \frac{1}{2\ln\ln n}\bigr)\Cdense \ln n$.
\end{itemize}
The number of windows is
\[
  J = \Biggl\lceil \frac{\ln(\Cdense / c_{k,r}) + o(1)}{\ln\bigl(1 + (2\ln\ln n)^{-1}\bigr)} \Biggr\rceil = O(\ln\ln n).
\]
Because the process $\{G_t\}$ and $\{G(p)\}$ are monotonically coupled via the arrival times $U_e$, the inequality $p_1^{(j+1)} \le p_2^{(j)}$ holds for every $0 \le j < J$ (including $p_1^{(1)} = p_+ < p_+ + n^{-k/2} = p_2^{(0)}$) and \emph{deterministically} implies $|E(G(p_1^{(j+1)}))| \le |E(G(p_2^{(j)}))|$. Moreover, scalar Chernoff gives $|E(G(p_2^{(J)}))| > \tdense$ w.h.p. Thus on the event of Theorem~\ref{thm:localization-kn}, every $t \in [\tau_{K_r^{(k)}}, \tdense]$ satisfies $G(p_1^{(j)}) \subseteq G_t \subseteq G(p_2^{(j)})$ for some $j \in \{0, \dots, J\}$.

\begin{proposition}[Transfer from Theorem~\ref{thm:main-s3} to all covered {$G \in [G_1, G_2]$}]\label{prop:regime1-transfer}
Fix a window $[G_1, G_2] = [G(p_1^{(j)}), G(p_2^{(j)})]$ ($0 \le j \le J$) and suppose the near-threshold spectral estimate of Theorem~\ref{thm:main-s3} holds at $p_2^{(j)}$ with failure probability $O(n^{-D})$. Then with probability $1 - O(n^{-c'})$ (for $c' = c'(k, r) > 0$), simultaneously for every $G \in [G_1, G_2]$ with $\min_{e \in E(G)} d_G(e) \ge 1$, the hypergraph $G$ admits a fractional $K_r^{(k)}$-decomposition.
\end{proposition}

\begin{proof}
Intersect the events of Theorem~\ref{thm:second-core} (Stage~1, envelopes, and Stage~2), Lemma~\ref{lem:lemma-v} applied to $G_2$ (yielding~(H1) and~(H4) for $G_2$ and all its subhypergraphs at scale $p = p_2$ with $\gamma = O(\sqrt{\ln n / (p_2 n)}) = O(n^{-(1-a)/2 + o(1)})$), and Theorem~\ref{thm:main-s3} at $G_2$ (yielding $\opnorm{\mu_2^{-1}\Kraw(G_2) - P_{E(G_2)}} = o(1)$).

Fix any covered $G \in [G_1, G_2]$ and let $(E_{\mathrm{reg}}(G), \cQ_{\mathrm{reg}}(G))$ be the ultra-regular second core of Theorem~\ref{thm:second-core}, with residual demands $b_e^{\mathrm{reg}}(G) = 1 - O(\ln\ln n / \ln n)$ and degrees $d_{\mathrm{reg}}(e; G) \in [(1 - 2\delta_n)\mu_1, (1 + 2\delta_n)\mu_1]$. Assign uniform reference weights $w_Q := 1/\mu_2$ to all $Q \in \cQ_{\mathrm{reg}}(G)$. We verify hypotheses~(H0)--(H4) of Theorem~\ref{thm:thmc} on $(E_{\mathrm{reg}}(G), \cQ_{\mathrm{reg}}(G), w)$ at ambient scale $p = p_2$, with $\lambda_0 = 1/2$ and $C_0$ depending only on $(k, r)$:
\begin{itemize}[nosep]
  \item \emph{\textup{(H0)} and load accuracy:} Since $\mu_2 / \mu_1 = 1 + O(1/\ln\ln n)$, every $e \in E_{\mathrm{reg}}(G)$ has load $s_e = d_{\mathrm{reg}}(e; G) / \mu_2 \in [1 - 3\delta_n,\, 1 + 2\delta_n] \subseteq [1/2, 2]$ for large $n$. Thus $\|b^{\mathrm{reg}}(G) - s\|_\infty = O(\delta_n) = o(1)$.
  \item \emph{\textup{(H1)} and \textup{(H4)}:} Inherited from $G_2$ by Lemma~\ref{lem:lemma-v} at scale $p = p_2$, since $E_{\mathrm{reg}}(G) \subseteq E(G_2)$.
  \item \emph{\textup{(H2)} (principal-submatrix comparison from $G_2$):} Set $P := P_{E_{\mathrm{reg}}(G)}$ (at scale $p = p_2$) and $\cE := K_{\mathrm{reg}} - P$, where $K_{\mathrm{reg}} := \mu_2^{-1} \Kraw(\cQ_{\mathrm{reg}}(G))$. For distinct $e, f \in E_{\mathrm{reg}}(G)$, $0 \le P_{ef} \le \frac{C(k,r)}{p_2 n^{k-|e\cap f|}}$. Because $E_{\mathrm{reg}}(G) \subseteq E(G_2)$, restricting $\mu_2^{-1}\Kraw(G_2) - P_{E(G_2)}$ to the principal submatrix $E_{\mathrm{reg}}(G)$ cannot increase the operator norm:
  \[
    \opnorm{\mu_2^{-1}\Kraw(G_2)\big|_{E_{\mathrm{reg}}(G)} - P}
    \le \opnorm{\mu_2^{-1}\Kraw(G_2) - P_{E(G_2)}} = o(1).
  \]
  Meanwhile, the symmetric difference $R := \Kraw(G_2)|_{E_{\mathrm{reg}}(G)} - \Kraw(\cQ_{\mathrm{reg}}(G))$ has nonnegative entries, and for every $e \in E_{\mathrm{reg}}(G)$ its row sum is at most
  \[
    (m - 1)\bigl(d_2(e) - d_{\mathrm{reg}}(e; G)\bigr)
    \le (m - 1)\bigl((d_2(e) - d_1(e)) + (d_G(e) - d_{\mathrm{reg}}(e; G))\bigr)
    = O\Bigl(\frac{\ln n}{\sqrt{\ln\ln\ln n}}\Bigr)
  \]
  by~\eqref{eq:sandwich-jump} and Theorem~\ref{thm:second-core}(ii). Write $L_n := O(\ln n / \sqrt{\ln\ln\ln n})$ for this maximum omitted-clique degree; by Schur's test, $\opnorm{\mu_2^{-1} R} \le (m - 1) L_n / \mu_2 = O\bigl((\ln\ln\ln n)^{-1/2}\bigr) = o(1)$, so $\opnorm{\cE} = o(1) \le \gamma_0$ for all large $n$.
  \item \emph{\textup{(H3)}:} By Lemma~\ref{lem:johnson-gap}, $P \succeq -O(1/(n p_2)) I = -o(1) I$. Hence
  \[
    B D_w B^\top = D_s + P + \cE \succeq \bigl(1 - O(\delta_n) - o(1)\bigr) I \succeq \frac{1}{2} I.
  \]
\end{itemize}
By Corollary~\ref{cor:cor-c-prime}, since $\|b^{\mathrm{reg}}(G) - s\|_\infty = o(1) < \ccoer$, there exist positive weights $x$ on $\cQ_{\mathrm{reg}}(G)$ meeting the residual demands $b^{\mathrm{reg}}(G)$ exactly. Combining $x$ with the nonnegative Stage~1 and Stage~2 peel weights yields a fractional $K_r^{(k)}$-decomposition of $G$.
\end{proof}

Summing the $O(n^{-c'})$ failure probability over all $J + 1 = O(\ln\ln n)$ windows covers all $\tau_{K_r^{(k)}} \le t \le \tdense$ with probability $1 - o(1)$.

\subsection{Regime~2: Supercritical and dense regime (\texorpdfstring{$\tdense \le t \le \binom{n}{k}$}{t\_dense <= t <= C(n,k)})}\label{subsec:regime2}

Fix $D := r + 5$. Let $C_0 = C_0(k, r, D) \ge 4$ be a constant large enough that Lemma~\ref{lem:lemma-v} holds with constant $C_0$ and $P_{ef} \le C_0 / (p n^{k-|e\cap f|})$ for all $e \neq f$. Let $\gamma_0, \ccoer > 0$ be the constants of Theorem~\ref{thm:thmc} for $(k, m, C_0, \lambda_0 = 1/4)$, and set
\[
  \eta := \min\Bigl\{\frac{\gamma_0}{8 m},\; \frac{\ccoer}{8},\; \frac{1}{32 m}\Bigr\} > 0.
\]
Cover $[\pdense, 1]$ by overlapping ratio-$(1 + \eta)$ windows $[p_1^{(j)}, p_2^{(j)}]$ defined by $\mu(p_2^{(j)}) = (1 + \eta)\mu(p_1^{(j)})$ and $\mu(p_1^{(j+1)}) = (1 + \eta/2)\mu(p_1^{(j)})$, terminating with a final window $[p_{\mathrm{top}}, 1]$ with $\mu(p_{\mathrm{top}}) \ge (1 + \eta)^{-1} \binom{n-k}{r-k}$ (whose upper endpoint is the complete hypergraph $G(1) = K_n^{(k)}$). Because $\mu$ grows from $\Cdense \ln n$ to $\binom{n-k}{r-k} \le n^{r-k}$, the number of windows is
\[
  J_{\mathrm{dense}} \le \Biggl\lceil \frac{(r - k)\ln n}{\ln(1 + \eta/2)} \Biggr\rceil + 1 = O_{k,r,\eta}(\ln n).
\]
By deterministic monotonicity of the arrival-time coupling, $p_1^{(j+1)} \le p_2^{(j)}$ gives $|E(G(p_1^{(j+1)}))| \le |E(G(p_2^{(j)}))|$ for every $j$. Shifting the first lower endpoint down to $(1 + \eta)^{-1/2}\pdense$ ensures $|E(G(p_1^{(1)}))| \le \tdense$ w.h.p.\ by scalar Chernoff, so w.h.p.\ every $t \in [\tdense, \binom{n}{k}]$ lies in $[G(p_1^{(j)}), G(p_2^{(j)})]$ for some $j$.

\begin{theorem}[Supercritical decomposition for all $t \ge \tdense$]\label{thm:regime2}
There exists $\Cdense = \Cdense(k, r, \eta, D) > 0$ such that for every fixed $p \in [\pdense, 1]$, writing $G := G^{(k)}(n,p)$ and $\mu := \mu(p) \ge \Cdense \ln n$, the following three events hold with probability $1 - O(n^{-D})$:
\begin{enumerate}[label=\textup{(E\arabic*)},nosep]
  \item $\max_{e \in \binom{[n]}{k}} |d_G(e)/\mu - 1| \le \eta$;
  \item $\opnorm{\mu^{-1} \Kraw(G) - P_{E(G)}} \le \eta$;
  \item $G$ and all its subhypergraphs satisfy \textup{(H1)} and \textup{(H4)} at scale $p$ with constant $C_0$ and error $\gamma \le \gamma_0$.
\end{enumerate}
Consequently, with probability $1 - O(n^{-D}\ln n) = 1 - o(1)$, simultaneously for every $t \in [\tdense, \binom{n}{k}]$, the hypergraph $G_t$ admits a fractional $K_r^{(k)}$-decomposition.
\end{theorem}

\begin{proof}
We first verify the consequence from~(E1)--(E3). Fix a window $[G_1, G_2] = [G(p_1^{(j)}), G(p_2^{(j)})]$ on which~(E1)--(E3) hold at both endpoints (note that at $p_2 = 1$, $G(1) = K_n^{(k)}$ satisfies~(E1) and~(E2) deterministically with zero error, and Lemma~\ref{lem:lemma-v} gives~(E3)). For any $G \in [G_1, G_2]$, assign uniform weights $w_Q := 1/\mu_2$ to all $Q \in \cK_r(G)$ with no peeling, and apply Theorem~\ref{thm:thmc} at common ambient scale $p := p_2^{(j)}$ with $(C_0, \lambda_0 = 1/4)$:
\begin{itemize}[nosep]
  \item \emph{\textup{(H0)} and load accuracy:} Every $e \in E(G)$ satisfies $d_1(e) \le d_G(e) \le d_2(e)$, so
  \[
    s_e(G) = \frac{d_G(e)}{\mu_2} \in \Bigl[\frac{1 - \eta}{1 + \eta},\; 1 + \eta\Bigr] \subseteq [1 - 2\eta,\, 1 + 2\eta] \subseteq [0, C_0],
  \]
  giving $\|\1 - s(G)\|_\infty \le 2\eta < \ccoer$.
  \item \emph{\textup{(H1)} and \textup{(H4)}:} Passed directly from $G_2$ at scale $p = p_2^{(j)}$ by~(E3).
  \item \emph{\textup{(H2)}:} Principal-submatrix restriction gives $\opnorm{\mu_2^{-1}\Kraw(G_2)|_{E(G)} - P_{E(G)}} \le \eta$ (with $P_{E(G)}$ at scale $p_2^{(j)}$), while the nonnegative difference $R := \Kraw(G_2)|_{E(G)} - \Kraw(G)$ has every row sum at most $(m - 1)(d_2(e) - d_1(e)) \le 4(m - 1)\eta \mu_2$, so Schur's test gives $\opnorm{\mu_2^{-1} R} \le 4(m - 1)\eta$. Thus $\cE(G) := \mu_2^{-1}\Kraw(G) - P_{E(G)}$ satisfies $\opnorm{\cE(G)} \le (4m - 3)\eta \le \min\{\gamma_0, 1/4\}$.
  \item \emph{\textup{(H3)}:} By Lemma~\ref{lem:johnson-gap}, $P_{E(G)} \succeq -o(1) I$, whence $B D_w B^\top = D_s + P_{E(G)} + \cE(G) \succeq (1 - 2\eta - o(1) - 1/4) I \succeq \frac{1}{4} I$.
\end{itemize}
Corollary~\ref{cor:cor-c-prime} then produces a strictly positive fractional $K_r^{(k)}$-decomposition of $G$. Union-bounding over all $J_{\mathrm{dense}} = O(\ln n)$ windows proves the consequence.

It remains to prove~(E1)--(E3) for any fixed $p \in [\pdense, 1]$ (assuming $p < 1$, as $p = 1$ is deterministic). Event~(E3) holds immediately by Lemma~\ref{lem:lemma-v}, since $p n \ge n^{1 - a} \ge n^{1/2}$ yields $\gamma = O(n^{-1/4}\sqrt{\ln n}) \le \gamma_0$.

\smallskip
\noindent\emph{Proof of \textup{(E1)}.}
Fix $e \in \binom{[n]}{k}$. For the lower tail across all $p \in [\pdense, 1]$, the Janson overlap parameter is
\[
  \Delta(e) = \sum_{s=k+1}^{r-1} O\Bigl(\frac{\mu^2}{n^{s-k} p^{\binom{s}{k} - 1}}\Bigr) \le C \mu^2 n^{-\epsbal},
\]
because $n^{s-k} p^{\binom{s}{k}-1}$ is increasing in $p$ and equals $n^{\beta_s} \ge n^{\epsbal}$ at $p = n^{-a}$. By Janson's inequality~\cite{Janson1990},
\[
  \PP\bigl(d_G(e) \le (1 - \eta)\mu\bigr)
  \le \exp\Bigl(-\frac{\eta^2 \mu^2}{2(\mu + \Delta(e))}\Bigr)
  \le \exp\Bigl(-\frac{\eta^2}{4}\min\Bigl\{\mu,\; \frac{n^{\epsbal}}{C}\Bigr\}\Bigr)
  \le n^{-(D + k + 1)}
\]
as soon as $\Cdense \ge 4(D + k + 1)/\eta^2$.

For the upper tail, split into two subregimes:
\begin{itemize}[nosep]
  \item \emph{Subregime 2A ($\mu \in [\Cdense \ln n,\, n^{\epsbal / (4m)}]$):} Here $p = O(n^{-a} \mu^{1/(m-1)})$, which is at most $O\bigl(n^{-a + \epsbal/(4m(m-1))}\bigr)$. Thus for every $1 \le j \le r - k - 1$ with $e_j = m - \binom{r-j}{k} \le m - 1$,
  \[
    n^j p^{e_j} = O\bigl(n^{-\beta_{r-j}} \mu^{e_j/(m-1)}\bigr) = O\bigl(n^{-\epsbal + \epsbal/(4m)}\bigr) \le n^{-\epsbal/2}.
  \]
  Hence the root-envelope proof of Lemma~\ref{lem:envelopes} still holds throughout Subregime~2A with a constant $C_{2D} = C_{2D}(k, r, D)$ \emph{independent of $\Cdense$}, giving $\PP(W(G) > C_{2D}) = O(n^{-2D})$. Applying Step~4 of Theorem~\ref{thm:general-s2} with $t = 1$ and $V_0 = e$ gives:
  \begin{itemize}[nosep]
    \item $\PP(Y_{\mathrm{disj}} \ge (1 + \eta/2)\mu) \le \exp(-\frac{\eta^2}{12}\mu) \le n^{-(D+k+1)}$ for $\Cdense \ge 12(D + k + 1)/\eta^2$;
    \item $E_{\mathrm{ov}} = O(\mu^2 n^{-\epsbal/2}) \le n^{-\epsbal/4}$, so $\PP(\exists q \text{ outside-disjoint overlapping pairs}) \le n^{-q\epsbal/4} \le n^{-(D+k+1)}$ for $q := \lceil 4(D + k + 1)/\epsbal \rceil$;
    \item on $\{W(G) \le C_{2D}\}$ with fewer than $q$ disjoint overlapping pairs, $|\cC_{\mathrm{ov}}| \le 2 r^2 q C_{2D}^2 = O(1) < \frac{\eta}{2}\mu$.
  \end{itemize}
  Thus $\PP(d_G(e) \ge (1 + \eta)\mu) = O(n^{-(D+k+1)})$.

  \item \emph{Subregime 2B ($\mu > n^{\epsbal / (4m)}$):} View $d_G(e) = \sum_{Q \ni e} \prod_{f \in E(Q)\setminus\{e\}} I_f$ as a degree-$(m-1)$ multilinear polynomial. For any nonempty subset $T$ of edges with $|T| = j \ge 1$ spanning $s' = |e \cup V(T)| \in \{k + 1, \dots, r\}$ vertices, we have $\E[\partial_T d_G(e)] \le O(\mu n^{-\epsbal})$ if $s' < r$ and $\le 1$ if $s' = r$. Applying Lemma~\ref{lem:poly-moment} with $q := \lceil 4(D + k + 1)\eta^{-1} \ln n \rceil$, we obtain $(q m)^j \Phi_j = O((\ln n)^m (1 + \mu n^{-\epsbal})) = o(\eta \mu)$ (since $\mu > n^{\epsbal/(4m)}$), whence $\E[d_G(e)^q] \le ((1 + \eta/2)\mu)^q$. By Markov's inequality,
  \[
    \PP\bigl(d_G(e) \ge (1 + \eta)\mu\bigr)
    \le \Bigl(\frac{1 + \eta/2}{1 + \eta}\Bigr)^q
    \le e^{-\eta q / 4} \le n^{-(D + k + 1)}.
  \]
\end{itemize}
Union-bounding over $\binom{n}{k}$ edges proves~(E1) with failure probability $O(n^{-D})$.

\smallskip
\noindent\emph{Proof of \textup{(E2)}.}
For each vertex coloring $\chi \in [r]^n$, let $K_\chi(G)$ count only $\chi$-rainbow $r$-cliques of $G$ (zero diagonal) and $(P_\chi)_{ef} := \mu^{-1} p^{m-2} |\{Q \text{ $\chi$-rainbow } r\text{-set} : Q \supseteq e \cup f\}|$ for distinct $e, f \in E(G)$. Since every $r$-set is $\chi$-rainbow for an exact fraction $r!/r^r$ of all $\chi \in [r]^n$,
\[
  \Kraw(G) - \mu P_{E(G)} = \frac{r^r}{r!} \E_{\chi \in [r]^n}\bigl[K_\chi(G) - \mu P_\chi\bigr].
\]
Set $\eta_1 := \frac{r!}{2 r^r m^3} \eta$. We show that uniformly over \emph{every} fixed $\chi \in [r]^n$,
\begin{equation}\label{eq:e2-rainbow}
  \PP_G\bigl(\opnorm{K_\chi(G) - \mu P_\chi} > m^3 \eta_1 \mu\bigr) = O(n^{-2D}).
\end{equation}
Assuming~\eqref{eq:e2-rainbow}, Markov's inequality and Fubini show that with probability $1 - O(n^{-D})$ over $G$, at most an $O(n^{-D})$ fraction of $\chi \in [r]^n$ violate the bound. Since $\opnorm{K_\chi(G) - \mu P_\chi} \le n^r$ deterministically and $D = r + 5$, we obtain $\opnorm{\Kraw(G) - \mu P_{E(G)}} \le \frac{\eta}{2}\mu + O(n^{r - D}) \le \eta \mu$, proving~(E2).

To prove~\eqref{eq:e2-rainbow}, fix any $\chi \in [r]^n$ and split $K_\chi(G) - \mu P_\chi$ into its $m(m - 1)$ off-diagonal blocks indexed by pairs of distinct rainbow edge types $(\tau_a, \tau_b)$ ($\tau_a, \tau_b \in \binom{[r]}{k}$). Fix one block $M$ with row set $E_a$ (edges of $G$ of type $\tau_a$) and column set $E_b$ (edges of $G$ of type $\tau_b$). List the remaining $m - 2$ rainbow edge types as $\sigma_1, \dots, \sigma_{m-2}$, with ambient edge sets $\cE_1, \dots, \cE_{m-2}$. Since $\E[M \mid E_a, E_b] = \mu (P_\chi)_{E_a \times E_b}$, telescoping across $\cE_1, \dots, \cE_{m-2}$ gives
\[
  M - \E[M \mid E_a, E_b] = \sum_{\ell=1}^{m-2} D_\ell,
  \qquad
  D_\ell := \sum_{j \in \cE_\ell} (I_j - p) A_j^{(\ell)},
\]
where conditional on $(E_a, E_b, \cE_1, \dots, \cE_{\ell-1})$, the indicators $\{I_j : j \in \cE_\ell\}$ are i.i.d.\ $\mathrm{Bernoulli}(p)$, and $A_j^{(\ell)} \ge 0$ is measurable with respect to $(E_a, E_b, \cE_1, \dots, \cE_{\ell-1})$ with entry
\begin{align*}
  A_j^{(\ell)}(e, f) := p^{m - 2 - \ell} \bigl|\bigl\{Q \text{ $\chi$-rainbow } r\text{-set} :{}& e, f, j \subset Q, \\
  &\text{types } \sigma_1,\dots,\sigma_{\ell-1} \text{ of } Q \text{ are in } G\bigr\}\bigr|.
\end{align*}
Define the row sums $R_j(e) := \sum_{f \in E_b} A_j^{(\ell)}(e, f)$, column sums $C_j(f) := \sum_{e \in E_a} A_j^{(\ell)}(e, f)$, and aggregate sums $S_\ell(e) := \sum_{j \in \cE_\ell} p R_j(e)$ and $S'_\ell(f) := \sum_{j \in \cE_\ell} p C_j(f)$. Put
\[
  L_{\max} := \max\Bigl\{\max_{e, j} R_j(e),\; \max_{f, j} C_j(f)\Bigr\}.
\]
By Schur's test on nonnegative matrices, $\opnorm{A_j^{(\ell)}} \le L_{\max}$, and the Matrix Bernstein variance parameter satisfies
\begin{align*}
  v &:= \max\left\{\opnorm{\sum_{j \in \cE_\ell} p A_j^{(\ell)} (A_j^{(\ell)})^\top},\; \opnorm{\sum_{j \in \cE_\ell} p (A_j^{(\ell)})^\top A_j^{(\ell)}}\right\} \\
  &\le L_{\max} \cdot \max\bigl\{\max_e S_\ell(e),\; \max_f S'_\ell(f)\bigr\}.
\end{align*}

Observe first that for every $p \in [\pdense, 1]$, we have $p (\ln n)^{m+1} = o(\mu)$: if $p \le n^{-a/2}$, then $p (\ln n)^{m+1} \le n^{-a/2}(\ln n)^{m+1} = o(1) = o(\mu)$, whereas if $p > n^{-a/2}$, then $\mu = \Omega(n^{r-k} n^{-(a/2)(m-1)}) = \Omega(n^{(r-k)/2}) \ge \Omega(n^{1/2})$, so $p(\ln n)^{m+1} \le (\ln n)^{m+1} = o(\mu)$.

We now bound $S_\ell(e)$ and $R_j(e)$ (and symmetrically $S'_\ell(f)$ and $C_j(f)$) uniformly in $\chi \in [r]^n$ with failure probability $O(n^{-2D})$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item \emph{Bound on $S_\ell(e)$:} Because every rainbow $Q \ni e$ has a unique edge $j \in \cE_\ell$,
  \[
    S_\ell(e) = p^{m - 1 - \ell} \bigl|\bigl\{Q \text{ rainbow } \ni e : \text{types } \tau_b, \sigma_1, \dots, \sigma_{\ell-1} \text{ of } Q \text{ are in } G\bigr\}\bigr|.
  \]
  Its mean is $\Phi_0 \le \mu$ (valid for any coloring $\chi$). For any nonempty subset $T$ of the $\ell$ present-required types spanning $s' = |e \cup V(T)| \in \{k+1, \dots, r\}$ vertices, we have $\E[\partial_T S_\ell(e)] \le O(\mu n^{-\epsbal})$ if $s' < r$, and $\E[\partial_T S_\ell(e)] \le p^{m - 1 - \ell} \le p$ if $s' = r$ (since $\ell \le m - 2$). Applying Lemma~\ref{lem:poly-moment} with $q := \lceil 3(2D + k + 1)\ln n \rceil$ yields $\E[S_\ell(e)^q] \le ((1 + o(1))\mu)^q$ (using $p(\ln n)^{m+1} = o(\mu)$), so Markov gives $\PP(S_\ell(e) > 3\mu) \le 2^{-q} \le n^{-(2D+k+1)}$. Union-bounding over $e$ gives $\max_e S_\ell(e) \le 3\mu$ with failure $O(n^{-2D})$.

  \item \emph{Bound on $R_j(e)$:} Set $S := e \cup j$ and $s := |S| \in \{k + 1, \dots, \min(2k, r)\}$. If $s = r$, then $Q = e \cup j$ is unique and $R_j(e) \le p^{m - 2 - \ell} \le 1$ deterministically. Suppose $k + 1 \le s \le r - 1$. Any indicator $I_h$ with $h \subseteq S$ (of type in $\{\tau_b, \sigma_1, \dots, \sigma_{\ell-1}\}$) is a common factor across all rainbow $Q \supseteq S$ and is dropped via $I_h \le 1$, leaving a multilinear polynomial in indicators of edges not contained in $S$. For any subset $T$ (empty or nonempty) of those remaining present-required types spanning $s' = |S \cup V(T)| \in \{s, \dots, r\}$ vertices, counting remaining edges outside $S \cup V(T)$ gives
  \[
    \E[\partial_T R_j(e)] \le \begin{cases}
      n^{r - s'} p^{m - \binom{s'}{k}} = O(\mu n^{-\epsbal}) & \text{if } s' < r, \\
      p^{m - 2 - \ell} & \text{if } s' = r.
    \end{cases}
  \]
  If $\ell \le m - 3$, then $p^{m - 2 - \ell} \le p$, and Lemma~\ref{lem:poly-moment} with $q := \lceil (2D + 2k + 1)\ln n \rceil$ plus Markov gives $R_j(e) \le O((\ln n)^m(p + \mu n^{-\epsbal})) = o(\mu / \ln n)$ with failure $n^{-(2D + 2k + 1)}$. If $\ell = m - 2$, then either $\mu \le n^{\epsbal/(4m)}$ (Subregime~2A, where $R_j(e) \le \ext_G(e \cup j) \le W(G) \le C_{2D}$ with failure $O(n^{-2D})$, defining the conditioning event directly on $R_j(e), C_j(f)$ so it is measurable with respect to $(E_a, E_b, \cE_1, \dots, \cE_{\ell-1})$) or $\mu > n^{\epsbal/(4m)}$ (Subregime~2B, where Lemma~\ref{lem:poly-moment} with $q = \lceil (2D + 2k + 1)\ln n \rceil$ gives $R_j(e) \le O((\ln n)^m(1 + \mu n^{-\epsbal})) = o(\mu / \ln n)$ with failure $n^{-(2D+2k+1)}$).
\end{enumerate}

Thus in every case ($\ell \in \{1, \dots, m - 2\}$, all $p \in [\pdense, 1]$), with failure probability $O(n^{-2D})$, the $(E_a, E_b, \cE_1, \dots, \cE_{\ell-1})$-measurable event $\cG_{\ell-1}$ holds with $L_{\max} \le \max\{C_{2D},\, o(\mu/\ln n)\}$ and $v \le 3\mu L_{\max}$. Conditional on any realization in $\cG_{\ell-1}$, Tropp's rectangular Matrix Bernstein inequality~\cite[Theorem~1.6]{Tropp2012} yields
\[
  \PP\bigl(\opnorm{D_\ell} > \eta_1 \mu \mid \cG_{\ell-1}\bigr)
  \le 2 n^k \exp\Bigl(-\frac{\eta_1^2 \mu^2 / 2}{3\mu L_{\max} + \eta_1 \mu L_{\max}/3}\Bigr)
  \le 2 n^k \exp\Bigl(-\frac{\eta_1^2 \mu}{8 L_{\max}}\Bigr)
  \le n^{-2D},
\]
as soon as $\Cdense \ge 8 C_{2D}(2D + k + 1)/\eta_1^2$ (recall $C_{2D}$ does not depend on $\Cdense$). Summing over $\ell = 1, \dots, m - 2$ and all $m(m - 1)$ blocks proves~\eqref{eq:e2-rainbow}, completing the proof of Theorem~\ref{thm:regime2}.
\end{proof}

\section{Signature-Label Trace Inequality and Near-Threshold Spectral Concentration}\label{sec:spectral}

In this section we prove Theorem~\ref{thm:main-s3} for all fixed $r > k \ge 2$ and thereby complete the proof of Theorem~\ref{thm:main-kn}. The core ingredient is a real-weighted trace inequality for sums of random matrices whose labels are determined by row and column projections (Theorem~\ref{thm:s4}). A single choice of first edge type places \emph{every} level-$1$ terminal block (whether disjoint or overlapping) directly under Theorem~\ref{thm:s4}, yielding a self-contained proof that uses no external random-matrix inequalities beyond Tropp's Matrix Bernstein bound for levels $t \ge 2$.

\subsection{The signature-label trace inequality}\label{subsec:s4}

Let $X$ and $Y$ be finite sets with $N := |X| + |Y|$, and let $\sigma : X \to \cU$ and $\tau : Y \to \cV$ be maps to finite sets (\emph{signatures}), regarded as disjoint ($\cU \cap \cV = \emptyset$). Labels are pairs $j = (u, v) \in J \subseteq \cU \times \cV$. For each $j \in J$, let $A_j \in \R_{\ge 0}^{X \times Y}$ be a deterministic nonnegative real matrix, and assume:
\begin{enumerate}[label=\textup{(\Alph*)},nosep]
  \item[(S)] \emph{(Signature)} $A_{(u,v)}(x, y) \neq 0$ implies $\sigma(x) = u$ and $\tau(y) = v$.
  \item[(W)] \emph{(Label sums)} Every row sum and every column sum of every $A_j$ is at most $W$, where $W \ge 1$.
  \item[($\Delta$)] \emph{(Aggregate mass)} For numbers $p_j \in [0, 1]$ ($j \in J$),
  \[
    \max_{x \in X} \sum_{j \in J} \sum_{y \in Y} p_j A_j(x, y) \le \Delta,
    \qquad
    \max_{y \in Y} \sum_{j \in J} \sum_{x \in X} p_j A_j(x, y) \le \Delta.
  \]
  \item[($\xi$)] \emph{(Random signs)} The random variables $\{\xi_j : j \in J\}$ are independent with $\E[\xi_j] = 0$, $|\xi_j| \le 1$, and $\E[\xi_j^2] \le p_j$.
\end{enumerate}
Set $T := \sum_{j \in J} \xi_j A_j$ and form its symmetric dilation
\[
  \cH := \begin{pmatrix} 0 & T \\ T^\top & 0 \end{pmatrix}.
\]

\begin{theorem}[Signature-label trace inequality]\label{thm:s4}
Under hypotheses \textup{(S)}, \textup{(W)}, \textup{($\Delta$)}, and \textup{($\xi$)}, for every integer $q \ge 1$,
\begin{equation}\label{eq:s4-trace}
  \E\bigl[\tr \cH^{2q}\bigr] \le 2 N W^{2q} \bigl(159(\Delta + q + 1)\bigr)^q.
\end{equation}
Consequently, if $N \le 2 n^K$, $D > 0$, and $q = \lceil (K + D)\ln n \rceil$, then
\begin{equation}\label{eq:s4-tail}
  \PP\Bigl(\opnorm{T} > 35 W \sqrt{\Delta + q + 1}\Bigr) \le 4 n^{-K - 2D}.
\end{equation}
\end{theorem}

The proof rests on two lemmas: projecting each closed walk onto the quotient bipartite graph $\cU \sqcup \cV$ of signatures, and bounding the resulting sum over walk shapes by comparison with an i.i.d.\ random matrix.

Write $A := \sum_{j \in J} A_j$. By~(S), at most one label contributes to each entry: $T(x, y) = \xi_{(\sigma(x), \tau(y))} A(x, y)$ (with $A(x, y) = 0$ if $(\sigma(x), \tau(y)) \notin J$). Define $\operatorname{sig} : X \sqcup Y \to \cU \sqcup \cV$ to agree with $\sigma$ on $X$ and $\tau$ on $Y$, and let $\widetilde{A}(x, y) = \widetilde{A}(y, x) := A(x, y)$ be the symmetric dilation of $A$ on $X \sqcup Y$. Expanding the trace gives
\begin{equation}\label{eq:s4-expand}
  \E\bigl[\tr \cH^{2q}\bigr]
  = \sum_{w} \Bigl(\prod_{i=1}^{2q} \widetilde{A}(v_{i-1}, v_i)\Bigr)
    \,\E\Bigl[\prod_{i=1}^{2q} \xi_{\{s_{i-1}, s_i\}}\Bigr],
  \qquad s_i := \operatorname{sig}(v_i),
\end{equation}
summed over alternating closed walks $w = (v_0, v_1, \dots, v_{2q} = v_0)$ in $X \sqcup Y$ (where $\xi_{\{s_{i-1}, s_i\}}$ denotes $\xi_{(u, v)}$ with $u \in \cU$ and $v \in \cV$ among $\{s_{i-1}, s_i\}$, which is well-defined because $\cU \cap \cV = \emptyset$ and the walk alternates sides). The label of step $i$ is the edge $\{s_{i-1}, s_i\}$ of the complete bipartite graph on $\cU \sqcup \cV$, so $s(w) := (s_0, \dots, s_{2q} = s_0)$ is a closed walk in that bipartite graph whose traversed edges are precisely the labels of $w$.

If some edge of $s(w)$ is traversed only once, then $\E[\prod_{i=1}^{2q} \xi_{\{s_{i-1}, s_i\}}] = 0$ by independence and centering. Otherwise every traversed label $j$ has multiplicity $r_j \ge 2$, and $|\xi_j| \le 1$ implies $\E[|\xi_j|^{r_j}] \le \E[\xi_j^2] \le p_j$, so
\begin{equation}\label{eq:s4-moment}
  \Bigl|\E\Bigl[\prod_{i=1}^{2q} \xi_{\{s_{i-1}, s_i\}}\Bigr]\Bigr| \le \prod_{j \text{ used by } s(w)} p_j,
\end{equation}
with one factor $p_j$ per distinct label.

Call two closed walks in $\cU \sqcup \cV$ of the same \emph{shape} if a side-preserving bijection between their vertex sets maps one walk to the other step by step (the starting side is part of the shape). Let $\cS_q$ be the set of shapes of length $2q$ in which every traversed edge is used at least twice. For $S \in \cS_q$, let $m_1(S), m_2(S) \ge 1$ be the numbers of distinct vertices on the two sides, $m(S) := m_1(S) + m_2(S)$, and $e(S)$ the number of distinct edges. Since $S$ is connected and every edge appears at least twice,
\begin{equation}\label{eq:s4-counts}
  e(S) \le q, \qquad m(S) \le e(S) + 1 \le q + 1, \qquad m_1(S), m_2(S) \le q.
\end{equation}

\begin{lemma}[Per-shape fibre bound]\label{lem:s4-shape}
For every $S \in \cS_q$,
\[
  \sum_{w : s(w) \text{ has shape } S} \Bigl(\prod_{i=1}^{2q} \widetilde{A}(v_{i-1}, v_i)\Bigr) \prod_{j \text{ used}} p_j
  \le N_S \Delta^{m(S) - 1} W^{2q - m(S) + 1},
\]
where $N_S$ equals $|X|$ or $|Y|$ according to the starting side of $S$.
\end{lemma}

\begin{proof}
Because every summand is nonnegative, drop the closing condition $v_{2q} = v_0$ (retaining $s_{2q} = s_0$, which is fixed by $S$). Attach each factor $p_j$ to the step $i$ at which edge $j$ is traversed for the first time. The shape $S$ completely determines, for each $i \in \{1, \dots, 2q\}$, whether step $i$ is a first traversal of its edge and whether $s_i$ is a new signature or equals a prescribed earlier signature $s_a$ ($a < i$).

Sum over $v_{2q}, v_{2q-1}, \dots, v_1$ in reverse order, holding $v_0, \dots, v_{i-1}$ fixed when summing $v_i$. At step $i$ there are three cases:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item \emph{First traversal, new signature $s_i$:} dropping the constraint that $s_i$ differs from earlier signatures, the sum over $v_i$ is at most $\sum_v p_{\{s_{i-1}, \operatorname{sig}(v)\}} \widetilde{A}(v_{i-1}, v) \le \Delta$ by~($\Delta$).
  \item \emph{First traversal, old signature $s_i = s_a$:} the label $j = \{s_{i-1}, s_a\}$ is determined, so the sum is $p_j$ times one row or column sum of $A_j$, which is at most $p_j W \le W$ by~(W).
  \item \emph{Repeated traversal:} again $s_i = s_a$ is determined by $S$ and no $p_j$ is attached, so the sum is one row or column sum of a single $A_j$, at most $W$ by~(W).
\end{enumerate}
Case~(1) occurs exactly $m(S) - 1$ times (once for each signature other than $s_0$), and the remaining $2q - m(S) + 1$ steps each contribute at most $W$. Finally, summing over $v_0$ contributes $N_S$.
\end{proof}

\begin{lemma}[Shape sum via comparison matrix]\label{lem:s4-sum}
For every real $\Delta \ge 0$ and integer $q \ge 1$, putting $d := \lceil \Delta \rceil + q$,
\[
  \sum_{S \in \cS_q} \Delta^{m(S) - 1} \le 2(159 d)^q.
\]
\end{lemma}

\begin{proof}
Let $Z$ be a random variable taking the value $2$ with probability $1/3$ and $-1$ with probability $2/3$. Then $\E[Z] = 0$, and for every integer $s \ge 2$,
\[
  \E[Z^s] = \frac{2^s + 2(-1)^s}{3} \ge 1
\]
(equaling $2$ for $s = 2, 3$ and at least $(16 - 2)/3$ for $s \ge 4$). Let $M$ be a $d \times d$ matrix with i.i.d.\ entries distributed as $Z$, and let $\cH_M := \bigl(\begin{smallmatrix} 0 & M \\ M^\top & 0 \end{smallmatrix}\bigr)$. Expanding $\E[\tr \cH_M^{2q}]$ over alternating closed walks in $K_{d,d}$, walks with a singly traversed edge vanish while every other walk contributes at least $1$. Each shape $S \in \cS_q$ is realized by exactly $(d)_{m_1(S)} (d)_{m_2(S)}$ walks, where $(d)_i := d(d - 1)\cdots(d - i + 1)$. Hence
\[
  \E\bigl[\tr \cH_M^{2q}\bigr] \ge \sum_{S \in \cS_q} (d)_{m_1(S)} (d)_{m_2(S)}.
\]
By~\eqref{eq:s4-counts}, $m_1(S), m_2(S) \le q$, so every factor in both falling factorials is at least $d - q + 1 = \lceil \Delta \rceil + 1 \ge \Delta$. Setting aside one factor equal to $d$ yields $(d)_{m_1(S)}(d)_{m_2(S)} \ge d \Delta^{m(S) - 1}$. Because $\tr \cH_M^{2q} \le 2 d \opnorm{M}^{2q}$ (as $\cH_M$ has dimension $2d$ and eigenvalues $\pm \sigma_i(M)$), we obtain
\begin{equation}\label{eq:s4-comp}
  \sum_{S \in \cS_q} \Delta^{m(S) - 1} \le d^{-1} \E\bigl[\tr \cH_M^{2q}\bigr] \le 2 \E\bigl[\opnorm{M}^{2q}\bigr].
\end{equation}

To bound $\E[\opnorm{M}^{2q}]$, fix a $(1/4)$-net $\mathcal{N}$ of the unit sphere $S^{d-1}$ with $|\mathcal{N}| \le 9^d$, so $\opnorm{M} \le 2 \max_{x, y \in \mathcal{N}} x^\top M y$. For fixed unit vectors $x, y \in \R^d$, the sum $x^\top M y = \sum_{a, b=1}^d x_a y_b M_{ab}$ consists of independent centered variables with ranges of length $3|x_a y_b|$ and $\sum_{a,b} x_a^2 y_b^2 = 1$. By Hoeffding's inequality~\cite[Theorem~2]{Hoeffding1963}, $\PP(x^\top M y \ge s) \le e^{-2s^2/9}$ for all $s \ge 0$. Union-bounding over $|\mathcal{N}|^2 \le 81^d$ pairs with $s^2 = \frac{9}{2}(d\ln 81 + u)$ gives
\[
  \PP\bigl(\opnorm{M}^2 \ge 18(d\ln 81 + u)\bigr) \le e^{-u} \qquad (u \ge 0).
\]
Thus $\opnorm{M}^2$ is stochastically dominated by $18(d\ln 81 + E_1)$, where $E_1 \sim \mathrm{Exp}(1)$. Using $(x + y)^q \le 2^{q-1}(x^q + y^q)$, $\E[E_1^q] = q! \le q^q \le d^q$, and $\ln 81 < 4.395$,
\[
  \E\bigl[\opnorm{M}^{2q}\bigr]
  \le 18^q \cdot 2^{q-1}\bigl((4.395 d)^q + d^q\bigr)
  \le (36 \cdot 4.395\, d)^q
  \le (159 d)^q.
\]
Substituting into~\eqref{eq:s4-comp} finishes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:s4}]
Combining~\eqref{eq:s4-expand}, \eqref{eq:s4-moment}, Lemma~\ref{lem:s4-shape}, $W \ge 1$, and $N_S \le N$ yields $\E[\tr \cH^{2q}] \le N W^{2q} \sum_{S \in \cS_q} \Delta^{m(S)-1}$. Applying Lemma~\ref{lem:s4-sum} with $d = \lceil \Delta \rceil + q \le \Delta + q + 1$ proves~\eqref{eq:s4-trace}. For~\eqref{eq:s4-tail}, Markov's inequality on $\opnorm{T}^{2q} = \opnorm{\cH}^{2q} \le \tr \cH^{2q}$ with threshold $R := 35 W \sqrt{\Delta + q + 1}$ gives failure probability at most $2N (159 / 35^2)^q \le 4 n^K e^{-2q} \le 4 n^{-K - 2D}$, since $159 e^2 < 1175 < 35^2 = 1225$.
\end{proof}

\subsection{Colored reconstruction and reversed telescoping}\label{subsec:s3-setup}

We now prove Theorem~\ref{thm:main-s3}. Fix integers $r > k \ge 2$, constants $0 < c_1 \le C_{\mathrm{up}}$, and $D > 0$, and let $p = p(n)$ satisfy $c_1 \ln n \le \mu := \mu(p) \le C_{\mathrm{up}} \ln n$. Recall the strict-balance margins $\beta_s$ and $\epsbal$ from~\eqref{eq:strict-balance}, and set $\eta_0 := \epsbal / 8 > 0$, so that $p \le n^{-4\eta_0}$ and $\lambda_s := n^{r-s} p^{m - \binom{s}{k}} = n^{-\beta_s + o(1)} \le n^{-4\eta_0}$ for all $k < s < r$ and all large $n$.

Embed matrices on $E(G(p))$ into $\R^{\binom{[n]}{k} \times \binom{[n]}{k}}$ by zero extension, writing $I_e := \1_{e \in E(G(p))}$. Choose an independent uniform vertex coloring $\chi : [n] \to [r]$. Call an $r$-set $Q \in \binom{[n]}{r}$ \emph{transversal} if $\chi$ is injective on $Q$. Each fixed $r$-set is transversal with exact probability $c_{\mathrm{col}} := r!/r^r$.

For each ordered pair of distinct $k$-element color types $(L_1, L_2)$ ($L_1, L_2 \in \binom{[r]}{k}$), list the remaining $\ell := m - 2$ color $k$-types as $g_1, \dots, g_\ell$, with $g_1$ chosen in Proposition~\ref{prop:s3-teq1} below. For a transversal $Q$, let $J_t(Q)$ be the indicator of its edge of type $g_t$. We use the exact \emph{reversed telescoping identity}:
\begin{equation}\label{eq:rev-telescope}
  \prod_{t=1}^{\ell} J_t(Q) - p^\ell
  = \sum_{t=1}^{\ell} p^{t-1} \bigl(J_t(Q) - p\bigr) \prod_{u > t} J_u(Q).
\end{equation}
Summing over transversal $Q$ with row $e$ of type $L_1$ and column $f$ of type $L_2$ (matching on $L_1 \cap L_2$), let $T_t^{(L_1, L_2)} := \sum_{j \text{ of type } g_t} (I_j - p) A_j^{(t)}$, where
\begin{equation}\label{eq:s3-aj}
  A_j^{(t)}(e, f) := I_e I_f \sum_{\substack{Q \supseteq e, f, j \\ Q \text{ transversal}}} p^{t-1} \prod_{u > t} J_u(Q).
\end{equation}
Let $\cF_t$ be the $\sigma$-field generated by all edges not of type $g_t$. Because a transversal $r$-set contains a unique edge of type $g_t$ (namely $j$ itself), the matrix $A_j^{(t)}$ depends only on edges of types $\neq g_t$, so $A_j^{(t)}$ is strictly $\cF_t$-measurable while $\{I_j : j \text{ of type } g_t\}$ are conditionally i.i.d.\ $\mathrm{Bernoulli}(p)$. Averaging over $\chi \in [r]^n$ reconstructs the uncolored centered matrix entry by entry:
\begin{equation}\label{eq:s3-reconstruct}
  c_{\mathrm{col}}\bigl(\Kraw(G(p)) - \mu P_{E(G(p))}\bigr)
  = \E_\chi\Biggl[\sum_{L_1 \neq L_2} \sum_{t=1}^{m-2} T_t^{(L_1, L_2)}\Biggr].
\end{equation}
(Here the two-terminal conditional mean of $\Kraw(G(p))_{ef}$ for distinct $e, f \in E(G(p))$ is $\binom{n - |e\cup f|}{r - |e\cup f|} p^{m-2} = \mu (P_{E(G(p))})_{ef}$, since the two edges $e, f$ are already fixed.)

To average over $\chi$ without union-bounding over $r^n$ colorings, observe that if for each fixed $\chi$ a block admits a decomposition $T = T^g + T^b$ with $(\E_G[\opnorm{T^g}^q])^{1/q} \le B$ at $q = \lceil C_D \ln n \rceil$ and $\E_G[\opnorm{T^b}] \le n^{-A}$ uniformly in $\chi$, then Minkowski's inequality gives $(\E_G[\opnorm{\E_\chi T^g}^q])^{1/q} \le B$ (whence Markov yields $\opnorm{\E_\chi T^g} \le e B$ with failure $e^{-q} \le n^{-C_D}$), while Fubini and Markov yield $\opnorm{\E_\chi T^b} \le n^{-1}$ with failure $n^{-(A-1)}$. Since $\opnorm{T_t^{(L_1, L_2)}} \le n^r$ deterministically, any bad-event probability $O(n^{-(A + r)})$ suffices for $\E_G[\opnorm{T^b}] \le n^{-A}$.

\subsection{Bounds on levels \texorpdfstring{$t \ge 2$}{t >= 2} and \texorpdfstring{$t = 1$}{t = 1}}\label{subsec:s3-blocks}

We bound the coefficients using our self-contained polynomial moment bound (Lemma~\ref{lem:poly-moment}).

\begin{lemma}[Coefficient bounds]\label{lem:s3-coeff}
Fix any $A > 0$. Uniformly over every fixed coloring $\chi \in [r]^n$ and every pair $L_1 \neq L_2$, with failure probability $O(n^{-A})$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
  \item \emph{(Small coefficients, $t \ge 2$):} $\max_j \max\bigl\{\|A_j^{(t)}\1\|_\infty,\, \|(A_j^{(t)})^\top \1\|_\infty\bigr\} \le n^{-\eta_0}$;
  \item \emph{(Aggregate mass, all $t \ge 1$):} $p \bigl\|\sum_j A_j^{(t)}\1\bigr\|_\infty \le C \mu$ and $p \bigl\|\sum_j (A_j^{(t)})^\top \1\bigr\|_\infty \le C \mu$ for a constant $C = C(k, r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each quantity is bounded (after dropping $I_e$) by a nonnegative multilinear polynomial $Z$ of degree at most $m - 2$ in independent $\mathrm{Bernoulli}(p)$ variables.
\begin{itemize}[nosep]
  \item For~(i), fix $e$ and $j$ of type $g_t$ ($H := t - 1 \ge 1$, $|e \cup j| \ge k + 1$). In any transversal $Q \supseteq e \cup j$, the edge $f$ of type $L_2$ is unique, so the row sum is at most $Z = p^H \sum_{Q \supseteq e, j} \prod_{v \in \mathcal{R}(Q)} I_v$ with $|\mathcal{R}(Q)| = m - 2 - H$. Any derivative with respect to $d \ge 0$ indicators spanning $u \in [k + 1, r]$ vertices with $e \cup j$ has expectation at most $C n^{r-u} p^{m-2-d}$: for $u < r$, $d \le \binom{u}{k} - 2$ gives $O(\lambda_u) \le O(n^{-4\eta_0})$; for $u = r$, $d \le m - 2 - H$ gives $O(p^H) \le O(p) \le O(n^{-4\eta_0})$. Applying Lemma~\ref{lem:poly-moment} with the constant $q := \lceil (A + 2k + 2)/\eta_0 \rceil$ gives $\E[Z^q] \le (C_q n^{-4\eta_0})^q$, so Markov yields $\PP(Z > n^{-\eta_0}) \le n^{-(A + 2k + 2)}$ for large $n$. Union-bounding over at most $n^{2k}$ pairs $(e, j)$ proves~(i); columns are symmetric.
  \item For~(ii), fix $e$. Each transversal $Q \ni e$ determines its edge $j$ of type $g_t$ uniquely and contributes $p^{H+1} \prod_{v \in \mathcal{R}(Q)} I_v$, with mean $\Phi_0 \le C\mu$. Any nonempty derivative fixing $d \ge 1$ indicators spanning $u$ vertices with $e$ has expectation at most $O(\lambda_u)$ if $u < r$ (as $d \le \binom{u}{k} - 1$) and at most $O(p^{H+1}) \le O(p)$ if $u = r$, hence at most $O(n^{-4\eta_0})$ in all cases. Applying Lemma~\ref{lem:poly-moment} with $q := \lceil (A + k + 2)\ln n \rceil$ gives $(qm)^d \Phi_d = o(\mu)$, so $\E[Z^q] \le ((C + 1)\mu)^q$ and Markov gives $\PP(Z > e(C + 1)\mu) \le n^{-(A + k + 2)}$. Union-bounding over $e$ proves~(ii). \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Levels $t \ge 2$]\label{prop:s3-tge2}
For every $D > 0$, with probability $1 - O(n^{-D})$, the reconstructed sum over all $L_1 \neq L_2$ and all $t \ge 2$ has operator norm $O_D(n^{-\eta_0/2} \mu)$.
\end{proposition}

\begin{proof}
Fix $\chi$, $L_1 \neq L_2$, and $t \ge 2$. Let $\cG_t \in \cF_t$ be the intersection of events~(i) and~(ii) of Lemma~\ref{lem:s3-coeff} (with $A = D + r + 2$), and split $T_t^{(L_1, L_2)} = T^g + T^b$ with $T^g := T_t^{(L_1, L_2)} \1_{\cG_t}$. On $\cG_t$, conditional on $\cF_t$, every summand satisfies $\opnorm{A_j^{(t)}} \le L := n^{-\eta_0}$ and the Matrix Bernstein variance parameter satisfies $v \le C n^{-\eta_0} \mu$ by Schur's test. Integrating Tropp's rectangular Matrix Bernstein tail~\cite[Theorem~1.6]{Tropp2012} at moment $q := \lceil (D + 2)\ln n \rceil$ gives
\[
  \bigl(\E\bigl[\opnorm{T^g}^q \mid \cF_t\bigr]\bigr)^{1/q}
  \le C_D \bigl(\sqrt{n^{-\eta_0} \mu q} + n^{-\eta_0} q\bigr) = O_D(n^{-\eta_0/2}\mu).
\]
Averaging over $\chi$ via Minkowski and Fubini--Markov (with $\E[\opnorm{T^b}] \le n^r \PP(\cG_t^c) = O(n^{-(D+2)})$) proves the proposition.
\end{proof}

We now handle \emph{all} pairs $L_1 \neq L_2$ at level $t = 1$ (both disjoint and overlapping terminals, $0 \le |L_1 \cap L_2| \le k - 1$) in a single application of Theorem~\ref{thm:s4}.

\begin{proposition}[Level $t = 1$, all pairs $L_1 \neq L_2$]\label{prop:s3-teq1}
For every $D > 0$, with probability $1 - O(n^{-D})$, the reconstructed sum over all pairs $L_1 \neq L_2$ in $\binom{[r]}{k}$ at $t = 1$ has operator norm $O_D(\sqrt{\mu})$.
\end{proposition}

\begin{proof}
Fix any distinct $L_1, L_2 \in \binom{[r]}{k}$, set $R_0 := L_1 \cap L_2$ and $h := |R_0| \in \{0, 1, \dots, k - 1\}$, and fix a coloring $\chi \in [r]^n$. Because $|L_1 \setminus R_0| = |L_2 \setminus R_0| = k - h \ge 1$, we choose the first edge type $g_1 \subseteq L_1 \cup L_2$ as follows:
\begin{itemize}[nosep]
  \item if $2(k - h) \ge k$, pick $U \subseteq L_1 \setminus R_0$ of size $\lfloor k/2 \rfloor \ge 1$, $V \subseteq L_2 \setminus R_0$ of size $\lceil k/2 \rceil \ge 1$, and set $R' := \emptyset$;
  \item if $2(k - h) < k$, set $U := L_1 \setminus R_0$, $V := L_2 \setminus R_0$, and pick $R' \subseteq R_0$ of size $2h - k \in \{1, \dots, h - 1\}$.
\end{itemize}
In every case ($k \ge 2$, $0 \le h \le k - 1$), the $k$-element color type $g_1 := R' \sqcup U \sqcup V \in \binom{[r]}{k} \setminus \{L_1, L_2\}$ satisfies $|U| \ge 1$ and $|V| \ge 1$. Place $g_1$ first in the reversed telescoping order~\eqref{eq:rev-telescope}.

Because every transversal $Q \supseteq e, f$ forces $e$ and $f$ to agree on the $h$ shared colors $R_0$, the matrix $T_1^{(L_1, L_2)}$ decomposes as a block-diagonal direct sum over all $h$-vertex sets $R$ colored by $R_0$ (a single block $R = \emptyset$ when $h = 0$):
\[
  T_1^{(L_1, L_2)} = \bigoplus_R T_1^R,
  \qquad
  T_1^R := \sum_{j \text{ of type } g_1} (I_j - p) A_j^R,
\]
where $A_j^R$ acts on rows $X_R$ (type-$L_1$ edges extending $R$) and columns $Y_R$ (type-$L_2$ edges extending $R$), with $N_R := |X_R| + |Y_R|$ satisfying $\sum_R N_R = N \le 2 n^k$.

Fix a block $R$. We verify hypotheses~(S), (W), ($\Delta$), and~($\xi$) of Theorem~\ref{thm:s4} on $T_1^R$ conditional on $\cF_1$:
\begin{itemize}[nosep]
  \item \emph{\textup{(S)} (Signature):} Define $\sigma(e) := e|_U$ for $e \in X_R$ and $\tau(f) := f|_V$ for $f \in Y_R$. For any transversal $Q \supseteq e, f, j$, its $g_1$-edge is $j = R|_{R'} \sqcup \sigma(e) \sqcup \tau(f)$. Since $R|_{R'}$ is fixed inside the $R$-block, distinct labels $j$ contributing to $T_1^R$ correspond bijectively to distinct signature pairs $(\sigma(e), \tau(f))$.
  \item \emph{\textup{(W)} (Label sums):} For any $e \in X_R$ and label $j$ of type $g_1$, $|e \cup j| = k + |V| \ge k + 1$, and each transversal $Q \supseteq e \cup j$ determines $f$ uniquely; hence the row sum of $A_j^R$ at $e$ is at most $\ext_{G(p)}(e \cup j) \le W(G(p))$. Symmetrically, $|f \cup j| = k + |U| \ge k + 1$, so every column sum of $A_j^R$ is at most $\ext_{G(p)}(f \cup j) \le W(G(p))$.
  \item \emph{\textup{($\Delta$)} (Aggregate mass):} By Lemma~\ref{lem:s3-coeff}(ii), $p \sum_{j, f} A_j^R(e, f) \le C\mu$ and $p \sum_{j, e} A_j^R(e, f) \le C\mu$.
  \item \emph{\textup{($\xi$)}:} Conditional on $\cF_1$, the variables $\xi_j := I_j - p$ ($j$ of type $g_1$) are independent, centered, bounded by $1$, with $\E[\xi_j^2] \le p$.
\end{itemize}

Let $W_0 := C_A$ from Lemma~\ref{lem:envelopes} with $A := D + r + 2$, and define the strictly $\cF_1$-measurable good event
\[
  \cG_1 := \Bigl\{\max_{R, j} \max\bigl\{\|A_j^R \1\|_\infty,\, \|(A_j^R)^\top \1\|_\infty\bigr\} \le W_0 \text{ and Lemma~\ref{lem:s3-coeff}(ii) holds with } C\mu\Bigr\}.
\]
(Notice that $\cG_1$ is measurable with respect to $\cF_1$ because each $A_j^R$ uses no edge of type $g_1$; we never condition on $\{W(G(p)) \le W_0\}$ itself, which depends on type-$g_1$ edges.) Since $\{W(G(p)) \le W_0\} \cap \{\text{Lemma~\ref{lem:s3-coeff}(ii)}\} \subseteq \cG_1$, we have $\PP(\cG_1^c) = O(n^{-A})$.

Split $T_1^{(L_1, L_2)} = T^g + T^b$ with $T^g := T_1^{(L_1, L_2)} \1_{\cG_1} = \bigoplus_R T_R^g$ and symmetric dilations $\cH^g = \bigoplus_R \cH_R^g$. Set $q := \lceil (D + 2)\ln n \rceil$. Applying Theorem~\ref{thm:s4} to each block $\cH_R^g$ conditional on $\cF_1$ with $W = W_0$ and $\Delta = C\mu$, and summing via the exact block-diagonal trace identity $\tr((\cH^g)^{2q}) = \sum_R \tr((\cH_R^g)^{2q})$ and linearity of expectation (requiring no independence across distinct $R$-blocks), we obtain
\begin{align*}
  \E\bigl[\opnorm{T^g}^{2q} \mid \cF_1\bigr]
  &\le \E\bigl[\tr((\cH^g)^{2q}) \mid \cF_1\bigr]
  = \sum_R \E\bigl[\tr((\cH_R^g)^{2q}) \mid \cF_1\bigr] \\
  &\le \sum_R 2 N_R W_0^{2q} \bigl(159(C\mu + q + 1)\bigr)^q
  = 2 N W_0^{2q} \bigl(159(C\mu + q + 1)\bigr)^q.
\end{align*}
Taking expectations and $(2q)$-th roots gives, uniformly over all $\chi \in [r]^n$,
\[
  \bigl(\E\bigl[\opnorm{T^g}^{2q}\bigr]\bigr)^{1/(2q)}
  \le (4 n^k)^{1/(2q)} W_0 \sqrt{159(C\mu + q + 1)}
  = O_D(\sqrt{\mu}).
\]
Meanwhile $\E[\opnorm{T^b}] \le n^r \PP(\cG_1^c) = O(n^{-(D+2)})$. Averaging over $\chi$ via Minkowski and Fubini--Markov yields an $O_D(\sqrt{\mu})$ bound for each fixed ordered pair $(L_1, L_2)$, and summing over all $m(m - 1) = O(1)$ ordered pairs via the triangle inequality completes the proof.
\end{proof}

\subsection{Proof of Theorems~\texorpdfstring{\ref{thm:main-s3}}{1.8} and~\texorpdfstring{\ref{thm:main-kn}}{1.1}}\label{subsec:proof-main-kn}

\begin{proof}[Proof of Theorem~\ref{thm:main-s3} (complete host)]
Combine~\eqref{eq:s3-reconstruct} with Propositions~\ref{prop:s3-tge2} and~\ref{prop:s3-teq1}. Summing over the finitely many pairs $(L_1, L_2)$ and dividing by $c_{\mathrm{col}}\mu$ gives $\opnorm{\mu^{-1}\Kraw(G(p)) - P_{E(G(p))}} = O_D(\mu^{-1/2} + n^{-\eta_0/2}) = O_D((\ln n)^{-1/2})$ with probability $1 - O(n^{-D})$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-kn}]
Clearly $G_t$ cannot admit a fractional $K_r^{(k)}$-decomposition for any $1 \le t < \tau_{K_r^{(k)}}$, as $G_t$ has an uncovered edge. Conversely, by Theorem~\ref{thm:localization-kn}, w.h.p.\ $G_{\tau_{K_r^{(k)}}}$ lies inside Window~$0$ and $\min_{e \in E(G_t)} d_{G_t}(e) \ge 1$ for all $t \ge \tau_{K_r^{(k)}}$. By Theorem~\ref{thm:main-s3} and Proposition~\ref{prop:regime1-transfer} union-bounded over the $J + 1 = O(\ln\ln n)$ Regime~1 windows, w.h.p.\ $G_t$ admits a fractional $K_r^{(k)}$-decomposition simultaneously for all $\tau_{K_r^{(k)}} \le t \le \tdense$. By Theorem~\ref{thm:regime2}, w.h.p.\ $G_t$ admits a fractional $K_r^{(k)}$-decomposition simultaneously for all $\tdense \le t \le \binom{n}{k}$.

For the critical-window law at $\mu(p) = c_{k,r}\ln n + \frac{1}{m-1}\ln\ln n + z + o(1)$, we have $p \in (p_-, p_+)$ for all large $n$, so $G(p)$ lies in Window~$0$. On the high-probability event of Proposition~\ref{prop:regime1-transfer} for Window~$0$, $G(p)$ admits a fractional $K_r^{(k)}$-decomposition if and only if $X_0(p) = 0$. By Theorem~\ref{thm:poisson-kn}, $\PP(X_0(p) = 0) \to \exp(-\Lambda_{k,r}(z))$.
\end{proof}

\section{General Host Hypergraphs}\label{sec:dense-hosts}

In this section we prove Theorem~\ref{thm:main-dense} and Corollaries~\ref{cor:dense-codegree} and~\ref{cor:quasirandom-hosts} completely self-containedly. Section~\ref{subsec:seed-constructions} constructs balanced spectral seeds for both dense minimum-codegree hosts (adapting the sampling and single-edge-deletion argument of Tran~\cite{Tran2026}) and constant-density quasirandom hosts (via Corollary~\ref{cor:cor-c-prime} at $p = 1$). Sections~\ref{subsec:dense-window}--\ref{subsec:dense-assembly} then prove Theorem~\ref{thm:main-dense} for an arbitrary nonempty $n$-vertex $k$-graph $H$ admitting a $(\sigma, R, \kappa)$-balanced spectral seed $\phi$.

\subsection{Balanced spectral seeds for dense and quasirandom hosts}\label{subsec:seed-constructions}

We first prove Corollary~\ref{cor:dense-codegree} by showing that every dense host above $\delta^*_{k,r}$ admits a balanced spectral seed, following the sampling and edge-deletion strategy of Tran~\cite[Section~4]{Tran2026}.

\begin{lemma}[Dense subhypergraph sampling]\label{lem:dense-sampling}
Fix integers $r > k \ge 2$ and $\varepsilon > 0$. For all sufficiently large fixed integers $\ell$, and then all sufficiently large $n$, the following holds uniformly in $0 \le d \le 1 - \varepsilon$. If $H$ is an $n$-vertex $k$-graph with $\delta_{k-1}(H) \ge (d + \varepsilon)n$ and $S$ is a uniformly random $\ell$-subset of $V(H)$ containing any prescribed set $T_0$ of at most $r$ vertices, then $\delta_{k-1}(H[S]) \ge (d + \varepsilon/2)\ell$ with probability at least $1 - \eta_\ell$, where $\eta_\ell := \ell^{k-1} e^{-\varepsilon^2 \ell / 8}$. In particular, $\eta_\ell \le \bigl(2\binom{\ell}{k}\bigr)^{-1}$ for sufficiently large $\ell$.
\end{lemma}

\begin{proof}
Place the vertices of $T_0$ first and sample the remaining vertices without replacement into labeled positions. Fix any $k - 1$ positions and condition on the vertex set $T$ realized in those positions; together with $T_0$, this fixes a set $U$ of size at most $r + k - 1$. The remaining $\ell - |U|$ sampled vertices form a uniform subset of $V(H) \setminus U$. The $(k - 1)$-set $T$ has at least $(d + \varepsilon)n - |U|$ neighbors outside $U$, so the number $X$ of those neighbors in the remaining sample is hypergeometric with mean at least $(d + \varepsilon)\ell - 2|U| \ge (d + 3\varepsilon/4)\ell$ once $\ell \ge 8(r + k - 1)/\varepsilon$. Since $d_{H[S]}(T) \ge X$, Hoeffding's inequality for sampling without replacement~\cite[Theorems~2 and~4]{Hoeffding1963} gives $\PP(d_{H[S]}(T) < (d + \varepsilon/2)\ell \mid U) \le e^{-\varepsilon^2 \ell / 8}$. Union-bounding over the at most $\binom{\ell}{k-1}$ choices of positions yields the bound.
\end{proof}

For a $k$-graph $J$, write $B_J \in \{0,1\}^{E(J) \times \cK_r(J)}$ for its edge--clique incidence matrix, $\mathbf{e}_e \in \R^{E(J)}$ and $\mathbf{e}_Q \in \R^{\cK_r(J)}$ for standard basis vectors, and $A_\psi := B_J \diag(\psi) B_J^\top$.

\begin{lemma}[Local edge-deletion seed]\label{lem:deletion-seed}
Let $J$ be a nonempty $k$-graph on at most $\ell$ vertices such that $J$ and every $J - e$ ($e \in E(J)$) admit fractional $K_r^{(k)}$-decompositions. If $0 \le \eta \le \bigl(2\binom{\ell}{k}\bigr)^{-1}$ and target edge loads satisfy $a_e \in [1 - \eta, 1]$ for all $e \in E(J)$, then there exists $\psi : \cK_r(J) \to \R_{>0}$ with $B_J \psi = a$,
\[
  \Bigl(2\binom{r}{k}\binom{\ell}{r}\Bigr)^{-1} \le \psi(Q) \le 1 \qquad \forall Q \in \cK_r(J),
\]
and $A_\psi \succeq \kappa_\ell I$, where $\kappa_\ell := \bigl(2\binom{r}{k}\binom{\ell}{k}\binom{\ell}{r}^2\bigr)^{-1}$.
\end{lemma}

\begin{proof}
For each $e \in E(J)$, choose a fractional $K_r^{(k)}$-decomposition $\beta_e$ of $J - e$ and extend it by zero to $\cK_r(J)$, so $B_J \beta_e = \1 - \mathbf{e}_e$ and $\beta_e \in [0, 1]^{\cK_r(J)}$. For each $Q \in \cK_r(J)$, the vector $\frac{1}{m}\bigl(\mathbf{e}_Q + \sum_{e \in E(Q)} \beta_e\bigr)$ is a fractional $K_r^{(k)}$-decomposition of $J$. Averaging over all $Q \in \cK_r(J)$ yields a fractional decomposition $\alpha$ of $J$ with $\bigl(m\binom{\ell}{r}\bigr)^{-1} \le \alpha(Q) \le 1$ for every $Q \in \cK_r(J)$.

Set $\lambda_e := 1 - a_e \in [0, \eta]$ and $\Lambda_a := \sum_{e \in E(J)} \lambda_e \le \binom{\ell}{k}\eta \le 1/2$, and define
\[
  \psi := (1 - \Lambda_a)\alpha + \sum_{e \in E(J)} \lambda_e \beta_e.
\]
Then $B_J \psi = (1 - \Lambda_a)\1 + \sum_e \lambda_e(\1 - \mathbf{e}_e) = a$, $\psi \le \1$, and $\psi \ge \alpha / 2$, proving the weight bounds. Moreover, for every $e \in E(J)$, the vector $\alpha - \beta_e \in [-1, 1]^{\cK_r(J)}$ satisfies $B_J(\alpha - \beta_e) = \mathbf{e}_e$ and $\|\alpha - \beta_e\|_2^2 \le |\cK_r(J)| \le \binom{\ell}{r}$. Hence for any $x \in \R^{E(J)}$, Cauchy--Schwarz gives $x_e^2 = \langle \alpha - \beta_e, B_J^\top x \rangle^2 \le \binom{\ell}{r} \|B_J^\top x\|_2^2$. Summing over at most $\binom{\ell}{k}$ edges yields $B_J B_J^\top \succeq \bigl(\binom{\ell}{k}\binom{\ell}{r}\bigr)^{-1} I$, and the lower bound on $\psi(Q)$ gives $A_\psi \succeq \kappa_\ell I$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:dense-codegree} (given Theorem~\ref{thm:main-dense})]
Write $d := \delta^*_{k,r}$ (assuming $d + \varepsilon < 1$, otherwise there is no such host). Choose a fixed integer $\ell \ge r$ large enough that Lemma~\ref{lem:dense-sampling} holds with $\eta := \eta_\ell \le \bigl(2\binom{\ell}{k}\bigr)^{-1}$, that $\varepsilon \ell / 4 \ge 1$, and that every $\ell$-vertex $k$-graph of minimum codegree at least $(d + \varepsilon/4)\ell$ admits a fractional $K_r^{(k)}$-decomposition. Let $\cS$ be the family of $\ell$-sets $S \subseteq V(H)$ with $\delta_{k-1}(H[S]) \ge (d + \varepsilon/2)\ell$. For every $S \in \cS$, deleting one edge from $J := H[S]$ lowers codegrees by at most $1 \le \varepsilon\ell/4$, so both $J$ and every $J - e$ admit fractional $K_r^{(k)}$-decompositions, and Lemma~\ref{lem:deletion-seed} applies.

Put $M := \binom{n-k}{\ell-k}$, and let $M_e := |\{S \in \cS : e \subseteq S\}|$ for $e \in E(H)$. By Lemma~\ref{lem:dense-sampling} with $T_0 = e$, $(1 - \eta)M \le M_e \le M$, so $a_e := (1 - \eta)M / M_e \in [1 - \eta, 1]$. For each $S \in \cS$, apply Lemma~\ref{lem:deletion-seed} to $H[S]$ with target vector $(a_e)_{e \in E(H[S])}$ to obtain $\psi_S$, extend $\psi_S$ by zero to $\cK_r(H)$, and define
\[
  \phi(Q) := \frac{1}{(1 - \eta)M} \sum_{S \in \cS} \psi_S(Q) \qquad (Q \in \cK_r(H)).
\]
Every edge $e \in E(H)$ has load $\sum_{Q \ni e} \phi(Q) = M_e a_e / ((1 - \eta)M) = 1$. By Lemma~\ref{lem:dense-sampling} with $T_0 = Q$, each $Q \in \cK_r(H)$ lies in between $(1 - \eta)\binom{n-r}{\ell-r}$ and $\binom{n-r}{\ell-r}$ sets $S \in \cS$; using $\binom{n-r}{\ell-r}/\binom{n-k}{\ell-k} = \binom{\ell-k}{r-k}/\binom{n-k}{r-k}$ gives
\[
  \frac{1}{2\binom{\ell}{k}\binom{n-k}{r-k}} \le \phi(Q) \le \frac{2\binom{\ell-k}{r-k}}{\binom{n-k}{r-k}}
\]
for all $Q \in \cK_r(H)$. Finally, writing $\Pi_S$ for the diagonal projection onto $E(H[S])$,
\[
  A_\phi \succeq \frac{\kappa_\ell}{(1 - \eta)M} \sum_{S \in \cS} \Pi_S
  = \kappa_\ell \diag\Bigl(\frac{M_e}{(1 - \eta)M}\Bigr) \succeq \kappa_\ell I.
\]
Thus $\phi$ is a $(\sigma, R, \kappa)$-balanced spectral seed, and Theorem~\ref{thm:main-dense} applies.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:quasirandom-hosts} (given Theorem~\ref{thm:main-dense})]
Assign uniform reference weights $w_Q := \mu(q)^{-1} = \bigl(q^{m-1}\binom{n-k}{r-k}\bigr)^{-1}$ to all $Q \in \cK_r(H)$ on a nonempty $(q, \varepsilon_0)$-clique-quasirandom $k$-graph $H$. Set $s := B w$, $K := B D_w B^\top - D_s = \mu(q)^{-1}\Kraw(H)$, $P := q^{-1}(\Aunif^{\mathrm{off}})|_{E(H)}$, and $\cE := K - P$. By $(q, \varepsilon_0)$-clique-quasirandomness, every $e \in E(H)$ has load $s_e = D_H(e)/\mu(q) \in [1 - \varepsilon_0, 1 + \varepsilon_0]$ (so $\|\1 - s\|_\infty \le \varepsilon_0$), and $\opnorm{\cE} \le \varepsilon_0$. For distinct $e, f \in E(H)$, $0 \le P_{ef} \le C_0(k, r, q) / n^{k - |e \cap f|}$. By Lemma~\ref{lem:johnson-gap}, $P \succeq -O(1/(qn)) I = -o(1) I$, so once $\varepsilon_0 \le 1/8$ and $n$ is large,
\[
  B D_w B^\top = D_s + P + \cE \succeq (1 - 2\varepsilon_0 - o(1)) I \succeq \tfrac{1}{2} I.
\]

At ambient density $p = 1$, hypotheses~(H1) and~(H4) of Theorem~\ref{thm:thmc} hold deterministically for every $k$-uniform hypergraph on $[n]$ with constant $C_0 = 1$ and error $\gamma = 0$ (since $|\starop_{E(H)}(R)| \le n^{k-|R|}$ and $e_S(U, V) \le |U||V|$). Thus $(E(H), \cK_r(H), w)$ satisfies~(H0)--(H4) of Theorem~\ref{thm:thmc} at $p = 1$ with $\lambda_0 = 1/2$, $C_0 = C_0(k, r, q) \ge 2$, and error $\gamma = \varepsilon_0$. Choosing $\varepsilon_0 = \varepsilon_0(k, r, q) := \min\{1/8,\, \gamma_0,\, \ccoer / 2\} > 0$, Corollary~\ref{cor:cor-c-prime} produces a fractional $K_r^{(k)}$-decomposition $\phi$ of $H$ satisfying $\frac{1}{2} w_Q \le \phi(Q) \le \frac{3}{2} w_Q$ for every $Q \in \cK_r(H)$. By termwise positive semidefinite comparison, $A_\phi = B D_\phi B^\top \succeq \frac{1}{2} B D_w B^\top \succeq \frac{1}{4} I$. Hence $\phi$ is a $(\sigma, R, 1/4)$-balanced spectral seed, and Theorem~\ref{thm:main-dense} applies. Finally, for $H = G^{(k)}(n, q)$ at any fixed $q \in (0, 1]$, applying Theorem~\ref{thm:regime2}~\textup{(E1)}--\textup{(E2)} at $p = q$ (with tolerance $\min\{\eta, \varepsilon_0\}$) shows that $H$ is nonempty and $(q, \varepsilon_0)$-clique-quasirandom with probability $1 - o(1)$.
\end{proof}

\subsection{Heterogeneous window, localization, and Poisson law}\label{subsec:dense-window}

For the remainder of Section~\ref{sec:dense-hosts}, fix integers $r > k \ge 2$, constants $\sigma, R, \kappa > 0$, and a nonempty $n$-vertex $k$-graph $H$ admitting a $(\sigma, R, \kappa)$-balanced spectral seed $\phi$. Note that because $\Gamma_\phi$ has zero diagonal, $\tr(\Gamma_\phi) = 0$ implies $\lambda_{\min}(\Gamma_\phi) \le 0$, so $A_\phi = I + \Gamma_\phi \succeq \kappa I$ forces $\kappa \le 1$.

Properties~(1)--(2) of Definition~\ref{def:spectral-seed} yield uniform two-sided host clique-degree bounds
\[
  c_{\min} n^{r-k} \le D_{\min} \le D_H(e) \le D_{\max} \le c_{\max} n^{r-k} \qquad \forall e \in E(H),
\]
where $c_{\min} := 1/R > 0$ and $c_{\max} := \min\{1/\sigma,\, 1/(r-k)!\}$. Since $H$ is nonempty and every clique $Q \ni e$ contains $\binom{r}{k}$ edges, each $e \in E(H)$ forces at least $D_{\min} \ge c_{\min} n^{r-k}$ cliques, and counting edges within those cliques gives $|E(H)| \in [c_E n^k, \binom{n}{k}]$ with $c_E = c_E(k, r, R) > 0$.

Couple $\{H_t\}_{t=0}^{|E(H)|}$ and $H(p)$ via i.i.d.\ arrival times $U_e \sim \Unif[0,1]$ ($e \in E(H)$). Write $d_p(e)$ for the punctured $K_r^{(k)}$-degree of $e$ in $H(p)$, $\nu_e(p) := \E[d_p(e)] = D_H(e) p^{m-1}$, and $\Lambda_H(p) := \sum_{e \in E(H)} p e^{-\nu_e(p)}$.

Put $p_{\mathrm{peak}} := (c_{\min} n^{r-k})^{-1/(m-1)}$. For $p \ge p_{\mathrm{peak}}$, every summand $p e^{-D_H(e) p^{m-1}}$ has strictly negative derivative (since $(m - 1) D_H(e) p^{m-1} \ge m - 1 \ge 2 > 1$), while $\Lambda_H(p_{\mathrm{peak}}) = \Theta(n^{c_{k,r}}) \to \infty$ and $\Lambda_H(1) \to 0$. Setting $\tilde{\omega}_n := \ln\ln\ln n$, there are unique $p_-(H) < p^*(H) < p_+(H)$ in $(p_{\mathrm{peak}}, 1)$ solving
\[
  \Lambda_H(p_-) = e^{\tilde{\omega}_n}, \qquad \Lambda_H(p^*) = 1, \qquad \Lambda_H(p_+) = e^{-\tilde{\omega}_n}.
\]

\begin{lemma}[Scale and bottleneck bounds]\label{lem:dense-scale}
For all sufficiently large $n$, writing $\nu_{\min}(p) := D_{\min} p^{m-1}$ and $\nu_{\max}(p) := D_{\max} p^{m-1} \le (c_{\max}/c_{\min})\nu_{\min}(p)$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
  \item $\frac{c_{\min}}{c_{\max}} c_{k,r}\ln n - O(\ln\ln n) \le \nu_{\min}(p^*) \le c_{k,r}\ln n + O(\ln\ln n)$, and
  \[
    p^*(H) \asymp_{k,r,\sigma,R} \Bigl(\frac{\ln n}{n^{r-k}}\Bigr)^{1/(m-1)};
  \]
  \item $p_+^{m-1} - p_-^{m-1} \in \bigl[\frac{2\tilde{\omega}_n}{c_{\max} n^{r-k}},\, \frac{4\tilde{\omega}_n}{c_{\min} n^{r-k}}\bigr]$, so $\nu_e(p_+) - \nu_e(p_-) = \Theta(\tilde{\omega}_n)$ uniformly in $e$ and $p_+/p_- = 1 + O(\tilde{\omega}_n/\ln n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), $|E(H)| p^* e^{-(c_{\max}/c_{\min})\nu_{\min}(p^*)} \le 1 = \Lambda_H(p^*) \le |E(H)| p^* e^{-\nu_{\min}(p^*)}$; taking logarithms and substituting $p^* = (\nu_{\min}(p^*)/D_{\min})^{1/(m-1)}$ gives $\ln(|E(H)| p^*) = c_{k,r}\ln n + \frac{1}{m-1}\ln\ln n + O(1)$, proving~(i). For~(ii), put $g(s) := \ln \Lambda_H(s^{1/(m-1)})$ for $s = p^{m-1} \ge p_-^{m-1}$. Then
\[
  g'(s) = \frac{1}{(m - 1)s} - \frac{\sum_{e \in E(H)} D_H(e) e^{-D_H(e) s}}{\sum_{e \in E(H)} e^{-D_H(e) s}}
  \in \bigl[-c_{\max} n^{r-k},\; -\tfrac{1}{2} c_{\min} n^{r-k}\bigr]
\]
for large $n$, since $\frac{1}{(m-1)s} = O(n^{r-k}/\ln n)$. Since $g(p_-^{m-1}) - g(p_+^{m-1}) = 2\tilde{\omega}_n$, the mean value theorem yields~(ii).
\end{proof}

Fix a large constant $C_* = C_*(k, r, \sigma, R, \kappa)$ (chosen in Theorem~\ref{thm:dense-supercritical} below) and put $p_* := C_* (\ln n / n^{r-k})^{1/(m-1)}$. Let $X_0(p)$ count uncovered present edges in $H(p)$.

\begin{theorem}[Heterogeneous localization, persistence, and Poisson limit]\label{thm:dense-loc}
With probability $1 - o(1)$:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
  \item every nonempty $H(p)$ with $p \le p_-$ has $X_0(p) \ge 1$, while $X_0(p_+) = 0$;
  \item no edge arriving at any time $u \in (p_-, 1]$ is uncovered at arrival; consequently $\tau_{K_r^{(k)}}(H)$ occurs at a label time in $(p_-, p_+)$ and coverage persists for all $t \ge \tau_{K_r^{(k)}}(H)$;
  \item if $p = p(n) \in [p_{\mathrm{peak}}, 1]$ satisfies $\Lambda_H(p) \to \Lambda_0 \in (0, \infty)$, then $X_0(p) \xrightarrow{d} \Pois(\Lambda_0)$ and $\PP(\tau_{K_r^{(k)}}(H) \le \lfloor p |E(H)| \rfloor) \to e^{-\Lambda_0}$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Harris--FKG and Janson (bounding overlap sums by host monotonicity $H \subseteq K_n^{(k)}$), $q_e(p) := \PP(d_p(e) = 0) = (1 + o(1)) e^{-\nu_e(p)}$ uniformly over $e \in E(H)$ and $p \in (0, p_*]$. Immediately $\E[X_0(p_+)] = (1 + o(1)) e^{-\tilde{\omega}_n} \to 0$. For~(ii), on $(p_-, p_*]$ substituting $x = D_H(e) u^{m-1}$ gives
\[
  \sum_{e \in E(H)} \int_{p_-}^{p_*} e^{-D_H(e) u^{m-1}}\,du
  \le \sum_{e \in E(H)} \frac{p_- e^{-\nu_e(p_-)}}{(m - 1)\nu_e(p_-)}
  \le \frac{\Lambda_H(p_-)}{(m - 1)\nu_{\min}(p_-)} = O\Bigl(\frac{e^{\tilde{\omega}_n}}{\ln n}\Bigr) = o(1),
\]
while $u > p_*$ contributes at most $|E(H)| q_e(p_*) \le n^{-k}$ for large $C_*$.

For the lower bound in~(i), put $p_0 := (\ln n)/|E(H)|$. W.h.p.\ the first arriving edge $e_0$ arrives at some time $s \le p_0$. Conditional on $(e_0, s)$, the remaining edges $f \in E(H) \setminus \{e_0\}$ have independent arrival times distributed as $\Unif[s, 1]$, so $\PP(U_f \le p_0 \mid U_f > s) = \frac{p_0 - s}{1 - s} \le p_0$. Hence the conditional probability that $e_0$ lies in any copy of $K_r^{(k)}$ in $H(p_0)$ is at most $D_H(e_0) p_0^{m-1} \le D_{\max} p_0^{m-1} = o(1)$, preventing coverage on $(0, p_0]$.

For any $0 < a_1 \le b_1 \le p_-$, let $Z(a_1, b_1)$ count $e \in E(H)$ with $U_e \le a_1$ and $d_{b_1}(e) = 0$, so $\E[Z(a_1, b_1)] = (1 + o(1))\frac{a_1}{b_1}\Lambda_H(b_1)$. By restricted-completion Janson (combining same-root and cross-root overlaps via $H \subseteq K_n^{(k)}$ as in Theorem~\ref{thm:poisson-kn}), $\PP(e, f \in Z(a_1, b_1)) \le (1 + O(n^{-\epsbal + o(1)} + n^{-(1-a)}(\ln n)^2)) \PP(e \in Z)\PP(f \in Z)$ uniformly over distinct $e, f \in E(H)$, so Chebyshev yields $\PP(Z(a_1, b_1) = 0) \le (\E[Z(a_1, b_1)])^{-1} + O(n^{-\epsbal + o(1)})$. Cover $[p_0, p_-]$ by doubling intervals $[a_i, 2a_i]$ ($a_i := 2^i p_0$, $0 \le i \le M$) stopping at the largest $M$ with $2a_M \le p_- / 2$, followed by the final interval $[2a_M, p_-]$ (so $2a_M \in (p_-/4, p_-/2]$):
\begin{itemize}[nosep]
  \item for $2a_i \le p_{\mathrm{peak}}$: $\nu_e(2a_i) \le c_{\max}/c_{\min} = O(1)$, so $\E[Z(a_i, 2a_i)] = \Omega(2^i \ln n)$, summing reciprocals to $O(1/\ln n)$;
  \item for $2a_i \in (p_{\mathrm{peak}}, p_-/2]$: $\theta_i := (2a_i / p_-)^{m-1} \le 1/4$, which yields $a_i e^{-\nu_e(2a_i)} \ge \frac{2a_i}{2p_-} e^{\frac{3}{4}\nu_{\min}(p_-)} p_- e^{-\nu_e(p_-)}$ and hence $\E[Z(a_i, 2a_i)] = n^{\Omega(1)}$ across $O(\ln\ln n)$ intervals;
  \item for $[2a_M, p_-]$: $\E[Z(2a_M, p_-)] = \bigl(\frac{2a_M}{p_-} + o(1)\bigr) e^{\tilde{\omega}_n} \ge (\frac{1}{4} + o(1)) e^{\tilde{\omega}_n} \to \infty$.
\end{itemize}
Union-bounding over all intervals leaves no uncovered gap in $[p_0, p_-]$ and proves~(i).

For~(iii), unlike in $K_n^{(k)}$, a heterogeneous host may concentrate $\Theta(1)$ of $\Lambda_H(p)$ on edges incident to a single vertex, so vertex-overlapping $t$-tuples cannot be discarded by vertex counts alone. Instead, we show asymptotic factorization on \emph{every} $K_r^{(k)}$-free $t$-tuple of distinct edges:
\begin{itemize}[nosep]
  \item \emph{Tuples containing a copy of $K_r^{(k)}$:} Their contribution to $\E[(X_0(p))_t]$ is $0$, while their idealized weight $\sum p^t \prod_{i=1}^t e^{-\nu_{e_i}(p)}$ is at most $O_t(\Lambda_H(p)^{t-m}) \sum_{Q \in \cK_r(H)} p^m \prod_{e \in Q} e^{-\nu_e(p)} \le O_t(\Lambda_H(p)^{t-m+1}) \nu_{\max}(p) e^{-(m-1)\nu_{\min}(p)} = n^{-\Omega(1)} = o(1)$.
  \item \emph{$K_r^{(k)}$-free $t$-tuples $(e_1, \dots, e_t)$:} Put $U := \bigcup_{i=1}^t e_i$ and condition on $e_1, \dots, e_t \in H(p)$. Retaining only $Q \ni e_i$ with $Q \cap U = e_i$, the total Janson overlap sum across same-root and cross-root pairs is bounded by $O_t\bigl(n^{-\epsbal + o(1)} + n^{-(1-a)}(\ln n)^2\bigr) = o(1)$ (by $H \subseteq K_n^{(k)}$ and the calculation in Theorem~\ref{thm:poisson-kn}), giving conditional upper bound $(1 + o(1))\prod_{i=1}^t e^{-\nu_{e_i}(p)}$. For the lower bound, any clique $Q \in \cK_r(H)$ meeting $\{e_1, \dots, e_t\}$ contains $j \in [1, m - 1]$ of these edges (since $\{e_1, \dots, e_t\}$ is $K_r^{(k)}$-free) and spans $s = |Q \cap U| \ge k$ vertices: $j = 1, s = k$ contributes $\sum_{i=1}^t \nu_{e_i}(p) + o(1)$; $j = 1, s > k$ contributes $O_t((\ln n)/n) = o(1)$; and $j \ge 2$ contributes $O_t(n^{-\beta_s + o(1)}) = o(1)$ for $s < r$ and $O_t(p) = o(1)$ for $s = r$. Harris--FKG yields conditional lower bound $(1 - o(1))\prod_{i=1}^t e^{-\nu_{e_i}(p)}$.
\end{itemize}
Thus $\E[(X_0(p))_t] = (1 + o(1))\Lambda_H(p)^t \to \Lambda_0^t$ for every fixed $t \ge 1$, giving $X_0(p) \xrightarrow{d} \Pois(\Lambda_0)$. Finally, for fixed $\eta > 0$, solving $\Lambda_H(p_\pm(\eta)) = e^{\mp \eta}\Lambda_H(p)$ yields $|p_\pm(\eta) - p|\,|E(H)| = \Theta(\eta p n^k / \ln n) \gg \sqrt{p n^k}$, so Chernoff sandwiches $\lfloor p|E(H)| \rfloor$ between $|E(H(p_-(\eta)))|$ and $|E(H(p_+(\eta)))|$; letting $\eta \downarrow 0$ yields $\PP(\tau_{K_r^{(k)}}(H) \le \lfloor p|E(H)| \rfloor) \to e^{-\Lambda_0}$.
\end{proof}

\subsection{Heterogeneous two-stage peeling}\label{subsec:dense-peels}

Partition $[p_-, p_*]$ into $O((\ln n)^{1/4})$ deterministic slabs $[l, h]$ with $h / l \le 1 + \delta_{\mathrm{slab}}$, where $\delta_{\mathrm{slab}} := (\ln n)^{-1/4}$. By host monotonicity $H \subseteq K_n^{(k)}$ and Lemma~\ref{lem:envelopes} (with $\binom{n-k}{r-k}(h^{m-1} - l^{m-1}) = O((\ln n)^{3/4})$), for any $D > 0$ there exist $C_D, K_1$ such that with probability $1 - O(n^{-D})$, simultaneously over all slabs $[l, h]$:
\begin{equation}\label{eq:dense-envelopes}
  W(H(p_*)) \le C_D,
  \qquad
  \max_{e \in E(H)} d_{p_*}(e) \le C_D \ln n,
  \qquad
  \max_{[l, h],\, e \in E(H)} \bigl(d_h(e) - d_l(e)\bigr) \le \frac{K_1 \ln n}{\ln\ln n}.
\end{equation}

Choose $\alpha_0 = \alpha_0(k, r, \sigma, R) \in (0, 1/2)$ so that $(1 - I(\alpha_0))\frac{c_{\max}}{c_{\min}} < \frac{1}{2} I(\alpha_0)$, and define the slab light set $\cL_{[l, h]} := \{e \in E(H(h)) : d_l(e) \le \alpha_0 \nu_e(l)\}$.

\begin{theorem}[Bottleneck-proof Stage~1 and 1-clique peel]\label{thm:dense-stage1}
With probability $1 - n^{-\Omega(1)}$, simultaneously over all slabs $[l, h] \subseteq [p_-, p_*]$, no two distinct edges of $\cL_{[l, h]}$ are connected by a union of at most four cliques in $H(h)$. Consequently, for every covered $H(p)$ ($p \in [l, h]$), selecting one clique $Q_e \in \cK_r(H(p))$ for each $e \in L(H(p)) := \{e \in E(H(p)) : d_{H(p)}(e) \le \alpha_0 \nu_e(l)\}$, assigning weight $1$ to $Q_e$, and deleting $D := \bigcup_{e \in L(H(p))} E(Q_e)$ leaves pairwise edge-disjoint cliques $\{Q_e\}$, exact residual demands $b_e \equiv 1$ on $E_1 := E(H(p)) \setminus D$, clique loss at most $m C_D = O(1)$ per $e \in E_1$, and rescaled seed loads $s_e^{(0)}(\cQ_1) := \sum_{Q \in \cQ_1, Q \ni e} \phi(Q) p^{1-m} \in [s_{\min}, S_{\max}]$ with $s_{\min} := \frac{\sigma \alpha_0}{2 R} > 0$ and $S_{\max} = O(1)$.
\end{theorem}

\begin{proof}
Fix a slab $[l, h]$ and an isomorphism type $F$ of a connected union of at most $4$ cliques with two distinguished distinct edges $e_1^{\mathrm{root}}, e_2^{\mathrm{root}}$. Fix an embedding $\psi : F \hookrightarrow H$ with $e_i = \psi(e_i^{\mathrm{root}})$, condition on $E(\psi(F)) \subseteq H(h)$, and let $X_i$ count punctured $H(l)$-completions of $e_i$ avoiding $V(\psi(F)) \setminus e_i$. Both edges share the same relative cutoff $\alpha_0$, so $\{X_1 \le \alpha_0 \nu_{e_1}(l),\; X_2 \le \alpha_0 \nu_{e_2}(l)\}$ implies $X_1 + X_2 \le \alpha_0(\nu_{e_1}(l) + \nu_{e_2}(l))$. Thinned Janson with the single parameter $\theta := \ln(1/\alpha_0)$ yields conditional probability at most $\exp(-I(\alpha_0)(\nu_{e_1}(l) + \nu_{e_2}(l)) + o(1))$.

Fixing $e_1 \in E(H)$ first and growing $\psi(F)$ clique by clique gives $\sum_{\psi : \psi(e_1^{\mathrm{root}}) = e_1} h^{|E(F)| - 1} = O((\ln n)^4)$ uniformly in $e_1$. To prevent bottleneck edges ($D_H(e) \approx D_{\min}$) from inflating the sum over $e_1$, write for every $e_1 \in E(H)$:
\[
  h e^{-I(\alpha_0)\nu_{e_1}(l)}
  \le \frac{h}{p_-} e^{(1 - I(\alpha_0))\nu_{\max}(p_-)} \cdot p_- e^{-\nu_{e_1}(p_-)},
\]
and sum over $e_1$ using $\sum_{e_1} p_- e^{-\nu_{e_1}(p_-)} = \Lambda_H(p_-) = e^{\tilde{\omega}_n}$ directly, while bounding $e^{-I(\alpha_0)\nu_{e_2}(l)} \le e^{-I(\alpha_0)\nu_{\min}(p_-)}$. The expected number of bad embeddings in $[l, h]$ is thus at most
\begin{align*}
  O\bigl((\ln n)^4\bigr) e^{\tilde{\omega}_n} &\exp\bigl((1 - I(\alpha_0))\nu_{\max}(p_-) - I(\alpha_0)\nu_{\min}(p_-)\bigr) \\
  &\le O\bigl((\ln n)^4 e^{\tilde{\omega}_n}\bigr) e^{-\frac{1}{2} I(\alpha_0) \nu_{\min}(p_-)} = n^{-\Omega(1)},
\end{align*}
by the choice of $\alpha_0$ and Lemma~\ref{lem:dense-scale}(i). Summing over finitely many types $F$ and $O((\ln n)^{1/4})$ slabs proves the isolation property. The 1-clique peel consequences follow verbatim as in Theorem~\ref{thm:stage1}.
\end{proof}

Next, define the raw punctured seed-weighted load
\[
  S_q(e) := \sum_{\substack{Q \in \cK_r(H) : Q \ni e \\ E(Q)\setminus\{e\} \subseteq E(H(q))}} \phi(Q) q^{1-m}
\]
(which has mean $1$ for every $e \in E(H)$), and set $\delta_n := (\ln\ln n)^{-1/2}$. Call $g \in E(H)$ \emph{low} if $S_l(g) < 1 - \delta_n/2$ and \emph{high} if $S_h(g) > 1 + \delta_n/2$. On~\eqref{eq:dense-envelopes} and Theorem~\ref{thm:dense-stage1}, for every $p \in [l, h]$ and $e \in E_1$:
\[
  (1 - O(\delta_{\mathrm{slab}})) S_l(e) - O\Bigl(\frac{1}{\ln n}\Bigr)
  \le s_e^{(0)}(\cQ_1)
  \le (1 + O(\delta_{\mathrm{slab}})) S_h(e),
\]
so every edge $g \in \cB(p) := \{e \in E_1 : |s_e^{(0)}(\cQ_1) - 1| > \delta_n\}$ is either low or high for all large $n$. We now establish the weighted analogue of Theorem~\ref{thm:general-s2}, achieving the same $O(\ln\ln n)$ bad-neighborhood bound and $O(\ln\ln n / \ln n)$ residual error.

\begin{theorem}[Weighted \textup{S2} and weighted second peel]\label{thm:dense-s2}
For any prescribed $D > 0$, there exists $K = K(k, r, \sigma, R, C_*, D) > 0$ such that with probability $1 - O(n^{-D})$, simultaneously over all slabs $[l, h] \subseteq [p_-, p_*]$ and all $e \in E(H)$, at most $K \ln\ln n$ punctured $H(h)$-cliques $Q \in \cK_r(H)$ containing $e$ (meaning $E(Q) \setminus \{e\} \subseteq E(H(h))$) contain a side edge $g \in E(Q) \setminus \{e\}$ that is either low or high. Consequently, for every covered $H(p)$ ($p \in [l, h]$), the weighted version of Lemma~\ref{lem:second-peel} (with $L_{ef}^{(w)} := \sum_{Q \in \cQ_1 : e,f \in Q} w_Q^{(0)}$ and $w_Q^{(0)} := \phi(Q) p^{1-m}$) covers $\cB(p)$ exactly and leaves a second core $(E_2, \cQ_2)$ on which every $e \in E_2$ loses at most $O(\ln\ln n)$ cliques across both peels and satisfies
\[
  b_e^{(2)} = 1 - O\Bigl(\frac{\ln\ln n}{\ln n}\Bigr),
  \qquad
  s_e^{(2)} := \sum_{Q \in \cQ_2,\, Q \ni e} w_Q^{(0)} = 1 \pm 2\delta_n.
\]
\end{theorem}

\begin{proof}
Fix a slab $[l, h] \subseteq [p_-, p_*]$ and work on~\eqref{eq:dense-envelopes}. Because $\sigma n^{-(r-k)} \le \phi(Q) \le R n^{-(r-k)}$ and $l^{m-1} \asymp h^{m-1} \asymp (\ln n)/n^{r-k}$, there exist constants $0 < c' \le C'$ depending only on $(k, r, \sigma, R, C_*)$ such that every $Q \in \cK_r(H)$ has
\[
  \frac{c'}{\ln n} \le a_Q := \phi(Q) l^{1-m} \le \frac{C'}{\ln n},
  \qquad
  \frac{c'}{\ln n} \le b_Q := \phi(Q) h^{1-m} \le \frac{C'}{\ln n}.
\]
Set $t := \lceil A \ln\ln n \rceil$ with $A := \lceil 144 C'(D + k + 3) \rceil$ and $K := 2(r - k) C_D (A + 1)$.

If some $e \in E(H)$ lies in more than $2(r - k) C_D t$ punctured $H(h)$-cliques containing a low or high side edge, greedy outside-disjoint extraction (Step~1 of Theorem~\ref{thm:general-s2}) produces an unordered $t$-tuple $\{(Q_1, g_1), \dots, (Q_t, g_t)\}$ of punctured $H(h)$-cliques on $e$ with pairwise disjoint outside sets $Q_i \setminus e$ and $g_i \in E(Q_i) \setminus \{e\}$ either all low or all high. By host monotonicity $H \subseteq K_n^{(k)}$, the total expected configuration weight $\mathcal{N}_t$ is bounded by $n^k \exp(O((\ln\ln n)^2))$ as in~\eqref{eq:s2-config}.

Fix $e$ and $\{(Q_i, g_i)\}_{i=1}^t$, put $V_0 := e \cup \bigcup_{i=1}^t Q_i$ ($|V_0| = O(\ln\ln n)$), and delete all edges inside $V_0$ to form $H(q)^{\mathrm{out}} := H(q) \setminus \binom{V_0}{k}$ ($q \in \{l, h\}$), which is independent of $\cE_0 := \{\bigcup_{i=1}^t (E(Q_i) \setminus \{e\}) \subseteq E(H(h))\}$. Let $\cF := \{(i, Q) : i \in [t],\; Q \in \cK_r(H),\; Q \cap V_0 = g_i\}$, and define the external weighted sums
\[
  X := \sum_{(i, Q) \in \cF} a_Q \1_{E(Q)\setminus\{g_i\} \subseteq E(H(l)^{\mathrm{out}})},
  \qquad
  Y := \sum_{(i, Q) \in \cF} b_Q \1_{E(Q)\setminus\{g_i\} \subseteq E(H(h)^{\mathrm{out}})}.
\]
Then $\E[X] = \E[Y] = t - O(t|V_0|/n) = t - o(1)$, while on $\{W(H(p_*)) \le C_D\}$ we have $0 \le S_h(g_i) - S_h^{\mathrm{ext}}(g_i) \le (C'/\ln n) |V_0| C_D = O(\ln\ln n / \ln n) = o(\delta_n)$ and $W^{\mathrm{out}} := W(H(h)^{\mathrm{out}}) \le C_D$. Thus all $g_i$ low implies $X \le (1 - \delta_n/2)t$, while all $g_i$ high implies $Y \ge (1 + \delta_n/3)t$ and $W^{\mathrm{out}} \le C_D$.

\smallskip
\noindent\emph{Low tail.}
By host monotonicity $H \subseteq K_n^{(k)}$, the unweighted Janson overlap sum $\Delta_{\cF}$ of $\cF$ is $o(1)$ as in Step~3 of Theorem~\ref{thm:general-s2}. Set $\theta := \frac{\delta_n \ln n}{8 C'}$ (so $\theta a_Q \le \delta_n / 8$) and mark each $(i, Q) \in \cF$ independently with probability $q_Q := 1 - e^{-\theta a_Q} \ge (1 - \delta_n/16)\theta a_Q$. Janson's inequality gives
\[
  \E[e^{-\theta X}]
  \le \exp\Bigl(-\sum_{(i, Q) \in \cF} q_Q l^{m-1} + \frac{1}{2}\Delta_{\cF}\Bigr)
  \le \exp\bigl(-(1 - \delta_n/16)\theta t + o(1)\bigr),
\]
whence Markov's inequality yields
\[
  \PP\bigl(X \le (1 - \delta_n/2)t\bigr)
  \le \exp\Bigl(-\frac{7}{16}\theta\delta_n t + o(1)\Bigr)
  \le \exp\Bigl(-\frac{\delta_n^2 t \ln n}{32 C'} + o(1)\Bigr)
  \le n^{-(D + k + 3)}.
\]

\smallskip
\noindent\emph{High tail.}
Let $\cC := \{(i, Q) \in \cF : E(Q)\setminus\{g_i\} \subseteq E(H(h)^{\mathrm{out}})\}$, partition $\cC = \cC_{\mathrm{iso}} \sqcup \cC_{\mathrm{ov}}$ by outside-vertex overlap as in Step~4 of Theorem~\ref{thm:general-s2}, and let $Y_{\mathrm{disj}} := \max\bigl\{\sum_{(i,Q)\in\cM} b_Q : \cM \subseteq \cC \text{ pairwise outside-vertex-disjoint}\bigr\}$. Then $Y \le Y_{\mathrm{disj}} + \frac{C'}{\ln n}|\cC_{\mathrm{ov}}|$. Let $\cM^* \subseteq \cC$ attain $Y_{\mathrm{disj}}$. For any $\theta > 0$, expanding $e^{\theta Y_{\mathrm{disj}}} = \prod_{(i,Q)\in\cM^*}(1 + (e^{\theta b_Q} - 1))$ over all subsets $\cS \subseteq \cM^*$ (which are pairwise outside-vertex-disjoint and therefore have independent completion indicators) yields
\begin{align*}
  \E\bigl[e^{\theta Y_{\mathrm{disj}}}\bigr]
  &\le \sum_{\substack{\cS \subseteq \cF \\ \text{outside-vtx-disj}}} \prod_{(i, Q) \in \cS} \bigl((e^{\theta b_Q} - 1) h^{m-1}\bigr) \\
  &\le \prod_{(i, Q) \in \cF} \bigl(1 + (e^{\theta b_Q} - 1) h^{m-1}\bigr)
  \le \exp\Bigl(\sum_{(i, Q) \in \cF} (e^{\theta b_Q} - 1) h^{m-1}\Bigr).
\end{align*}
Setting $\theta := \frac{\delta_n \ln n}{12 C'}$ gives $\theta b_Q \le \delta_n/12$, so $e^{\theta b_Q} - 1 \le (1 + \delta_n/12)\theta b_Q$, and Markov yields
\[
  \PP\bigl(Y_{\mathrm{disj}} \ge (1 + \delta_n/6)t\bigr)
  \le \exp\Bigl(-\frac{\delta_n}{12}\theta t\Bigr)
  = \exp\Bigl(-\frac{\delta_n^2 t \ln n}{144 C'}\Bigr)
  \le n^{-(D + k + 3)}.
\]
Meanwhile, verbatim Step~4(b) of Theorem~\ref{thm:general-s2} (using $H \subseteq K_n^{(k)}$ and $W^{\mathrm{out}} \le C_D$) shows that outside failure probability $n^{-(D + k + 2)}$, we have $|\cC_{\mathrm{ov}}| \le 2 r^2 q t^2 C_D^2 = O((\ln\ln n)^2)$, whence $\frac{C'}{\ln n}|\cC_{\mathrm{ov}}| = O((\ln\ln n)^2 / \ln n) < \frac{\delta_n}{6} t$ for large $n$. Multiplying by $\mathcal{N}_t$ and summing over $O((\ln n)^{1/4})$ slabs bounds the total failure probability by $O(n^{-D})$.

For the weighted second peel, apply the proof of Lemma~\ref{lem:second-peel} with $C_{f f'} := L_{f f'}^{(w)} / s_{f'}^{(0)}(\cQ_1)$ for distinct $f, f' \in \cB(p)$. Every $e \in E_1$ lies in at most $K \ln\ln n$ cliques meeting $\cB(p) \setminus \{e\}$, each contributing at most $(m - 1) C' / \ln n$ to $\sum_{f \in \cB(p)\setminus\{e\}} L_{ef}^{(w)}$. Thus $\eta := \max_{e \in E_1} \sum_{f \in \cB(p)\setminus\{e\}} L_{ef}^{(w)} / s_f^{(0)}(\cQ_1) \le s_{\min}^{-1}(m - 1)(C'/\ln n)(K\ln\ln n) = O(\ln\ln n / \ln n) = o(1)$. Hence every $e \in E_2$ acquires residual demand $b_e^{(2)} = 1 - O(\ln\ln n / \ln n)$, loses at most $K \ln\ln n$ cliques in Stage~2 (weight loss $O(\ln\ln n / \ln n) = o(\delta_n)$), and satisfies $s_e^{(2)} = 1 \pm 2\delta_n$.
\end{proof}

\subsection{Sampled population spectral gap for all \texorpdfstring{$(k, r)$}{(k, r)}}\label{subsec:lemma-d}

We now prove that random edge sampling preserves the seed population spectral gap $A_\phi = I + \Gamma_\phi \succeq \kappa I$ across all $(k, r)$ and all densities $p$ down to the coverage threshold. For $(k, r) \neq (2, 3)$, we include the short spectral-truncation argument of Tran~\cite[Lemma~4.4]{Tran2026} (which works because $a < 1/2$ gives $n p^2 \ge n^{1 - 2a} \gg \ln n$). For triangles $(k, r) = (2, 3)$, where $n p^2 = \Theta(\ln n)$ at threshold, we close the gap down to $p \ge (\ln n)^3 / n$ via hollow-matrix decoupling, iterated Matrix Chernoff, and operator square-root continuity.

\begin{theorem}[Sampled population gap for all $(k, r)$]\label{thm:lemma-d}
Fix integers $r > k \ge 2$, constants $R, \kappa > 0$, and $D \ge 1$. Let $H$ be an $n$-vertex $k$-graph with fractional $K_r^{(k)}$-decomposition $\phi$ satisfying $\phi(Q) \le R/n^{r-k}$ and $A_\phi = I + \Gamma_\phi \succeq \kappa I$ (so $\kappa \le 1$). Let $\Pi = \diag(\xi_e : e \in E(H))$ with $\xi_e \stackrel{\mathrm{i.i.d.}}{\sim} \mathrm{Bernoulli}(p)$, where $p \ge n^{-a}$ if $(k, r) \neq (2, 3)$ and $p \ge (\ln n)^3 / n$ if $(k, r) = (2, 3)$. Then for all sufficiently large $n$, with probability at least $1 - n^{-D}$,
\[
  I_{\im \Pi} + p^{-1} (\Pi \Gamma_\phi \Pi)\big|_{\im \Pi} \succeq \frac{\kappa}{2} I_{\im \Pi}.
\]
\end{theorem}

\begin{proof}
\emph{Case 1: $(k, r) \neq (2, 3)$.}
Here $a = (r - k)/(m - 1) < 1/2$ (indeed $a = 1/k \le 1/3$ when $r = k + 1, k \ge 3$, and $a \le 2/5$ when $r \ge k + 2$), so $n p^2 \ge n^{1 - 2a} \gg \ln n$. Counting completions of $e \cup f$ gives $0 \le (\Gamma_\phi)_{ef} \le R / n^{k - |e \cap f|} \le R / n$ for distinct $e, f \in E(H)$, and $\sum_{f \neq e} (\Gamma_\phi)_{ef} = m - 1$, so $s := \max_e (\Gamma_\phi^2)_{ee} \le R(m - 1)/n$. If $s = 0$, then $\Gamma_\phi = 0$ and the conclusion is deterministic; assume $s > 0$.

Following~\cite[Lemma~4.4]{Tran2026}, let $B := (-\Gamma_\phi)_+$ be the negative spectral part of $\Gamma_\phi$, so $0 \preceq B \preceq (1 - \kappa)I$, $\Gamma_\phi \succeq -B$, and $B^2 \preceq \Gamma_\phi^2$. Put $\eta := \kappa p / 4$ and decompose $B = B_> + B_\le$, where $B_>$ retains eigenvalues exceeding $\eta$ and $0 \preceq B_\le \preceq \eta I$. Set $L := s / \eta$; since $\eta B_> \preceq B^2 \preceq \Gamma_\phi^2$, every diagonal entry satisfies $(B_>)_{ee} \le \eta^{-1} (\Gamma_\phi^2)_{ee} \le L$. Writing $v_e := B_>^{1/2} \mathbf{e}_e$,
\[
  B_>^{1/2} (\Pi - p I) B_>^{1/2} = \sum_{e \in E(H)} (\xi_e - p) v_e v_e^\top.
\]
These summands are independent, centered, symmetric, have operator norm at most $\|v_e\|_2^2 = (B_>)_{ee} \le L$, and have variance matrix at most $p L \sum_e v_e v_e^\top = p L B_> \preceq p L I$. Tropp's Matrix Bernstein inequality~\cite[Theorem~1.4]{Tropp2012} at deviation $t := \kappa p / 4$ gives failure probability at most
\[
  |E(H)| \exp\Bigl(-\frac{t^2}{2 p L + \frac{2}{3} L t}\Bigr)
  \le n^k \exp\Bigl(-\frac{\kappa^3 p^2}{192 s}\Bigr)
  \le n^k \exp\bigl(-\Omega_{\kappa, R, k, r}(n p^2)\bigr) \le n^{-D}
\]
for large $n$. On the complementary event, $\opnorm{\Pi B_> \Pi} = \opnorm{B_>^{1/2} \Pi B_>^{1/2}} \le p(1 - \kappa) + \kappa p / 4$ (as $X X^\top$ and $X^\top X$ share nonzero eigenvalues), while $\Pi B_\le \Pi \preceq \eta \Pi = \frac{\kappa p}{4}\Pi$. Hence on $\im \Pi$, $I + p^{-1}\Pi \Gamma_\phi \Pi \succeq I - p^{-1}\Pi B_> \Pi - p^{-1}\Pi B_\le \Pi \succeq \frac{\kappa}{2} I$.

\smallskip
\noindent\emph{Case 2: $(k, r) = (2, 3)$.}
Every pair of edges in a triangle meets at a unique vertex $u \in V(H)$. For each $u$, let $R_u : \R^{E(H)} \to \R^{N_H(u)}$ restrict to the star of $u$, and let $\Gamma^{(u)}$ be the symmetric hollow matrix on $N_H(u)$ with $\Gamma^{(u)}_{vw} := \phi(\{u, v, w\}) \1_{uvw \in \cK_3(H)}$. Then
\[
  \Gamma_\phi = \sum_{u \in V(H)} R_u^\top \Gamma^{(u)} R_u,
  \qquad
  \Pi \Gamma_\phi \Pi = \sum_{u \in V(H)} R_u^\top (\Pi_u \Gamma^{(u)} \Pi_u) R_u,
\]
where $\Pi_u := \diag(\xi_{uv} : v \in N_H(u))$ has i.i.d.\ $\mathrm{Bernoulli}(p)$ entries. Because $\Gamma^{(u)}_{vw} \in [0, R/n]$ and $\sum_w \Gamma^{(u)}_{vw} = 1$, we have $\opnorm{\Gamma^{(u)}} \le 1$, $\|\Gamma^{(u)} e_v\|_2^2 \le R/n$, and $\|\Gamma^{(u)}\|_{\mathrm{HS}}^2 \le R$.

Set $\varepsilon_0 := \kappa / 2000$. Spectrally split $\Gamma^{(u)} = \Gamma^{(u)}_{\mathrm{large}} + \Gamma^{(u)}_{\mathrm{small}}$, where $\Gamma^{(u)}_{\mathrm{large}} := \sum_{j=1}^{r_u} \lambda_{u,j} \psi_{u,j} \psi_{u,j}^\top$ retains all eigenvalues with $|\lambda_{u,j}| > \varepsilon_0$ and $\opnorm{\Gamma^{(u)}_{\mathrm{small}}} \le \varepsilon_0$. Then $r_u \le R/\varepsilon_0^2$, $\sum_{j=1}^{r_u} \psi_{u,j}(v)^2 \le \varepsilon_0^{-2} \|\Gamma^{(u)} e_v\|_2^2 \le R/(\varepsilon_0^2 n)$, $\|\Gamma^{(u)}_{\mathrm{small}} e_v\|_2 \le \sqrt{R/n}$, and $\|\Gamma^{(u)}_{\mathrm{small}}\|_{\max} \le 2R/(\varepsilon_0^2 n)$. Put $\Gamma_{\mathrm{large}} := \sum_u R_u^\top \Gamma^{(u)}_{\mathrm{large}} R_u$ and $\Gamma_{\mathrm{small}} := \sum_u R_u^\top \Gamma^{(u)}_{\mathrm{small}} R_u$ (note $\opnorm{\Gamma_{\mathrm{small}}} \le 2\varepsilon_0$ since $\sum_u \|R_u x\|_2^2 = 2\|x\|_2^2$).

\smallskip
\emph{Step A (Spectral tail $\Gamma_{\mathrm{small}}$).}
Fix $u$, put $D^{(u)} := \diag(\Gamma^{(u)}_{\mathrm{small}})$ and $A_0 := \Gamma^{(u)}_{\mathrm{small}} - D^{(u)}$. Deterministically $\opnorm{p^{-1}\Pi_u D^{(u)} \Pi_u} \le R/(\varepsilon_0^2 p n) = o(1)$, while $A_0$ is symmetric hollow with $\opnorm{A_0} \le 2\varepsilon_0$, $\max_v \|A_0 e_v\|_2 \le \sqrt{R/n}$, and $\|A_0\|_{\max} \le 2R/(\varepsilon_0^2 n)$. Let $\Pi_u'$ be an independent copy of $\Pi_u$ and let $\eta_v \stackrel{\mathrm{i.i.d.}}{\sim} \mathrm{Bernoulli}(1/2)$. Because $\diag(A_0) = 0$, $\Pi_u A_0 \Pi_u = 4\,\E_\eta[D_\eta \Pi_u A_0 \Pi_u (I - D_\eta)]$; by Jensen and disjointness of supports of $D_\eta$ and $I - D_\eta$, for every $q \ge 1$,
\[
  \E\bigl[\opnorm{p^{-1}\Pi_u A_0 \Pi_u}^q\bigr] \le 4^q\, \E\bigl[\opnorm{p^{-1}\Pi_u A_0 \Pi_u'}^q\bigr].
\]
Set $q := \lceil (D + 2)\ln n \rceil$ and $u_0 := 4q$. By Tropp's Matrix Chernoff inequality~\cite[Theorem~1.1]{Tropp2012} ($\PP(\lambda_{\max}(\sum X_j) \ge 2e\mu_{\max} + 2 u_0 L \ln n) \le n^{1 - u_0}$):
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item $\opnorm{\Pi_u A_0}^2 \le 8 e \varepsilon_0^2 p + 2 u_0 (R\ln n)/n$ with failure at most $n^{1 - u_0}$;
  \item by scalar Chernoff and union bound over $w$, $L_1 := \max_w \|\Pi_u A_0 e_w\|_2^2 \le 2e p R/n + 2 u_0 (4R^2/(\varepsilon_0^4 n^2))\ln n$ with failure at most $n^{1 - u_0}$;
  \item conditional on $\Pi_u$ satisfying~(1)--(2), a second Matrix Chernoff over $\Pi_u'$ gives
  \[
    p^{-2}\opnorm{\Pi_u A_0 \Pi_u'}^2 \le 16 e^2 \varepsilon_0^2 + O_{D,R,\varepsilon_0}\Bigl(\frac{(\ln n)^2}{p n} + \frac{(\ln n)^4}{(p n)^2}\Bigr) \le 17 e^2 \varepsilon_0^2
  \]
  with failure at most $n^{1 - u_0}$, using $p n \ge (\ln n)^3$.
\end{enumerate}
Since $\opnorm{p^{-1}\Pi_u A_0 \Pi_u'} \le 2\varepsilon_0 / p \le n$ always, $\E[\opnorm{p^{-1}\Pi_u A_0 \Pi_u'}^q] \le (5e\varepsilon_0)^q + 3 n^{1-u_0} n^q \le (6e\varepsilon_0)^q$. By decoupling and Markov, $\PP(\opnorm{p^{-1}\Pi_u A_0 \Pi_u} \ge 24 e^2 \varepsilon_0) \le e^{-q} \le n^{-(D+2)}$. Union-bounding over all $u \in V(H)$ gives, with failure at most $n^{-(D+1)}$,
\begin{equation}\label{eq:lemma-d-small}
  \opnorm{p^{-1}\Pi \Gamma_{\mathrm{small}} \Pi} \le 50 e^2 \varepsilon_0 \le 370 \varepsilon_0.
\end{equation}

\smallskip
\emph{Step B (Large eigenvalues $\Gamma_{\mathrm{large}}$, including cross-star terms).}
Let $\Phi$ be the $|E(H)| \times K$ matrix ($K := \sum_u r_u \le (R/\varepsilon_0^2) n$) with columns $R_u^\top \psi_{u,j}$, and $D_\lambda := \diag(\lambda_{u,j})$ ($\opnorm{D_\lambda} \le 1$), so $\Gamma_{\mathrm{large}} = \Phi D_\lambda \Phi^\top$. Put $M_0 := \Phi^\top \Phi \succeq 0$ ($\opnorm{M_0} \le 2$) and $M := p^{-1} \Phi^\top \Pi \Phi \succeq 0$. Split $\Delta_M := M - M_0 = p^{-1}\Phi^\top(\Pi - pI)\Phi$ into block-diagonal ($u = u'$) and block-off-diagonal ($u \neq u'$) parts:
\begin{itemize}[nosep]
  \item \emph{Block-diagonal:} Each entry is $p^{-1}\sum_{v \in N_H(u)} (\xi_{uv} - p) \psi_{u,j}(v)\psi_{u,j'}(v)$, with summands bounded by $R/(\varepsilon_0^2 p n)$ and variance at most $R/(\varepsilon_0^2 p n)$. Scalar Bernstein and a union bound over $u, j, j'$ give $\opnorm{\Delta_M^{\mathrm{diag}}} = O(\sqrt{(\ln n)/(pn)}) = o(1)$ with failure at most $n^{-(D+2)}$.
  \item \emph{Block-off-diagonal:} Stars of $u \neq u'$ share at most the single edge $e = uu'$. Writing $\zeta_e := p^{-1}(\xi_e - p)$, we have $\Delta_M^{\mathrm{off}} = \sum_{e = uu' \in E(H)} \zeta_e E_e$, where $E_e$ has only the $(u, u')$ block $a_{u,u'} b_{u',u}^\top$ ($a_{u,u'} := (\psi_{u,j}(u'))_j$) and its transpose. Since $\|a_{u,u'}\|_2^2, \|b_{u',u}\|_2^2 \le R/(\varepsilon_0^2 n)$, we get $\opnorm{\zeta_e E_e} \le R/(\varepsilon_0^2 p n)$, and $E_e^2$ is block-diagonal with $u$-block $\|b_{u',u}\|_2^2 a_{u,u'} a_{u,u'}^\top$, summing over $u' \in N_H(u)$ by column orthonormality to at most $\frac{R}{\varepsilon_0^2 n} I_{r_u}$. Matrix Bernstein~\cite[Theorem~1.4]{Tropp2012} yields $\opnorm{\Delta_M^{\mathrm{off}}} = O(\sqrt{(\ln n)/(pn)}) = o(1)$ with failure at most $n^{-(D+2)}$.
\end{itemize}
Thus $\eta_n := \opnorm{M - M_0} = o(1)$ with failure at most $2 n^{-(D+2)}$. For any real matrix $X$ and symmetric (possibly indefinite) $D_\lambda$, writing the compact singular value decomposition $X = U \Sigma V^\top$ shows that $X D_\lambda X^\top = U(\Sigma V^\top D_\lambda V \Sigma)U^\top$ and $(X^\top X)^{1/2} D_\lambda (X^\top X)^{1/2} = V(\Sigma V^\top D_\lambda V \Sigma)V^\top$ have identical nonzero eigenvalues. Because $\kappa \le 1$, we have $-(1 - \kappa + 2\varepsilon_0) < 0$, so adjoining or dropping zero eigenvalues preserves the lower bound: from $\Phi D_\lambda \Phi^\top = \Gamma_\phi - \Gamma_{\mathrm{small}} \succeq -(1 - \kappa + 2\varepsilon_0) I$ we deduce $M_0^{1/2} D_\lambda M_0^{1/2} \succeq -(1 - \kappa + 2\varepsilon_0) I_K$. By operator monotonicity of $t \mapsto t^{1/2}$ on $[0, \infty)$, $\opnorm{M^{1/2} - M_0^{1/2}} \le \sqrt{\eta_n}$, whence
\[
  \opnorm{M^{1/2} D_\lambda M^{1/2} - M_0^{1/2} D_\lambda M_0^{1/2}} \le 4\sqrt{\eta_n} = o(1).
\]
Passing back to $p^{-1}\Pi \Gamma_{\mathrm{large}} \Pi = (p^{-1/2}\Pi\Phi) D_\lambda (p^{-1/2}\Pi\Phi)^\top$ (again using $-(1 - \kappa + 2\varepsilon_0 + 4\sqrt{\eta_n}) < 0$) gives
\[
  p^{-1}\Pi \Gamma_{\mathrm{large}} \Pi \succeq -(1 - \kappa + 2\varepsilon_0 + 4\sqrt{\eta_n})\Pi.
\]
Combining with~\eqref{eq:lemma-d-small} gives $I_{\im\Pi} + p^{-1}(\Pi \Gamma_\phi \Pi)|_{\im\Pi} \succeq (\kappa - 372\varepsilon_0 - 4\sqrt{\eta_n}) I_{\im\Pi} \succeq \frac{\kappa}{2} I_{\im\Pi}$.
\end{proof}

\subsection{Weighted spectral concentration, supercritical regime, and proof of Theorem~\texorpdfstring{\ref{thm:main-dense}}{1.3}}\label{subsec:dense-assembly}

For any deterministic $p \in (0, 1]$, let $\Kraw^{(H)}(p)$ denote the off-diagonal raw seed-weighted Gram matrix of $H(p)$ with weights $\phi(Q) p^{1-m}$.

\begin{theorem}[Weighted near-threshold spectral concentration]\label{thm:s3-dense}
For every fixed $r > k \ge 2$ and $D > 0$, with probability $1 - O(n^{-D})$, simultaneously over all $O((\ln n)^{1/4})$ slab upper endpoints $h \in [p_-, p_*]$,
\[
  \opnorm{\Kraw^{(H)}(h) - h^{-1} \Pi_h \Gamma_\phi \Pi_h} = O_D\bigl((\ln n)^{-1/2}\bigr) = o(1).
\]
\end{theorem}

\begin{proof}
Fix a slab upper endpoint $h \in [p_-, p_*]$ and put $\mu := \binom{n-k}{r-k} h^{m-1} = \Theta(\ln n)$. Since $\phi(Q) \le R/n^{r-k}$ and $\mu \le n^{r-k} h^{m-1}$, write $\phi(Q) h^{1-m} = \frac{R}{\mu}\omega_Q$ with $0 \le \omega_Q \le 1$ for every $Q \in \cK_r(H)$ (and $\omega_Q := 0$ for $Q \notin \cK_r(H)$). Couple $H(h)$ as a subhypergraph of $G^{(k)}(n, h)$ by giving non-host edges independent $\mathrm{Bernoulli}(h)$ indicators. Multiplying~\eqref{eq:rev-telescope} for each $Q$ by $\omega_Q$ and summing over $Q$ yields
\[
  \Kraw^{(H)}(h) - h^{-1}\Pi_h \Gamma_\phi \Pi_h
  = \frac{R}{\mu c_{\mathrm{col}}} \E_\chi\Biggl[\sum_{L_1 \neq L_2} \sum_{t=1}^{m-2} T_t^\omega\Biggr],
  \qquad
  T_t^\omega := \sum_{j \text{ of type } g_t} (I_j - h) A_j^\omega,
\]
where $0 \le A_j^\omega \le A_j^{(t)}$ entrywise, with $A_j^{(t)}$ the unweighted complete-host coefficient matrix of~\eqref{eq:s3-aj}. Because both Proposition~\ref{prop:s3-tge2} ($t \ge 2$) and Proposition~\ref{prop:s3-teq1} ($t = 1$, all pairs $L_1 \neq L_2$, via real-weighted Theorem~\ref{thm:s4}) rely solely on supports~(S) and upper bounds~(W) and~($\Delta$) on nonnegative real matrices, both transfer from $A_j^{(t)}$ to $A_j^\omega$ verbatim by entrywise domination. Dividing by $\mu / R$ gives operator norm $O_D(\mu^{-1/2}) = O_D((\ln n)^{-1/2})$ with failure $O(n^{-(D+1)})$; union-bounding over the $O((\ln n)^{1/4})$ slab endpoints completes the proof.
\end{proof}

Next, we cover the entire supercritical regime $p \in [p_*, 1]$ self-containedly by porting Theorem~\ref{thm:regime2} to weighted hosts.

\begin{theorem}[Self-contained supercritical regime for general hosts]\label{thm:dense-supercritical}
Fix $D := r + 5$. There exist constants $\eta = \eta(k, r, \sigma, R, \kappa) > 0$ and $C_* = C_*(k, r, \sigma, R, \kappa, D) > 0$ such that, setting $p_* := C_* (\ln n / n^{r-k})^{1/(m-1)}$, with probability $1 - O(n^{-D} \ln n) = 1 - o(1)$, simultaneously for every $t \in \bigl[\lfloor p_* |E(H)| \rfloor,\, |E(H)|\bigr]$, the subhypergraph $H_t$ admits a fractional $K_r^{(k)}$-decomposition.
\end{theorem}

\begin{proof}
Let $C_0 = C_0(k, r, R, D) \ge 4$ be large enough that Lemma~\ref{lem:lemma-v} holds with constant $C_0$ and $(\Gamma_\phi)_{ef} \le C_0 / n^{k - |e\cap f|}$ for all distinct $e, f \in E(H)$. Let $\gamma_0, \ccoer > 0$ be the constants of Theorem~\ref{thm:thmc} for $(k, m, C_0, \lambda_0 = \kappa/4)$, and set
\[
  \eta := \min\Bigl\{\frac{\gamma_0}{16 m},\; \frac{\ccoer}{8},\; \frac{\kappa}{64 m}\Bigr\} > 0.
\]
Cover $[(1 + \eta)^{-1/2} p_*,\, 1]$ by $J_{\mathrm{dense}} = O(\ln n)$ overlapping windows $[p_1^{(j)}, p_2^{(j)}]$ with $(p_2^{(j)} / p_1^{(j)})^{m-1} = 1 + \eta$ and $(p_1^{(j+1)} / p_1^{(j)})^{m-1} = 1 + \eta/2$, ending at $[p_{\mathrm{top}}, 1]$. By deterministic arrival-time monotonicity, $p_1^{(j+1)} \le p_2^{(j)}$ gives $|E(H(p_1^{(j+1)}))| \le |E(H(p_2^{(j)}))|$, while scalar Chernoff gives $|E(H((1 + \eta)^{-1/2} p_*))| \le \lfloor p_* |E(H)| \rfloor$ w.h.p. Thus every $t \in [\lfloor p_* |E(H)| \rfloor, |E(H)|]$ lies in $[H(p_1^{(j)}), H(p_2^{(j)})]$ for some $j$.

Fix any $p \in [(1 + \eta)^{-1/2} p_*, 1]$ (for $p = 1$ all concentration claims below are deterministic), and put $\mu := \binom{n-k}{r-k} p^{m-1} \ge \Omega(C_*^{m-1} \ln n)$. We establish three events with failure probability $O(n^{-D})$:
\begin{enumerate}[label=\textup{(E\arabic*$'$) },nosep]
  \item \emph{Weighted load concentration:} $\max_{e \in E(H)} |S_p(e) - 1| \le \eta$. For the lower tail, write $w_Q := \phi(Q) p^{1-m} \le w_{\max} \le R/\mu$ (since $\mu = \binom{n-k}{r-k} p^{m-1} \le n^{r-k} p^{m-1}$) and note that $\sum_{Q \ni e} w_Q p^{m-1} = 1$ and the unweighted Janson overlap sum satisfies $\Delta(e) \le C \mu^2 n^{-\epsbal}$ uniformly across all $p \in [(1 + \eta)^{-1/2} p_*, 1)$ (by $H \subseteq K_n^{(k)}$ as in Theorem~\ref{thm:regime2}). Independently marking each $Q \ni e$ with probability $q_Q := 1 - e^{-\theta w_Q}$ ($\theta > 0$) and using $1 - e^{-x} \ge x - x^2/2$ and $1 - e^{-x} \le x$ ($x \ge 0$) in Janson's inequality~\cite{Janson1990} plus Markov gives
  \[
    \ln \PP\bigl(S_p(e) \le 1 - \eta\bigr)
    \le \theta(1 - \eta) - \sum_{Q \ni e}\Bigl(\theta w_Q - \frac{1}{2}\theta^2 w_Q^2\Bigr) p^{m-1} + \frac{1}{2}\theta^2 w_{\max}^2 \Delta(e)
    \le -\eta\theta + \frac{1}{2}\theta^2 V,
  \]
  where $V := R/\mu + C R^2 n^{-\epsbal}$ (since $\mu^2$ cancels in $w_{\max}^2 \Delta(e) \le C R^2 n^{-\epsbal}$). Setting $\theta := \eta / (2V)$ yields $\PP(S_p(e) \le 1 - \eta) \le \exp(-3\eta^2/(8V)) = \exp\bigl(-\Omega(\eta^2\min\{\mu/R,\, n^{\epsbal}/R^2\})\bigr) \le n^{-(D+k+1)}$ uniformly for all $p \in [(1 + \eta)^{-1/2} p_*, 1)$ once $C_*$ is sufficiently large. For the upper tail, in Subregime~2A ($\mu \le n^{\epsbal/(4m)}$) the weighted outside-vertex-disjoint MGF and Step~4(b) bound of Theorem~\ref{thm:dense-s2} at $t = 1$ (with root-envelope constant $C_{2D}$ independent of $C_*$) give $\PP(S_p(e) \ge 1 + \eta) \le n^{-(D+k+1)}$ for large $C_*$; in Subregime~2B ($\mu > n^{\epsbal/(4m)}$), viewing $S_p(e)$ as a nonnegative degree-$(m-1)$ polynomial with $\Phi_0 = 1$ and $\Phi_j \le O(n^{-\epsbal} + R/\mu) = O(n^{-\epsbal/(4m)})$ ($j \ge 1$), Lemma~\ref{lem:poly-moment} at $q := \lceil 4(D+k+1)\eta^{-1}\ln n \rceil$ gives $\PP(S_p(e) \ge 1 + \eta) \le n^{-(D+k+1)}$.
  \item \emph{Weighted operator concentration:} $\opnorm{\Kraw^{(H)}(p) - p^{-1} \Pi_p \Gamma_\phi \Pi_p} \le \eta$. Rescaling $\phi(Q) p^{1-m} = \frac{R}{\mu}\omega_Q$ with $\omega_Q \in [0, 1]$ and coupling $H(p) \subseteq G^{(k)}(n, p)$, the telescoping coefficient matrices satisfy $0 \le A_j^{(\ell),\omega} \le A_j^{(\ell)}$ entrywise, so the proof of~(E2) in Theorem~\ref{thm:regime2} transfers verbatim (increasing $C_*$ by a constant factor depending on $R$).
  \item \emph{Ambient structure and sampled population gap:} By Lemma~\ref{lem:lemma-v} on $G^{(k)}(n, p) \supseteq H(p)$, $H(p)$ and all its subhypergraphs satisfy~(H1) and~(H4) at scale $p$ with constant $C_0$ and $\gamma \le \gamma_0$. By Theorem~\ref{thm:lemma-d} (applicable across all $p \in [p_*, 1]$, including $(2, 3)$ since $p_* \gg (\ln n)^3/n$), $I_{E(H(p))} + p^{-1} (\Gamma_\phi)|_{E(H(p))} \succeq \frac{\kappa}{2} I_{E(H(p))}$.
\end{enumerate}

On a window $[H_1, H_2] = [H(p_1^{(j)}), H(p_2^{(j)})]$ where~(E1$'$)--(E3$'$) hold at both endpoints, fix any $G \in [H_1, H_2]$ and assign deterministic weights $w_Q := \phi(Q) (p_2^{(j)})^{1-m}$ to all $Q \in \cK_r(G)$ with no peeling. At ambient scale $p := p_2^{(j)}$:
\begin{itemize}[nosep]
  \item every $e \in E(G)$ satisfies $(1+\eta)^{-1} S_{p_1}(e) \le s_e(G) \le S_{p_2}(e)$, so $s_e(G) \in [1 - 2\eta, 1 + 2\eta]$ and $\|\1 - s(G)\|_\infty \le 2\eta < \ccoer$;
  \item hypotheses~(H1) and~(H4) pass from $H_2$ to $G$ by~(E3$'$);
  \item writing $P := p^{-1} (\Gamma_\phi)|_{E(G)}$, principal compression of~(E2$'$) at $H_2$ gives $\opnorm{\Kraw^{(H)}(p)|_{E(G)} - P} \le \eta$, while the nonnegative omitted-clique matrix $\Kraw^{(H)}(p)|_{E(G)} - K_G$ has row sums at most $(m - 1)(S_{p_2}(e) - (1+\eta)^{-1} S_{p_1}(e)) \le 4(m - 1)\eta$, so Schur's test yields $\opnorm{\cE(G)} \le (4m - 3)\eta \le \min\{\gamma_0/4,\, \kappa/16\}$;
  \item restricting~(E3$'$) from $H_2$ to $E(G)$ gives $B D_w B^\top = (I_{E(G)} + P) + (D_s - I_{E(G)}) + \cE(G) \succeq (\frac{\kappa}{2} - 2\eta - \frac{\kappa}{16}) I_{E(G)} \succeq \frac{3\kappa}{8} I_{E(G)} \succeq \frac{\kappa}{4} I_{E(G)}$.
\end{itemize}
Corollary~\ref{cor:cor-c-prime} then produces a strictly positive fractional $K_r^{(k)}$-decomposition of $G$. Union-bounding over all $J_{\mathrm{dense}} = O(\ln n)$ windows completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-dense}]
By Theorem~\ref{thm:dense-supercritical}, w.h.p.\ $H_t$ admits a fractional $K_r^{(k)}$-decomposition simultaneously for all $t \ge \lfloor p_* |E(H)| \rfloor$. Together with Theorem~\ref{thm:dense-loc} (and deterministic arrival-time monotonicity), w.h.p.\ every $t \in [\tau_{K_r^{(k)}}(H),\, \lfloor p_* |E(H)| \rfloor]$ corresponds to a covered $H(p)$ with $p \in [l, h] \subseteq [p_-, p_*]$ (extending the top slab slightly above $p_*$ by $(1 + \delta_{\mathrm{slab}})$ so $|E(H(h_{\mathrm{top}}))| \ge \lfloor p_* |E(H)| \rfloor$ w.h.p.\ by Chernoff). Intersect the high-probability events of~\eqref{eq:dense-envelopes}, Theorem~\ref{thm:dense-stage1}, Theorem~\ref{thm:dense-s2}, Theorem~\ref{thm:lemma-d} (at all slab upper endpoints $h$), Theorem~\ref{thm:s3-dense}, and Lemma~\ref{lem:lemma-v} (applied to $G^{(k)}(n, h) \supseteq H(h)$ at all slab upper endpoints $h$).

Fix any covered $H(p)$ ($p \in [l, h]$) and its second core $(E_2, \cQ_2)$ with deterministic weights $w_Q^{(0)} = \phi(Q) p^{1-m}$. We verify Theorem~\ref{thm:thmc} on $(E_2, \cQ_2, w^{(0)})$ at ambient scale $p_{\mathrm{thmc}} := h$ and $\lambda_0 := \kappa / 4$:
\begin{itemize}[nosep]
  \item \emph{\textup{(H0)} and load accuracy:} By Theorem~\ref{thm:dense-s2}, $s_e^{(2)} = 1 \pm 2\delta_n$ and $\|b^{(2)} - s^{(2)}\|_\infty = O(\delta_n) = o(1)$.
  \item \emph{\textup{(H1)} and \textup{(H4)}:} Inherited from $G^{(k)}(n, h) \supseteq H(h) \supseteq E_2$ by Lemma~\ref{lem:lemma-v}, with $\gamma = O(\sqrt{(\ln n)/(hn)}) = o(1)$.
  \item \emph{\textup{(H2)}:} Set $P := h^{-1} (\Gamma_\phi)|_{E_2}$ ($0 \le P_{ef} \le R / (h n^{k-|e\cap f|})$). Comparing $K_{\mathrm{core2}}$ (with weights $\phi(Q) p^{1-m}$) to $\Kraw^{(H)}(h)|_{E_2}$ (with weights $\phi(Q) h^{1-m}$): (a) $\opnorm{\Kraw^{(H)}(h)|_{E_2} - P} = o(1)$ by principal compression of Theorem~\ref{thm:s3-dense}; (b) on $\{\max_e d_h(e) \le C_D \ln n\}$, every row sum of $\Kraw^{(H)}(h)$ is at most $(m - 1)(C'/\ln n)(C_D \ln n) = O(1)$, so Schur's test gives $\opnorm{\Kraw^{(H)}(h)} = O(1)$, and rescaling from $h^{1-m}$ to $p^{1-m}$ shifts $\Kraw^{(H)}(h)|_{E_2}$ by $((h/p)^{m-1} - 1)\opnorm{\Kraw^{(H)}(h)} = O(\delta_{\mathrm{slab}}) = o(1)$; and (c) the cliques omitted between $H(h)$ and $\cQ_2$ (cliques in $H(h) \setminus H(p)$ plus cliques removed in Stages~1 and~2) subtract a nonnegative matrix with row sums at most $(m - 1)(C'/\ln n)\bigl(d_h(e) - d_l(e) + m C_D + K\ln\ln n\bigr) = O(1/\ln\ln n) = o(1)$ by~\eqref{eq:dense-envelopes}, Theorem~\ref{thm:dense-stage1}, and Theorem~\ref{thm:dense-s2}, hence operator norm $o(1)$ by Schur's test. Thus $\opnorm{\cE} = o(1) \le \gamma_0$.
  \item \emph{\textup{(H3)}:} Restricting Theorem~\ref{thm:lemma-d} at $h$ to the principal submatrix $E_2 \subseteq E(H(h))$ gives $I_{E_2} + P \succeq \frac{\kappa}{2} I_{E_2}$, whence
  \[
    B D_{w^{(0)}} B^\top
    = (I_{E_2} + P) + (D_{s^{(2)}} - I_{E_2}) + \cE
    \succeq \Bigl(\frac{\kappa}{2} - O(\delta_n) - o(1)\Bigr) I_{E_2}
    \succeq \frac{\kappa}{4} I_{E_2}.
  \]
\end{itemize}
By Corollary~\ref{cor:cor-c-prime}, $(E_2, \cQ_2)$ admits positive weights meeting $b^{(2)}$ exactly, which together with the Stage~1 and Stage~2 peel weights yield a fractional $K_r^{(k)}$-decomposition of $H(p)$. This proves the simultaneous hitting-time statement of Theorem~\ref{thm:main-dense}.

For the Poisson limit, let $p = p(n) \in (0, 1]$ satisfy $\Lambda_H(p) \to \Lambda_0 \in (0, \infty)$; passing to subsequences if necessary, either $p \in [p_{\mathrm{peak}}, 1]$ for all $n$ or $p \in (0, p_{\mathrm{peak}})$ for all $n$. When $p \in [p_{\mathrm{peak}}, 1]$, monotonicity of $\Lambda_H$ on $[p_{\mathrm{peak}}, 1]$ places $p \in (p_-, p_+)$ for all large $n$, so w.h.p.\ $H(p)$ is fractionally decomposable if and only if $X_0(p) = 0$, which has probability tending to $e^{-\Lambda_0}$ by Theorem~\ref{thm:dense-loc}(iii). When $p \in (0, p_{\mathrm{peak}})$, we have $\nu_{\max}(p) \le (c_{\max}/c_{\min})\nu_{\min}(p_{\mathrm{peak}}) = c_{\max}/c_{\min} = O(1)$, so $|E(H)| p = \Theta(\Lambda_H(p)) = O(1)$ and $p = O(n^{-k})$. Consequently $\nu_{\max}(p) = O(n^{r-k} p^{m-1}) = o(1)$, $|E(H)| p = (1 + o(1))\Lambda_H(p) \to \Lambda_0$, and $\E[|\cK_r(H(p))|] \le |E(H)| p \nu_{\max}(p) = o(1)$. Hence w.h.p.\ $H(p)$ contains no copy of $K_r^{(k)}$ and admits a fractional $K_r^{(k)}$-decomposition if and only if $E(H(p)) = \emptyset$, which has probability $(1 - p)^{|E(H)|} \to e^{-\Lambda_0}$.
\end{proof}

\section{Extensions and Consequences}\label{sec:extensions}

We collect three extensions that follow directly from the machinery of Sections~\ref{sec:theorem-c}--\ref{sec:dense-hosts}: general strictly $k$-balanced hypergraphs satisfying a cross-edge condition, adaptive-adversary clique-resilience at the hitting time, and simultaneous approximate integral packings covering all light edges.

\subsection{General strictly \texorpdfstring{$k$}{k}-balanced cross-edge hypergraphs in \texorpdfstring{$K_n^{(k)}$}{K\_n\^{}(k)}}\label{subsec:general-h}

Let $F$ be a fixed $k$-uniform hypergraph ($k \ge 2$) with no isolated vertices, $r := |V(F)|$ vertices, and $m := |E(F)| \ge 3$ edges. Define $a(F) := (r - k)/(m - 1)$ and call $F$ \emph{strictly $k$-balanced} if every proper subhypergraph $F' \subsetneq F$ with $|E(F')| \ge 2$ satisfies
\[
  \beta(F') := (|V(F')| - k) - a(F)(|E(F')| - 1) > 0.
\]
Say that $F$ has the \emph{cross-edge property} if for every pair of distinct edges $L_1, L_2 \in E(F)$, there exists a third edge $g_1 \in E(F) \setminus \{L_1, L_2\}$ with $g_1 \subseteq L_1 \cup L_2$. For $k = 2$, this property characterizes complete graphs $K_r$ ($r \ge 3$): any two adjacent edges $\{u, v\}, \{v, w\} \in E(F)$ force $\{u, w\} \in E(F)$, so every connected component is a clique, and two nonempty components cannot exist since edges from distinct components span no third edge. For $k \ge 3$, however, the cross-edge property covers genuine non-clique strictly $k$-balanced hypergraphs with $a(F) < 1$: for example, $K_r^{(k)} - e$ satisfies it for every $k \ge 3$ and $r \ge k + 1$, because any two distinct $k$-edges $L_1, L_2$ satisfy $|L_1 \cup L_2| \ge k + 1 \ge 4$, whose $\binom{|L_1 \cup L_2|}{k} \ge k + 1 \ge 4$ $k$-subsets still contain at least one third edge $g_1 \subseteq L_1 \cup L_2$ after removing a single edge $e$. Moreover, $K_r^{(k)} - e$ is strictly $k$-balanced with $a(F) < 1$ for all $k \ge 3$ and $r \ge k + 1$ (for instance, $K_4^{(3)} - e$ has $m = 3$, $a = 1/2$, $\min\beta = 1/2$, and $K_5^{(3)} - e$ has $m = 9$, $a = 1/4$, $\min\beta = 1/4$).

The first step toward fractional $F$-decompositions is a universal Johnson-scheme lower bound valid for \emph{every} $k$-graph $F$, without symmetry or clique assumptions.

\begin{lemma}[Universal Johnson-scheme population gap]\label{lem:universal-johnson}
Let $F$ be any fixed $k$-uniform hypergraph with $m = |E(F)| \ge 2$ edges and no isolated vertices. Let $\cK_F(K_n^{(k)})$ be the family of unlabeled copies of $F$ in $K_n^{(k)}$, let $D_n(F)$ be the number of copies containing a fixed $k$-edge, let $M_{k, F} \in \{0, 1\}^{\binom{n}{k} \times \cK_F(K_n^{(k)})}$ be the edge--copy incidence matrix with $(M_{k, F})_{e, Q} = \1_{e \in E(Q)}$, and let $A_F := D_n(F)^{-1} M_{k, F} M_{k, F}^\top$ be the uniform $F$-Gram matrix on $\binom{[n]}{k}$. Then
\[
  A_F \succeq \Bigl(1 - O_F\Bigl(\frac{1}{n}\Bigr)\Bigr) I.
\]
\end{lemma}

\begin{proof}
By $S_n$-invariance, $A_F$ lies in the Bose--Mesner algebra of the Johnson scheme $J(n, k)$: writing $J_h$ ($0 \le h \le k$) for the relation matrix with $(J_h)_{ef} = \1_{|e\cap f| = h}$, we have $A_F = \sum_{h=0}^k \alpha_h J_h$ with $\alpha_h = m_h(F) / \bigl(\binom{k}{h}\binom{n-k}{k-h}\bigr)$, where $m_h(F) := \frac{1}{m}\sum_{e_0 \in E(F)} |\{f_0 \in E(F) : |e_0 \cap f_0| = h\}|$ (and $m_k(F) = 1$). On the $j$-th eigenspace $V_j$ ($0 \le j \le k$) of $J(n, k)$, the eigenvalue of $J_h$ is the Eberlein polynomial
\begin{align*}
  E_j(k - h)
  &= \sum_{s=0}^j (-1)^s \binom{j}{s}\binom{k - j}{k - h - s}\binom{n - k - j}{k - h - s} \\
  &= \binom{k - j}{k - h}\binom{n - k}{k - h}\Bigl(1 + O_k\Bigl(\frac{1}{n}\Bigr)\Bigr) + O_k\bigl(n^{k - h - 1}\bigr),
\end{align*}
where the leading term vanishes for $h < j$ and is nonnegative for $h \ge j$. Therefore
\[
  \lambda_j(A_F)
  = \sum_{h=0}^k \alpha_h E_j(k - h)
  = 1 + \sum_{h=j}^{k-1} \frac{\binom{k - j}{k - h}}{\binom{k}{h}}\, m_h(F) + O_F\Bigl(\frac{1}{n}\Bigr)
  \ge 1 - O_F\Bigl(\frac{1}{n}\Bigr). \qedhere
\]
\end{proof}

\begin{theorem}[Hitting time for cross-edge hypergraphs in $G_t$]\label{thm:general-f}
Let $F$ be a fixed strictly $k$-balanced $k$-uniform hypergraph ($k \ge 2$, $m = |E(F)| \ge 3$, no isolated vertices) with $a(F) < 1$ that satisfies the cross-edge property. With probability $1 - o(1)$ as $n \to \infty$, simultaneously for every $1 \le t \le \binom{n}{k}$, the random hypergraph $G_t$ admits a fractional $F$-decomposition if and only if every edge of $G_t$ lies in a copy of $F$ in $G_t$.
\end{theorem}

\begin{proof}
Every step of Sections~\ref{sec:peels}--\ref{sec:spectral} transfers verbatim with $K_r^{(k)}$ replaced by $F$:
\begin{enumerate}[label=\textup{(\arabic*)},nosep]
  \item \emph{Localization and strict balance:} Set $\epsbal(F) := \min\bigl(\{a(F),\, 1 - a(F)\} \cup \{\beta(F') : F' \subsetneq F,\; |E(F')| \ge 2\}\bigr) > 0$ and $c_F := k - a(F) > k - 1 \ge 1$. For any two copies $Q, Q'$ of $F$ sharing a root $e$ and at least one other edge, $F' = Q \cap Q'$ is a proper subhypergraph of $F$ with $|E(F')| \ge 2$ (even if $V(Q) = V(Q')$, where $\beta(F') = a(F)(m - |E(F')|) \ge a(F)$), so same-root overlaps decay as $n^{-\epsbal(F) + o(1)}$. For distinct roots $e_i \neq e_j$ with $|e_i \cap e_j| = \iota \le k - 1$ sharing $\ell \ge 1$ outside vertices and $h \ge 1$ edges outside $U$, set $s := |V(Q \cap Q')| = \iota + \ell \ge k$; the overlap exponent is $-\ell + a(F)h = (\iota - k + a(F)) - ((s - k) - a(F)(h - 1)) \le -(1 - a(F)) < 0$ (for $h = 1$ we have $(s - k) - a(F)(h - 1) = s - k \ge 0$, while for $h \ge 2$ the $h$ shared edges form a proper subhypergraph $F' \subsetneq Q$ on at most $s$ vertices, so $(s - k) - a(F)(h - 1) \ge \beta(F') > 0$ by strict $k$-balance). Because $m \ge 3$ and $2^{m-1} c_F \ge 4(k - 1) > k$, Theorems~\ref{thm:poisson-kn} and~\ref{thm:localization-kn} hold unchanged.
  \item \emph{Envelopes and two-stage peeling:} Defining $\ext_G^F(S)$ as the count of $F$-copies containing $S$, we have $\ext_G^F(S) \le r! = O_F(1)$ for $|S| = r$ and $n^{r-|S|} p^{m - |E(F[S])|} \le n^{-\epsbal(F) + o(1)}$ for $k + 1 \le |S| \le r - 1$, giving $W(G_2) \le C_D$. The 1-copy peel (Theorem~\ref{thm:stage1}), deterministic second peel (Lemma~\ref{lem:second-peel}), and Theorem~\ref{thm:general-s2} require only score subadditivity under strict $k$-balance and $W(G_2) \le C_D$, yielding an ultra-regular second core.
  \item \emph{Spectral concentration and population gap:} Color $[n]$ uniformly by $V(F)$ ($r$ colors), calling a copy $Q$ of $F$ transversal if $\chi|_{V(Q)} : Q \to F$ is an isomorphism (exact probability $|\Aut(F)| / r^r$). Levels $t \ge 2$ follow from Lemma~\ref{lem:poly-moment} and Matrix Bernstein as in Proposition~\ref{prop:s3-tge2}. At level $t = 1$, for any distinct $L_1, L_2 \in E(F)$, the cross-edge property supplies $g_1 \in E(F) \setminus \{L_1, L_2\}$ with $g_1 \subseteq L_1 \cup L_2$. Writing $R_0 := L_1 \cap L_2$, $R' := g_1 \cap R_0$, $U := g_1 \cap (L_1 \setminus R_0)$, and $V := g_1 \cap (L_2 \setminus R_0)$, we automatically have $|U| \ge 1$ and $|V| \ge 1$, so Proposition~\ref{prop:s3-teq1} applies via Theorem~\ref{thm:s4} on every $R$-block. Combining with Lemma~\ref{lem:universal-johnson} ($P_E \succeq -O_F(1/(np)) I$), Lemma~\ref{lem:lemma-v}, Theorem~\ref{thm:thmc}, and the supercritical regime of Section~\ref{subsec:regime2} completes the proof. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Graph obstructions beyond cliques]\label{rem:c6-obstruction}
The cross-edge property is the sole additional structural hypothesis in Theorem~\ref{thm:general-f}. For $k = 2$, every strictly $2$-balanced graph with $a(F) < 1$ other than a complete graph fails the cross-edge property: the smallest obstruction is the $4$-cycle $C_4$ ($r = 4$, $m = 4$, $a(C_4) = 2/3$), where adjacent edges $\{1, 2\}$ and $\{2, 3\}$ span no third edge, while the $6$-cycle $C_6$ ($r = 6$, $m = 6$, $a(C_6) = 4/5$) fails even on disjoint opposite edges $\{1, 2\}$ and $\{4, 5\}$. Whenever $L_1, L_2 \in E(F)$ span no third edge, the corresponding $(L_1, L_2)$ block at $t = 1$ does not admit a signature map $\sigma(e), \tau(f)$ determining the current label $g_1$. Extending near-threshold spectral concentration beyond cross-edge hypergraphs (starting with $C_4$ and $C_6$ in $K_n$) remains an open problem.
\end{remark}

\subsection{Adaptive-adversary clique-resilience, integral packing, and \texorpdfstring{$k = 1$}{k = 1}}\label{subsec:corollaries}

Because Theorem~\ref{thm:main-thmc} absorbs a constant spectral perturbation $\opnorm{\cE} \le \gamma_0$ and a constant demand shift $\|b - s\|_\infty < \ccoer$, the fractional decompositions constructed in Theorems~\ref{thm:main-kn} and~\ref{thm:main-dense} are resilient to adaptive adversarial clique deletions right at the hitting time. Recall from Section~\ref{sec:dense-hosts} that $\nu_{\min}(p) := \min_{e \in E(H)} D_H(e) p^{m-1}$ (which equals $\mu(p)$ when $H = K_n^{(k)}$) and $p_* := C_*(\ln n / n^{r-k})^{1/(m-1)}$.

\begin{corollary}[Adaptive-adversary clique-resilience at $\tau$]\label{cor:resilience}
Under the hypotheses of Theorem~\ref{thm:main-dense} (including $H = K_n^{(k)}$), there exists a constant $\delta_0 = \delta_0(k, r, \sigma, R, \kappa) > 0$ such that with probability $1 - o(1)$, simultaneously for every $t \ge \tau_{K_r^{(k)}}(H)$, the following holds: even if an adaptive adversary deletes from the second core $\cQ_{\mathrm{reg}}(H_t)$ (respectively from $\cK_r(H_t)$ for $t \ge \lfloor p_* |E(H)| \rfloor$, with $p_*$ as in Section~\ref{sec:dense-hosts}) any collection of cliques meeting each surviving edge in at most $\delta_0 \nu_{\min}(p_t)$ cliques (where $p_t := t / |E(H)|$), the remaining hypergraph still admits a fractional $K_r^{(k)}$-decomposition whose core weights lie in $(1 \pm O(\delta_0)) w_Q$.
\end{corollary}

\begin{proof}
Let $\gamma_0 := \gamma_0(\kappa/4)$ and $\ccoer := \ccoer(\kappa/4)$ be the constants of Theorem~\ref{thm:thmc} at $\lambda_0 = \kappa/4$. Let $\cQ_{\mathrm{del}}$ be the adversary's deleted cliques on the core, with reference weights $w_Q$ ($w_Q = \phi(Q) p^{1-m}$ in $[p_-, p_*]$ and $w_Q = \phi(Q) (p_2^{(j)})^{1-m}$ in $[p_*, 1]$), and write $B_{\mathrm{del}} D_{w, \mathrm{del}} B_{\mathrm{del}}^\top = D_{\mathrm{del}} + K_{\mathrm{del}}$ for the deleted Gram matrix (diagonal load loss $D_{\mathrm{del}}$ plus off-diagonal co-occurrence matrix $K_{\mathrm{del}}$). Since $w_Q \le R/(n^{r-k} p^{m-1}) = O_{k,r,\sigma,R}(\nu_{\min}(p_t)^{-1})$, deleting at most $\delta_0 \nu_{\min}(p_t)$ cliques per edge reduces each load $s_e$ by at most $\Delta_s := \|D_{\mathrm{del}}\|_{\infty \to \infty} \le O_{k,r,\sigma,R}(\delta_0)$. By Schur's test, $\opnorm{K_{\mathrm{del}}} \le (m - 1)\Delta_s$ and the full Gram loss satisfies $\opnorm{D_{\mathrm{del}} + K_{\mathrm{del}}} \le m\Delta_s$.

Choose $\delta_0 = \delta_0(k, r, \sigma, R, \kappa) > 0$ small enough that $m\Delta_s \le \kappa/8$, $(m - 1)\Delta_s \le \gamma_0/2$, and $\Delta_s \le \ccoer/4$, and instantiate Theorem~\ref{thm:dense-supercritical} with baseline window tolerance
\[
  \eta \le \min\Bigl\{\delta_0,\; \frac{\gamma_0}{16m},\; \frac{\ccoer}{8},\; \frac{\kappa}{64m}\Bigr\}.
\] Before deletion, the core satisfies $\opnorm{\cE} \le \max\{o(1),\, \gamma_0/4\}$, $\|b - s\|_\infty \le \max\{o(1),\, 2\eta\}$, and $B D_w B^\top \succeq \frac{3\kappa}{8} I$ in both regimes (keeping $\lambda_0 = \kappa/4$ fixed). After deletion, the surviving core therefore retains
\[
  \opnorm{\cE - K_{\mathrm{del}}} \le \frac{3\gamma_0}{4} \le \gamma_0,
  \qquad
  B' D_{w'} (B')^\top \succeq \Bigl(\frac{3\kappa}{8} - \frac{\kappa}{8}\Bigr) I = \frac{\kappa}{4} I,
\]
and $\|b - s'\|_\infty \le \max\{o(1),\, 2\eta\} + \Delta_s \le \min\{\ccoer/2,\, O(\delta_0)\}$. Applying Corollary~\ref{cor:cor-c-prime} at $\lambda_0 = \kappa/4$ yields a strictly positive core solution with weights in $(1 \pm O(\delta_0)) w_Q$.
\end{proof}

We next record a modest consequence for integral packings. Note that an approximate integral $K_r^{(k)}$-packing covering $(1 - o(1))|E(H(p))|$ edges at any fixed $p = \omega(n^{-a})$ does \emph{not} require Theorem~\ref{thm:main-thmc}: deleting $o(|E|)$ degree-atypical edges already yields a hypergraph with small codegrees to which Pippenger--Spencer~\cite{PippengerSpencer1989} or Kahn~\cite{Kahn1996} applies. What our hitting-time construction adds is simultaneous process-wide coverage for all $t \ge \tau_{K_r^{(k)}}(H)$ together with \emph{exact integral coverage of every light edge}.

\begin{corollary}[Simultaneous approximate integral packing with light-edge coverage]\label{cor:integral-packing}
Under the hypotheses of Theorem~\ref{thm:main-dense}, with probability $1 - o(1)$, simultaneously for every $t \ge \tau_{K_r^{(k)}}(H)$, the hypergraph $H_t$ contains a collection of pairwise edge-disjoint copies of $K_r^{(k)}$ covering $(1 - o(1))|E(H_t)|$ edges and integrally covering every light edge $e \in L(H_t)$. In the complete host $K_n^{(k)}$, simultaneously for all near-threshold steps $\tau_{K_r^{(k)}} \le t \le \tdense$, the core cliques $\cQ_{\mathrm{reg}}(G_t)$ moreover decompose into $(1 + o(1)) \mu(t/\binom{n}{k})$ edge-disjoint packings.
\end{corollary}

\begin{proof}
Keep the pairwise edge-disjoint Stage~1 cliques $\{Q_e : e \in L(H_t)\}$ integrally (covering every light edge in $L(H_t)$ when $t < \lfloor p_* |E(H)| \rfloor$; in the supercritical regime $t \ge \lfloor p_* |E(H)| \rfloor$, no peeling is performed and $D(H_t) = \cB(H_t) = \emptyset$). To bound $|D(H_t) \cup \cB(H_t)|$ across the $O((\ln n)^{1/4})$ slabs $[l, h] \subseteq [p_-, p_*]$, let $\cM_{[l, h]} \subseteq E(H(h))$ denote the set of edges that are low ($S_l(e) < 1 - \delta_n/2$) or high ($S_h(e) > 1 + \delta_n/2$). Because $S_l(e)$ and $S_h(e)$ are punctured and independent of $\{e \in E(H(h))\}$, the single-edge low- and high-tail bounds of Theorem~\ref{thm:dense-s2} (at $t = 1$) give $\PP(e \in \cL_{[l, h]} \cup \cM_{[l, h]} \mid e \in E(H(h))) \le \exp(-\Omega(\ln n / \ln\ln n))$, so Markov's inequality union-bounded over all $O((\ln n)^{1/4})$ slabs shows $|\cL_{[l, h]} \cup \cM_{[l, h]}| \le (\ln n)^{-1}|E(H)| l = o(|E(H_t)|)$ w.h.p. Since $|D(H_t)| \le m|\cL_{[l, h]}|$ and $\cB(H_t) \subseteq \cM_{[l, h]}$, we obtain $|D(H_t) \cup \cB(H_t)| = o(|E(H_t)|)$ simultaneously for all $t \ge \tau_{K_r^{(k)}}(H)$.

On the surviving core $(E_2, \cQ_2)$ (respectively $(E(H_t), \cK_r(H_t))$ for $t \ge \lfloor p_* |E(H)| \rfloor$), Corollary~\ref{cor:cor-c-prime} produces a fractional $K_r^{(k)}$-packing $x$ covering every surviving edge to load $b_e^{(2)} = 1 - o(1)$ (respectively $1$) with weights $x_Q = O(\phi(Q) p^{1-m}) = O(R / \mu)$, which suffices for Kahn's weighted fractional-matching rounding theorem~\cite{Kahn1996} provided the maximum pairwise weighted codegree vanishes. On $[p_-, p_*]$ and in Subregime~2A ($\mu \le n^{\epsbal/(4m)}$), the root envelope $W(H(p_2^{(j)})) \le C_{2D}$ gives $\max_{e \neq f} \sum_{Q \ni e, f} x_Q = O(R / \mu) = O(1/\ln n) = o(1)$. In Subregime~2B ($\mu > n^{\epsbal/(4m)}$), for any window upper endpoint $p_2^{(j)}$ and distinct $e, f \in E(H)$, the number $Z_{e, f}$ of $K_r^{(k)}$-copies in $G^{(k)}(n, p_2^{(j)})$ containing $e \cup f$ is at most $1$ if $|e \cup f| = r$, and otherwise is a nonnegative degree-at-most-$(m-2)$ multilinear polynomial with $\Phi_i \le O(\mu n^{-\epsbal} + 1)$ for all $i \ge 0$; Lemma~\ref{lem:poly-moment} at $q := \lceil (D + 2k + 2)\ln n \rceil$ and Markov yield $Z_{e, f} \le O((\ln n)^m(\mu n^{-\epsbal} + 1))$ simultaneously for all $e \neq f$ and all $O(\ln n)$ windows w.h.p., whence $\max_{e \neq f} \sum_{Q \ni e, f} x_Q \le O((\ln n)^m (n^{-\epsbal} + \mu^{-1})) = O((\ln n)^m n^{-\epsbal/(4m)}) = o(1)$. Applying Kahn's theorem~\cite{Kahn1996} to the $m$-uniform hypergraph dual to $(E_2, \cQ_2)$ yields an integral packing covering $(1 - o(1))|E_2| = (1 - o(1))|E(H_t)|$ edges. Finally, in $K_n^{(k)}$ for $\tau_{K_r^{(k)}} \le t \le \tdense$, the core $\cQ_{\mathrm{reg}}(G_t)$ is $m$-uniform with every edge degree in $(1 \pm 2\delta_n)\mu_1 = (1 \pm o(1))\mu(p_t)$ (Theorem~\ref{thm:second-core}(ii)) and maximum codegree at most $C_D = o(\mu(p_t))$, so Pippenger--Spencer~\cite{PippengerSpencer1989} partitions $\cQ_{\mathrm{reg}}(G_t)$ into $(1 + o(1))\mu(p_t)$ edge-disjoint packings.
\end{proof}

\begin{remark}[The $k = 1$ regime]\label{rem:k1}
For $1$-uniform cliques $K_r^{(1)}$ on a $1$-uniform hypergraph $G_t$ (a set of $t$ singleton edges), any $r$-subset of those $t$ vertices forms a copy of $K_r^{(1)}$, so $G_t$ trivially admits a fractional $K_r^{(1)}$-decomposition for every $t \ge r$ via uniform weights $\binom{t-1}{r-1}^{-1}$. By contrast, for an arbitrary $m$-uniform hypergraph $\cQ$ on $[n]$ viewed as columns over the singleton $1$-edges $E = \binom{[n]}{1}$, a fractional decomposition of $E$ into $\cQ$ is a fractional perfect matching of $\cQ$ (the fractional relaxation of Shamir's problem, for which Kahn~\cite{Kahn2022Shamir} proved the \emph{integral} hitting-time theorem in $G^{(m)}(n, t)$ when $m \mid n$). Conceptually, Theorem~\ref{thm:main-thmc} already breaks the spectral barrier of Theorem~\ref{thm:main-barrier} for such $k = 1$ systems for every $m \ge 7$ and every $\lambda_0 > 0$, with hypothesis~(H4) vacuous.
\end{remark}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}